\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{1F2937}
\definecolor{floorc}{HTML}{0D9488}
\definecolor{roofc}{HTML}{7C3AED}
\definecolor{cutc}{HTML}{F4B942}
\definecolor{pocketc}{HTML}{FB7185}
\definecolor{srcc}{HTML}{9CA3AF}
\definecolor{sinka}{HTML}{2563EB}
\definecolor{sinkb}{HTML}{D97706}
\definecolor{sinkc}{HTML}{059669}
\definecolor{sinkd}{HTML}{DB2777}
\definecolor{sinke}{HTML}{7C3AED}
\definecolor{sinkf}{HTML}{0891B2}
\definecolor{sinkg}{HTML}{65A30D}
\definecolor{sinkh}{HTML}{B45309}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Laminar Split Tilings, Stacked Polytopes and Canonical Forms},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\theoremstyle{plain}
\newcommand{\partonename}{}
\newtheorem*{partonethm}{\partonename}
\newenvironment{partone}[1]{\renewcommand{\partonename}{#1}\begin{partonethm}}{\end{partonethm}}

\newenvironment{proofcand}[1][Proof]{\begin{proof}[#1]}{\end{proof}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\interior}{\operatorname{int}}
\makeatletter
\newcommand{\sw}[1]{\sw@#1\@nil}
\def\sw@#1#2\@nil{\mathord{#1}\ifx\relax#2\relax\else\mskip4mu\sw@#2\@nil\fi}
\makeatother

\title{Laminar Split Tilings, Stacked Polytopes\\ and Canonical Forms}
\author{Adam Guetz\thanks{Learned Response Labs;
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Recursive cuts of a point configuration by hyperplanes through its points produce simplices whose union can leave
gaps, pockets, in the convex hull. When can the cuts fill the hull? For $n$ points in general position in $\R^k$,
$k\ge3$, a filling laminar split tiling by simplices exists exactly when the points are in convex position and the
boundary of their hull is stacked; the tiling is then unique and has $n-k$ simplices. With interior points, and cells
that admit no split kept as tiles, we give a criterion for which hulls fill. Returning to tetrahedral tilings in dimension three, even a tiling with pockets is a
positive geometry, and its canonical form is that of the hull minus those of explicit convex pocket pieces, tile by
tile. Each tetrahedral tile carries the logarithmic barrier of its facets. For the Fisher metric, the gradient flow of the
barrier oriented from a source face has straight flow lines and an explicit exit rule, and the facet weights give the
shares of the source face that leave through each exit; across a tiling these catchments form a stacked triangulation
of the source face, one interior vertex per tile.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{When do the cuts fill?}
When do recursive cuts of a point set by planes through its points fill its convex hull? Let $X\subset\R^3$ be a set
of $n\ge4$ points in general position: no four coplanar. Choose three points of $X$, cut $X$ by the plane through them,
keep the three points on both sides, and repeat inside each side. When every cell ends with four points, the leaves are
$n-3$ tetrahedra with vertices in $X$, glued face to face along a tree, every point being a vertex
\cite[Proposition~5.2]{G26}; this is the hyperplane bisection of \cite{G26} in dimension three. The tetrahedra need not
cover $\conv X$; the uncovered parts are \emph{pockets} (Figure~\ref{fig:pocket}). For lifted convex polygons the
companion paper \cite{G26} characterises when some split sequence fills the hull. Theorem~B below answers the question
for every point set in general position, in every dimension $k\ge3$: some split sequence fills the hull exactly when
the points are in convex position and the boundary of their hull is stacked, and the fill is then unique.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round, scale=1.25]
\fill[ink!10, opacity=0.44] (0.951,0.061)--(0.785,1.196)--(-0.167,0.893)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (0.951,0.061)--(0.785,1.196)--(-0.167,0.893)--cycle;
\fill[ink!10, opacity=0.44] (0.951,0.061)--(-0.167,0.893)--(-0.785,-0.225)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (0.951,0.061)--(-0.167,0.893)--(-0.785,-0.225)--cycle;
\fill[ink!10, opacity=0.44] (-0.167,0.893)--(-0.951,1.152)--(-0.785,-0.225)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (-0.167,0.893)--(-0.951,1.152)--(-0.785,-0.225)--cycle;
\fill[ink!10, opacity=0.44] (0.951,0.061)--(-0.167,0.893)--(0.167,0.564)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (0.951,0.061)--(-0.167,0.893)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.44] (-0.167,0.893)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (-0.167,0.893)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (0.785,1.196)--(-0.167,0.893)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (0.785,1.196)--(-0.167,0.893)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (0.951,0.061)--(-0.167,0.893)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (0.951,0.061)--(-0.167,0.893)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (-0.167,0.893)--(-0.951,1.152)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (-0.167,0.893)--(-0.951,1.152)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (-0.167,0.893)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (-0.167,0.893)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (0.951,0.061)--(0.785,1.196)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (0.951,0.061)--(0.785,1.196)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (0.951,0.061)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (0.951,0.061)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\fill[ink!10, opacity=0.8] (-0.951,1.152)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\draw[ink, line width=0.5pt] (-0.951,1.152)--(-0.785,-0.225)--(0.167,0.564)--cycle;
\fill[pocketc, opacity=0.55] (0.785,1.196)--(-0.167,0.893)--(0.167,0.564)--cycle;
\fill[pocketc, opacity=0.55] (-0.167,0.893)--(-0.951,1.152)--(0.167,0.564)--cycle;
\fill[ink] (0.951,0.061) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (1.148,0.024) {$1$};
\fill[ink] (0.785,1.196) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (0.956,1.299) {$2$};
\fill[ink] (-0.167,0.893) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-0.216,1.086) {$3$};
\fill[ink] (-0.951,1.152) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-1.148,1.19) {$4$};
\fill[ink] (-0.785,-0.225) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (-0.956,-0.328) {$5$};
\fill[ink] (0.167,0.564) circle (0.9pt);
\node[font=\scriptsize, inner sep=1pt] at (0.216,0.37) {$6$};
\node[anchor=west, font=\small] at (-1.6,1.55) {(a)};
\fill[ink!10, opacity=0.47] (5.542,0.126)--(5.375,1.261)--(4.424,0.957)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (5.542,0.126)--(5.375,1.261)--(4.424,0.957)--cycle;
\fill[pocketc, opacity=0.33] (4.947,1.506)--(3.996,1.203)--(3.211,1.462)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (4.947,1.506)--(3.996,1.203)--(3.211,1.462)--cycle;
\fill[ink!10, opacity=0.47] (5.189,-0.194)--(4.071,0.637)--(3.453,-0.481)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (5.189,-0.194)--(4.071,0.637)--(3.453,-0.481)--cycle;
\fill[ink!10, opacity=0.47] (3.643,0.883)--(2.858,1.143)--(3.025,-0.235)--cycle;
\draw[ink!45, line width=0.3pt, dashed] (3.643,0.883)--(2.858,1.143)--(3.025,-0.235)--cycle;
\fill[ink!10, opacity=0.85] (5.375,1.261)--(4.424,0.957)--(4.757,0.628)--cycle;
\draw[ink, line width=0.5pt] (5.375,1.261)--(4.424,0.957)--(4.757,0.628)--cycle;
\fill[pocketc, opacity=0.6] (4.947,1.506)--(3.996,1.203)--(4.329,0.874)--cycle;
\draw[ink, line width=0.5pt] (4.947,1.506)--(3.996,1.203)--(4.329,0.874)--cycle;
\fill[ink!10, opacity=0.85] (5.542,0.126)--(4.424,0.957)--(4.757,0.628)--cycle;
\draw[ink, line width=0.5pt] (5.542,0.126)--(4.424,0.957)--(4.757,0.628)--cycle;
\fill[pocketc, opacity=0.6] (3.996,1.203)--(3.211,1.462)--(4.329,0.874)--cycle;
\draw[ink, line width=0.5pt] (3.996,1.203)--(3.211,1.462)--(4.329,0.874)--cycle;
\fill[ink!10, opacity=0.85] (5.542,0.126)--(5.375,1.261)--(4.757,0.628)--cycle;
\draw[ink, line width=0.5pt] (5.542,0.126)--(5.375,1.261)--(4.757,0.628)--cycle;
\fill[ink!10, opacity=0.85] (5.189,-0.194)--(4.071,0.637)--(4.404,0.308)--cycle;
\draw[ink, line width=0.5pt] (5.189,-0.194)--(4.071,0.637)--(4.404,0.308)--cycle;
\fill[pocketc, opacity=0.6] (4.947,1.506)--(3.211,1.462)--(4.329,0.874)--cycle;
\draw[ink, line width=0.5pt] (4.947,1.506)--(3.211,1.462)--(4.329,0.874)--cycle;
\fill[ink!10, opacity=0.85] (3.643,0.883)--(2.858,1.143)--(3.976,0.554)--cycle;
\draw[ink, line width=0.5pt] (3.643,0.883)--(2.858,1.143)--(3.976,0.554)--cycle;
\fill[ink!10, opacity=0.85] (4.071,0.637)--(3.453,-0.481)--(4.404,0.308)--cycle;
\draw[ink, line width=0.5pt] (4.071,0.637)--(3.453,-0.481)--(4.404,0.308)--cycle;
\fill[ink!10, opacity=0.85] (3.643,0.883)--(3.025,-0.235)--(3.976,0.554)--cycle;
\draw[ink, line width=0.5pt] (3.643,0.883)--(3.025,-0.235)--(3.976,0.554)--cycle;
\fill[ink!10, opacity=0.85] (5.189,-0.194)--(3.453,-0.481)--(4.404,0.308)--cycle;
\draw[ink, line width=0.5pt] (5.189,-0.194)--(3.453,-0.481)--(4.404,0.308)--cycle;
\fill[ink!10, opacity=0.85] (2.858,1.143)--(3.025,-0.235)--(3.976,0.554)--cycle;
\draw[ink, line width=0.5pt] (2.858,1.143)--(3.025,-0.235)--(3.976,0.554)--cycle;
\node[font=\scriptsize, fill=white, fill opacity=0.8, text opacity=1, inner sep=1pt] at (5.024,0.743) {1236};
\node[font=\scriptsize, fill=white, fill opacity=0.8, text opacity=1, inner sep=1pt] at (4.279,0.068) {1356};
\node[font=\scriptsize, fill=white, fill opacity=0.8, text opacity=1, inner sep=1pt] at (3.376,0.586) {3456};
\node[font=\scriptsize, fill=white, fill opacity=0.8, text opacity=1, inner sep=1pt] at (4.121,1.261) {2346};
\node[anchor=west, font=\small] at (2.4,1.55) {(b)};
\end{tikzpicture}
\caption{A pocket that no split sequence avoids. The hexagon with vertices $(1,0),(\frac12,1),(-\frac12,1),(-1,0),(-\frac12,-1),
(\frac12,-1)$, lifted by the heights $1,3,1,4,1,5$, spans an octahedron; computed over all split sequences, the
largest total volume of a laminar split tiling is $\frac56$ of the hull. (a)~The tiling $1236$, $1356$, $3456$ with its
two pocket walls $236$ and $346$ shaded. (b)~Pulled apart: the pocket region is the tetrahedron $2346$, bounded by the
two pocket walls and the uncovered hull facets $234$ and $246$, as Proposition~\ref{prop:fill} predicts.}
\label{fig:pocket}
\end{figure}

On each tile the logarithmic barrier $-\sum_Fw_F\log s_F$, where $s_F$ is the slack of the facet $F$ and $w_F>0$ its
weight, has a unique minimiser, the \emph{focus}. Its level sets around the focus, and the gradient flows of oriented
versions of it, give a family of drawings of the tiling: foci joined along the tree, nested surfaces in each tile,
and fibers flowing from one face through the tiling to the boundary. On a tetrahedron the unit-weight barrier is,
up to an additive constant, the logarithm of the canonical density of Arkani-Hamed, Bai and Lam \cite{ABL}, $\Omega=d\log(\lambda_1/\lambda_0)\wedge d\log(\lambda_2/\lambda_0)\wedge d\log(\lambda_3/\lambda_0)$.
We ask in what sense the construction is a positive geometry, and which of its choices are canonical.

\subsection{Results}
We write $U$ for the union of the tiles, $G_t$ for the \emph{geometric cell} of the tile $t$ (the region of
$\conv X$ cut out by the half-spaces of the splits above it), and call a face of exactly one tile that does not lie
on $\partial\conv X$ a \emph{pocket wall}.
The results are checked against computations, exact unless stated (Section~\ref{sec:computations}).

\begin{theoremA}[Propositions~\ref{prop:union} and~\ref{prop:pockets}]
$U$ is a positive geometry with canonical form $\Omega_U=\sum_T\Omega_T$, whose poles are the planes of the faces
lying in exactly one tile. Tile by tile, $\Omega_{G_t}=\Omega_{T_t}+\sum_j\Omega_{\Pi_{t,j}}$ over explicit convex pocket
pieces $\Pi_{t,j}$, and $\Omega_U=\Omega_{\conv X}-\sum_{t,j}\Omega_{\Pi_{t,j}}$.
\end{theoremA}

\begin{theoremB}[Propositions~\ref{prop:fill}, \ref{prop:which} and~\ref{prop:whichk}]
A laminar split tiling fills $\conv X$ iff it has no pocket wall. The pocket region is bounded by the pocket walls and
the uncovered hull facets, so its vertices are points of $X$. A point set $X$ admits a filling laminar split tiling by simplices iff
it is in convex position and the boundary of $\conv X$ is stacked; the filling tiling is then unique. The same holds
for points in general position in $\R^k$, $k\ge3$, with $n-k$ simplices.
\end{theoremB}

For lifted convex polygons, which are in convex position, the second statement is the companion paper's criterion
\cite[Theorem~B]{G26}. A cut of a fill is a split in the sense of Herrmann and Joswig, a cut of a polytope that creates
no new vertex, and the cuts of a fill form a compatible system of splits, whose subdivision is dual to a tree
\cite{Hirai06,HJ08}; that a polytope has a triangulation induced by such a system iff it is stacked is
\cite[Remark~4.7]{HJ08}. Theorem~B adds that convex position is forced for point sets, and that the bisection's rule
reaches this triangulation: its splits are exactly the separating simplices of the cells' hulls.

Section~\ref{sec:fill} also treats interior points, when cells that admit no split are kept as tiles:
Proposition~\ref{prop:frozen} decides fills over a stacked boundary, Proposition~\ref{prop:anyhull} decides any hull,
and Propositions~\ref{prop:frozencells} and~\ref{prop:convexfrozen} describe the frozen cells. For totally positive
configurations the fill is always the triangulation $\{1,i,i+1,n\}$ of the cyclic polytope
(Corollary~\ref{cor:positive}), and the infimum over such configurations of the worst tile's condition number is
$K_{n-3}=\cot\frac{\pi}{2(n-3)}+\frac{\pi}{4(n-3)}+O(n^{-3})$ for $n\ge6$ (Proposition~\ref{prop:conditioning}).

\begin{theoremC}[Propositions~\ref{prop:exit}, \ref{prop:tiling} and~\ref{prop:fibration}, Corollary~\ref{cor:shares}]
Orient a tetrahedron from a source face: the barrier term of that face has sign $+1$, the others $-1$. For the Fisher
metric on barycentric coordinates the gradient flow of the oriented barrier has straight flow lines, through one
point $x^*$ outside the tetrahedron or parallel when the weights balance, and a flow line leaves through the face $F_i$ minimising $\lambda_i/w_i$. Seeded
uniformly on the source face, the face $F_i$ catches exactly the share $w_i/\sum_{j\ge1}w_j$, and all of this is invariant
under affine maps when the weights are carried along. Across a tiling of $t$ tetrahedra oriented along its dual tree, the seeds whose fibers end on the
$2t+1$ other boundary faces form the triangles of a stacked triangulation of the source face, with one interior vertex
per tile. The fibers foliate the tiles, so the source face is the quotient by the flow, and for every choice of source
face the swept regions partition the tiles' volume and their canonical forms add up to that of the union.
\end{theoremC}

On every tile the focus of the barrier is a weighted Santal\'o point. We give a range of exponents on which the
likelihood function of Pavlov and Telen is strictly log-convex, a family that contains both the analytic centre and the
Santal\'o point (Theorem~D, Section~\ref{sec:santalo}). Part~II turns to the fills themselves: the unique laminar fill
of a stacked three-polytope has exactly three balanced colourings up to colour exchange, each
giving a quadrilateral disk, and when a plane strictly separates the colours, the ordered corners of its section give
positive data for the amplituhedron $\mathcal A_{2n-4,1,2}$ (Theorem~E, Section~\ref{sec:inputs}).

\subsection{Relation to the literature}
Proposition~\ref{prop:union} is an elementary instance of Brown and Dupont's theory of canonical forms of genus-zero
pairs \cite{BrownDupont}. Our fill criterion has a counterpart in the canonical forms of oriented matroids of Eur and Lam
\cite{EurLam}, and the pocket region is the negative part of a signed dual measure in the sense of Mazzucchelli and
Raman \cite{MazzucchelliRaman}. The logarithm of $\Omega_P$ is the universal barrier of interior-point methods
\cite{NesterovNemirovskii,Guler}. Pavlov and Telen \cite{PavlovTelen} study its minimiser, the Santal\'o point, and
introduce the function of Theorem~D as a likelihood function whose critical points they call generalized Santal\'o
points. The characterisation of the Santal\'o point by the centroid of the polar body is classical
\cite{Santalo,MeyerWerner}, and Izmestiev \cite{Izmestiev} relates the matching of centroids under projective maps to
the analytic centre and, by polar duality, to the Santal\'o point. Our contribution there is the sufficient convexity
range, the moment equation mixing a discrete and a continuous part, and the identification of the barrier focus as a
weighted Santal\'o point. The Fisher metric is Shahshahani's \cite{Shahshahani,AmariNagaoka}; its straight
$m$-geodesics are the fibers of Theorem~C, and the torus orbits are its $e$-geodesics (Remark~\ref{rem:torus}).

For Theorem~E, the hypersimplex tilings and the $m=2$ amplituhedron are those of \cite{LPW,PSBW}, the count of
sections of positive configurations rests on the sign-variation description of the totally positive Grassmannian of
Karp and Williams \cite{KarpWilliams}, and the Deodhar coordinates are those of Talaska and Williams
\cite{TalaskaWilliams}. The plabic graphs of the positive Grassmannian also arise from plane sections of tilings in
space \cite{Galashin18,GPW,PostnikovICM}; there the tilings are zonotopal and every horizontal section is used, here
the tiles are simplices and only planes separating a balanced colouring cut each tile in a quadrilateral.

\subsection{Organization}
Part~I (Sections~\ref{sec:setting}--\ref{sec:santalo}) treats laminar tilings in general. Section~\ref{sec:setting}
fixes the setting. Section~\ref{sec:forms} treats the canonical forms (Theorem~A). Section~\ref{sec:fill} treats fills
(Theorem~B) and frozen cells, then the conditioning of the positive fill and flips; it cites Section~\ref{sec:forms}
only for Proposition~\ref{prop:union}. Within it, Lemma~\ref{lem:dihedral} on conditioning reads on its own, and
Proposition~\ref{prop:conditioning} needs only that lemma and Corollary~\ref{cor:positive}.
Sections~\ref{sec:barrier} (the barrier), \ref{sec:fibers} (the Fisher fibers of Theorem~C) and~\ref{sec:santalo} (the
Santal\'o geometry of Theorem~D) belong together: the first two need only Section~\ref{sec:setting}, and
Section~\ref{sec:santalo} builds on both. Part~II (Sections~\ref{sec:inputs}--\ref{sec:data}) treats the quadrilateral
disks and planar sections of Theorem~E. It needs Section~\ref{sec:setting} and the three results of Part~I restated in
Section~\ref{sec:inputs}; Section~\ref{sec:sections} constructs the disks and sections, Section~\ref{sec:realizations}
varies the realization of a fill, and Section~\ref{sec:data} turns to positive data of higher rank.
Section~\ref{sec:computations} summarises the checks of both parts, Section~\ref{sec:scope} states the scope, and
Appendix~\ref{app:gale-six} gives the six-point classification used in Section~\ref{sec:fill}.

\part{Laminar tilings: fills, canonical forms and barriers}\label{part:one}

\section{Setting}\label{sec:setting}

\begin{definition}[Bisection {\cite[Definition~5.1]{G26}}]
A \emph{cell} is a subset $C\subseteq X$ with a list of \emph{inherited facets}, triples of points of $C$. A triple
$\tau\subseteq C$ is an \emph{admissible split} of $C$ if the plane $H_\tau$ through it has points of $C\setminus\tau$
strictly on both sides and meets the relative interior of no inherited facet. Splitting $C$ along $\tau$ gives the
cells $C^\pm\cup\tau$, each inheriting $\tau$ and the inherited facets of $C$ that it contains. A \emph{laminar split
tiling} is the set of terminal cells, the \emph{tiles}, of a sequence of splits that ends when no cell has an
admissible split.
\end{definition}

In general position no plane through three points contains a fourth. We consider tilings whose tiles all have four
points, so they are tetrahedra; a larger terminal cell is \emph{frozen} (Proposition~\ref{prop:frozen}). The \emph{geometric
cell} $G_t$ of a tile $t$ is the intersection of $\conv X$ with the closed half-spaces of the splits above $t$ that
contain it. Two tiles are adjacent in the \emph{dual tree} when they share a face, a \emph{split face}. A face of
exactly one tile is a \emph{boundary face}; a boundary face not contained in $\partial\conv X$ is a \emph{pocket wall},
and a facet of $\conv X$ that is a face of no tile is \emph{uncovered}. Here and in Section~\ref{sec:forms} the
letter $t$ indexes the tiles; in Theorem~C, Section~\ref{sec:fibers} and Part~II it mostly denotes their
number, and locally a parameter.

\paragraph{Canonical forms.}
We work in the affine chart $\R^3\subset\PP^3$. For a full-dimensional convex polytope $P$ the canonical form
$\Omega_P=\Omega_P(x)\,d^3x$ \cite{ABL} is positive on $\interior P$ and has simple poles exactly along the facet
planes. Its residue along a facet plane is the canonical form of the facet, and canonical forms add over subdivisions.
For a tetrahedron $T=\conv(v_0,\dots,v_3)$ put
\[
  D=\det\begin{pmatrix}1&1&1&1\\ v_0&v_1&v_2&v_3\end{pmatrix},\qquad
  D_i(x)=D\text{ with }v_i\text{ replaced by }x,\qquad \lambda_i=D_i/D,
\]
the barycentric coordinates. Then
\begin{equation}\label{eq:simplex}
  \Omega_T(x)=\frac{|D|^3}{D_0(x)D_1(x)D_2(x)D_3(x)}=\frac{1}{|D|\,\lambda_0\lambda_1\lambda_2\lambda_3},
\end{equation}
the pull-back of $dy_1dy_2dy_3/(y_1y_2y_3(1-y_1-y_2-y_3))$ under $y=(\lambda_1,\lambda_2,\lambda_3)$.

\section{Canonical forms of laminar tilings}\label{sec:forms}

\begin{lemma}[residue on a face]\label{lem:residue}
Let $F=(f_0,f_1,f_2)$ be an ordered triangle,
\[
  l_F(x)=\det\begin{pmatrix}1&1&1&1\\ f_0&f_1&f_2&x\end{pmatrix},
\]
and $H_F=\{l_F=0\}$. On $H_F$ use the barycentric coordinates $\mu$ of $F$ and its canonical form
$\Omega_F=d\mu_1\wedge d\mu_2/(\mu_0\mu_1\mu_2)$. For any apex $a\notin H_F$ and $T=\conv(F\cup\{a\})$,
\[
  \Res_{H_F}\Omega_T=\sgn\bigl(l_F(a)\bigr)\,\Omega_F .
\]
\end{lemma}

\begin{proofcand}
Order the vertices of $T$ as $(f_0,f_1,f_2,a)$, so that $D=l_F(a)$ and $D_3(x)=l_F(x)$. For $x\in H_F$ write
$x=\sum_j\mu_jf_j$ with $\sum_j\mu_j=1$; by multilinearity $D_i(x)=\mu_iD$ for $i=0,1,2$. Hence
$(l_F\,\Omega_T)|_{H_F}=|D|^3/(\mu_0\mu_1\mu_2D^3)=\sgn(D)/(\mu_0\mu_1\mu_2)$. To read off the residue as a form, let
$e_j=f_j-f_0$, $N=e_1\times e_2$, and use the coordinates $x=f_0+\mu_1e_1+\mu_2e_2+t\,N/|N|^2$. Then $l_F=t$ and
$d^3x=dl_F\wedge d\mu_1\wedge d\mu_2$, so $\Omega_T=(l_F\Omega_T)\,\frac{dl_F}{l_F}\wedge d\mu_1\wedge d\mu_2$, and the
residue is $\sgn(D)\,d\mu_1\wedge d\mu_2/(\mu_0\mu_1\mu_2)$.
\end{proofcand}

The function $l_F$, hence the $2$-form on $H_F$, depends only on the ordered face; the sign records the orientation
that $T$ induces on $F$.

\begin{proposition}\label{prop:union}
Let $\mathcal T$ be a finite set of tetrahedra with vertices in $X$ and pairwise disjoint interiors, and
$U=\bigcup\mathcal T$. Then $\Omega_U:=\sum_{T\in\mathcal T}\Omega_T$ is the canonical form of $U$, and $U$ is a
positive geometry. Its poles are exactly the planes of the faces lying in exactly one tetrahedron; each is simple,
with residue $\pm\Omega_F$ for the orientation that $U$ induces.
\end{proposition}

\begin{proofcand}
By general position distinct faces span distinct planes, and the plane of a face contains no other point of $X$.
Two tetrahedra meeting in a two-dimensional set therefore share a face: the set lies in a supporting plane of each,
hence in a face plane of each, and the two faces on that plane are the same triangle. So the only summands with a pole
along $H_F$ are the tetrahedra having $F$ as a face, one or two of them.

A face shared by $\conv(F\cup\{a\})$ and $\conv(F\cup\{b\})$ has $a$ and $b$ on opposite sides of $H_F$, since the
interiors are disjoint. By Lemma~\ref{lem:residue} the two residues are $\pm\Omega_F$ with opposite signs and cancel.
A rational form with at most a simple pole along a plane and zero residue there is regular along it, so $\Omega_U$ has
no pole along a shared face.

For a face $F$ of exactly one tetrahedron $T$, the residue of $\Omega_U$ along $H_F$ is that of $\Omega_T$, namely
$\Omega_F$ with the orientation induced from $T$, which is the one induced from $U$; and the two-dimensional part of
$H_F\cap\partial U$ is exactly $F$, by the first paragraph. Triangles are positive geometries. Finally
every summand has density homogeneous of degree $-4$, so there is no pole at infinity, and the form with these
properties is unique: the difference of two would have no poles, and $\PP^3$ carries no
nonzero holomorphic $3$-form.
\end{proofcand}

Laminarity is not used, and the argument works in every dimension. For a tiling that fills the hull,
$\Omega_U=\Omega_{\conv X}$ whatever the tiling: the canonical form does not see the tiling. What carries the tiling
is the dual tree and the per-tile structure of Sections~\ref{sec:barrier}--\ref{sec:santalo}.

\begin{remark}[the sign of $\Omega_U$]\label{rem:sign}
Each $\Omega_T$ is positive inside $T$, but $\Omega_U$ need not be positive on $\interior U$: the other summands are
evaluated outside their tetrahedra. For the tiling $1236$, $1356$, $3456$ of Figure~\ref{fig:pocket} and the point
$q=(4v_1+v_2+3v_3+3v_6)/11$ inside $1236$,
\[
  \Omega_U(q)=\tfrac{14641}{288}-\tfrac{131769}{4186}-\tfrac{1830125}{82732}=-\tfrac{203817361}{73771488}<0 .
\]
A positive geometry need not have a positive canonical form; those that do are the positively convex ones of
\cite[Section~9]{ABL}.
In the plane the same happens for non-convex polygons, whose adjoint can meet the interior
\cite[Example~3.2 and Section~3.1]{Polypols}. So $\log\Omega_U$ is not a barrier on a union with pockets. When the tiling fills,
$\Omega_U=\Omega_{\conv X}$ is positive, and the tilewise barriers of Section~\ref{sec:barrier} are not affected.
\end{remark}

Laminarity does give a canonical way to share the pockets among the tiles. For a tile $T_t$ with facet slacks
$s_1,\dots,s_4$ (affine, positive inside), its \emph{pocket pieces} are the convex polytopes
\[
  \Pi_{t,j}=G_t\cap\{s_j\le0\}\cap\bigcap_{i<j}\{s_i\ge0\},\qquad j=1,\dots,4,
\]
keeping those with nonempty interior. Their vertices include \emph{Steiner points}, where split planes cross edges of
the hull.

\begin{proposition}\label{prop:pockets}
For a laminar split tiling with tetrahedral tiles,
\[
  \Omega_{G_t}=\Omega_{T_t}+\sum_j\Omega_{\Pi_{t,j}}\quad\text{for every tile }t,\qquad
  \sum_t\Omega_{G_t}=\Omega_{\conv X},
\]
and therefore $\Omega_U=\Omega_{\conv X}-\sum_{t,j}\Omega_{\Pi_{t,j}}$.
\end{proposition}

\begin{proofcand}
The root cell is $\conv X$, and each split cuts a geometric cell into its two closed halves, so the geometric cells
subdivide $\conv X$. The points of a tile lie in its geometric cell, so $T_t\subseteq G_t$, and the pieces
$\Pi_{t,j}$ together with $T_t$ subdivide $G_t$: a point of $G_t\setminus\interior T_t$ lies in the piece of the first
index $j$ with $s_j\le0$. Both identities are additivity of canonical forms over subdivisions.
\end{proofcand}

\begin{remark}[relation to the literature]\label{rem:lit}
For a hyperplane arrangement $\mathcal A\subset\PP^3$ the pair $(\PP^3,\mathcal A)$ has genus zero, and Brown and
Dupont's canonical form is a linear isomorphism $H_3(\PP^3,\mathcal A)\to\Omega^3_{\log}(\PP^3\setminus\mathcal A)$
compatible with subdivisions and residues \cite[Section~6]{BrownDupont}. With $\mathcal A$ the planes of all faces of
the tiles and of the hull, $U$ is a relative class. This gives Proposition~\ref{prop:union} without general position,
and injectivity says that $\Omega_U$ determines $U$. In the affine chart $\R^3$, with the plane at infinity left out of
$\mathcal A$, the tiles and $U$ are unions of bounded regions. These regions form a basis of
$H_3(\mathbb{C}^3,\mathcal A)$, and the canonical forms are exactly the logarithmic forms whose residues at infinity
vanish \cite[Proposition~3.8 and Section~5]{Pfister}. In the plane, canonical forms of unions along a common boundary and of differences $Y\setminus X$
are $\Omega(Y)\pm\Omega(X)$ \cite[Proposition~2.18]{Polypols}. In the language of \cite{MazzucchelliRaman}, $\conv X$ is
completely monotone; a pocketed union is not convex, so it is not, and its dual measure is signed: the hull's minus the
pocket pieces'.
\end{remark}

\section{When a laminar tiling fills}\label{sec:fill}

\subsection{The fill criterion}\label{sec:fill-criterion}

\begin{proposition}[filling is local]\label{prop:fill}
Let a nonempty set of tetrahedra with vertices in $X$ have pairwise disjoint interiors, with union $U$.
\begin{enumerate}[label=(\alph*)]
\item $U=\conv X$ iff there is no pocket wall: every face of every tetrahedron is shared or lies in $\partial\conv X$.
\item The pocket region $R=\overline{\conv X\setminus U}$ is bounded by the pocket walls and the uncovered hull facets.
In particular every vertex of $R$ is a point of $X$; the Steiner points of the pocket pieces only divide $R$ among the
tiles.
\item Both statements depend only on the chirotope of $X$. Equivalently, $\Omega_{\conv X}-\Omega_U$ has poles exactly
along the pocket walls and the uncovered hull facets; and in the Orlik--Solomon algebra of the oriented matroid $M$ of
$X$, $U=\conv X$ iff $\sum_B\chi(B)\,\partial e_B=\Omega(M,\chi)$, the sum over the tetrahedra and $\Omega(M,\chi)$
the canonical form of \cite[Theorem~2.5]{EurLam}.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) Let $F$ be a pocket wall of $T$. A tetrahedron containing points arbitrarily close to the relative interior of
$F$ on the other side would, being closed, meet $T$ in a relative interior point of $F$; meeting face to face
(proof of Proposition~\ref{prop:union}) it would have $F$ as a face, so $F$ would be shared. Hence points just across
$F$ are not in $U$. Conversely, suppose there is no pocket wall. Around an edge interior to $\conv X$, the tetrahedra
containing it chain through shared faces and, having disjoint interiors, close up into a full turn; around a vertex
interior to $\conv X$, the link is then a closed surface embedded in the sphere, hence all of it. So $U\cap
\interior\conv X$ is open; it is also closed in $\interior\conv X$ and nonempty, and $\interior\conv X$ is
connected. This is the familiar pseudomanifold criterion for triangulations \cite{DRS}.

(b) $\partial R\subseteq\partial U\cup\partial\conv X$, and in general position the two-dimensional parts are the
pocket walls and the uncovered hull facets.

(c) Whether a face is shared, and whether it lies on the hull, are decided by orientation signs. The pole statement
is Proposition~\ref{prop:union}. In the realisable case the Orlik--Solomon algebra maps injectively to rational forms on
the dual space, where $\partial e_B$ becomes the Laplace transform of the cone over the tetrahedron $B$ and
$\Omega(M,\chi)$ that of the cone over $\conv X$ \cite[Section~3]{EurLam}. The Laplace transform is injective.
\end{proofcand}

\begin{proposition}[which point sets admit a fill]\label{prop:which}
$X$ admits a filling laminar split tiling iff $X$ is in convex position and the boundary of $\conv X$ is stacked:
its graph reduces to $K_4$ by repeatedly deleting vertices of degree~$3$. The filling tiling is then the stacking
triangulation, with $n-3$ tetrahedra, and it is unique.
\end{proposition}

\begin{proofcand}
\emph{Every node spans its cell.} In a filling tiling the tiles below a node $\nu$ cover its geometric cell $G_\nu$
and lie in $\conv S_\nu\subseteq G_\nu$, where $S_\nu$ is the node's point set. So $\conv S_\nu=G_\nu$ at every node.

\emph{Splits are cross-sections.} Let $\nu$ be split along $\tau$, with children $\nu_\pm$. Then
$G_{\nu_\pm}=G_\nu\cap H_\tau^\pm=\conv S_{\nu_\pm}$, so every vertex of the polygon $G_\nu\cap H_\tau$ is a point
of $S_\nu$ on $H_\tau$, that is, a corner of $\tau$. Hence $G_\nu\cap H_\tau=\tau$. Its corners lie on
$\partial G_\nu$, so they are vertices of $\conv S_\nu$ (three points of $X$ are never collinear), and its edges lie on
$\partial G_\nu$, so they are edges of $\conv S_\nu$, whose facets are triangles.

\emph{Convex position is necessary.} A point $p$ interior to $\conv X$ is never a corner of a split triangle, so at
every node containing $p$ it lies in the interior of the geometric cell. But the four points of a tile are vertices of
it.

\emph{Stackedness is necessary.} With $X$ in convex position a split triangle is a $3$-cycle of hull edges that is not
a facet, a separating triangle of the hull graph, and the hull graphs of the children are the two sides of the cycle.
A fill ends in tetrahedra, so the hull graph cuts along separating triangles into copies of $K_4$. Cutting off a
piece $K_4$ that is a leaf of this decomposition removes a vertex of degree $3$, so by induction the graph reduces to
$K_4$.

\emph{Sufficiency.} Let $X$ be in convex position with a stacked boundary, $n\ge5$, and let $v$ have degree $3$. Its
neighbours span a separating triangle $\tau$, whose edges are hull edges. A point of $\partial\conv X$ on a plane
through the interior lies on the relative boundary of the cross-section, so $\conv X\cap H_\tau=\tau$. Hence $H_\tau$
separates $v$ from the other points and contains no further point; it is not an inherited facet, and it crosses the
relative interior of no facet of the current hull, in particular of no inherited facet, which is a facet of the cell's
hull \cite[Section~5]{G26}. The children are the tetrahedron $\tau\cup\{v\}$ and a cell in convex position with a stacked
boundary on one point fewer. Induction gives a fill.

\emph{Uniqueness.} A fill has $n-3$ tetrahedra, and the stacking triangulation of a stacked polytope is its only
triangulation with $n-3$ simplices \cite[Section~16.5]{LeeSantos}.
\end{proofcand}

Given $n$, the condition depends only on the face lattice of $\conv X$, which is coarser than the chirotope (convex position means that $\conv X$ has $n$ vertices; the face lattice alone cannot see a point of $X$ inside the hull). For lifted convex
polygons the equivalence ``some split sequence fills iff the lifted hull is stacked'' is \cite[Theorem~B]{G26}, with the
direction ``only if'' going back to Rothschild and Straus through the count of simplices \cite{BDRG04}. For polytopes,
in the language of splits, the criterion is \cite[Remark~4.7]{HJ08}.

\begin{proposition}[the criterion in every dimension]\label{prop:whichk}
Let $X\subset\R^k$, $k\ge3$, be $n$ points in general position (no $k+1$ on a hyperplane), bisected as in
\cite[Definition~5.1]{G26}: splits are spanned by $k$ points of the cell and may not meet the relative interior of an
inherited facet. Then $X$ admits a laminar split tiling by $k$-simplices that fills $\conv X$ iff $X$ is in convex
position and the boundary of $\conv X$ is stacked: its graph reduces to $K_{k+1}$ by repeatedly deleting vertices of
degree~$k$. The filling tiling is then the stacking triangulation, with $n-k$ simplices, and it is unique. Its splits
are exactly the separating simplices of the hulls of the cells, the $k$-sets of vertices that are not facets and all of
whose $(k-1)$-subsets span faces, and none of them meets the relative interior of a facet of its cell's hull.
\end{proposition}

\begin{proofcand}
Write $P=\conv X$; it is simplicial, and the points of $X$ on the affine hull of a face are its vertices.

\emph{Cross-sections.} Let $S\subseteq X$, let a $k$-set $\tau\subseteq S$ have points of $S$ strictly on both sides
of its hyperplane $H$, and let $S^\pm$ be the points of $S$ in the two closed half-spaces. Then $\conv S\cap H=\conv\tau$
iff $\conv S^+\cup\conv S^-=\conv S$, iff $\vol\conv S^++\vol\conv S^-=\vol\conv S$, iff $\tau$ is a separating simplex of
$\conv S$. Indeed, if $\conv S\cap H=\conv\tau$, a point $z=Aa+Bb$ of $\conv S$ on the positive side, with $a\in\conv S^+$
and $b$ in the hull of the points on the negative side, lies between $a$ and the point where $[a,b]$ crosses $H$, which
is in $\conv\tau$; the converse is immediate, and the volumes decide the union because $\conv S^\pm$ have disjoint
interiors. A hyperplane through the interior of a convex body meets its boundary exactly in the relative boundary of the
section; so if $\conv S\cap H=\conv\tau$, the faces $\conv(\tau\setminus u)$ lie in $\partial\conv S$, each in a proper
face, and general position makes them faces. Conversely, if $\tau$ is a separating simplex, $H$ is not a supporting
hyperplane, the relative boundary of $\conv\tau$ lies on the relative boundary of the section $\conv S\cap H$, and a point
of the section outside $\conv\tau$ would put a relative boundary point of $\conv\tau$ strictly inside a segment from a
relative interior point of the section. In this case $H\cap\conv F\subseteq\bigcup_u\conv(\tau\setminus u)$ for every
facet $F$ of $\conv S$, a face of $\conv F$ of lower dimension, so $H$ misses the relative interior of $\conv F$.

\emph{Every node spans its cell; splits are separating simplices.} As in the proof of
Proposition~\ref{prop:which}, in a fill the tiles below a node cover its geometric cell $G_\nu$ and lie in
$\conv S_\nu\subseteq G_\nu$, so $\conv S_\nu=G_\nu$ and $\conv S_{\nu^+}\cup\conv S_{\nu^-}=G_\nu$: every split is a
cross-section, hence a separating simplex of $\conv S_\nu$, and the tiles below each node fill its cell.

\emph{Convex position is necessary.} A point $p$ that is not a vertex of $G_\nu=\conv S_\nu$ is not a corner of the
split, so it lies strictly on one side, where $G_{\nu^\pm}$ coincides with $G_\nu$ near $p$; so $p$ is not a vertex of
the child's hull either. But every point of a tile is a vertex of it.

\emph{Stackedness is necessary.} The tiles are $n-k$ simplices meeting face to face, every $(k-1)$-face lies in at most
two of them, and their dual graph is the split tree \cite[Proposition~5.2]{G26}. Covering $P$, they form a triangulation
whose boundary faces are the facets of $P$. By the counting lemma \cite[Lemma~5.4]{G26} a complex with these properties
and $n-k$ simplices is a stacked ball, so $\partial P$ is the boundary of a stacked ball; removing the vertex of the last
simplex glued, which lies in exactly $k$ boundary facets, repeatedly reduces it to the boundary of a simplex.

\emph{Sufficiency.} Let $n\ge k+2$ and let $v$ lie in exactly $k$ facets, with neighbours $N$. By
\cite[Lemma~6.1]{G26}, $\operatorname{aff}N$ strictly separates $v$ from the other points, $P=\conv(X\setminus
v)\cup\conv(v\cup N)$, and the boundary of $\conv(X\setminus v)$ is that of $P$ with the star of $v$ replaced by $N$,
again stacked. Each $N\setminus u$ lies in the facet $v\cup(N\setminus u)$ and $N$ is not a facet, so $N$ is a separating
simplex. Its hyperplane meets the relative interior of no facet of $P$, and inherited facets are facets of the cell's
hull \cite[Section~5]{G26}; so the split is admissible. Its children are the simplex $v\cup N$ and a cell of the same
kind on one point fewer; induction gives a fill by the stacking triangulation.

\emph{Uniqueness.} A stacked ball has no interior face of dimension at most $k-2$: gluing $v\cup N$ along $N$ leaves every
proper face of $N$ in a boundary facet $(N\setminus u)\cup v$. For $k\ge3$ every edge of the stacking triangulation $K$
therefore lies on $\partial P$, and the graph of $P$ is the graph of $K$, a $k$-tree whose $(k+1)$-cliques are exactly
the $n-k$ simplices of $K$. A fill is a triangulation with $n-k$ simplices, a stacked ball by the counting lemma, whose edges
therefore also lie on $\partial P$; so each of its simplices is a $(k+1)$-clique of the graph of $P$, a simplex of $K$; there are $n-k$ of them, so the fill is $K$.
The same clique argument shows that the separating simplices of $P$ are the interior faces of $K$ of dimension $k-1$; a
split along one cuts $K$ into the stacking triangulations of the two children, so the splits of the fill are exactly the
separating simplices of the cells' hulls, each admissible by the first step.
\end{proofcand}

\begin{corollary}[totally positive configurations]\label{cor:positive}
Label $X=\{x_1,\dots,x_n\}$ so that every maximal minor of the $4\times n$ matrix with columns $(1,x_i)$, taken in
increasing order of columns, is positive. Then $X$ admits a filling laminar split tiling; it is unique, and its tiles
are $\{x_1,x_i,x_{i+1},x_n\}$ for $2\le i\le n-2$. The hull is a cyclic polytope, the amplituhedron
$\mathcal A_{n,1,3}$ of \cite{ArkaniHamedTrnka}, so on the totally positive part of $\mathrm{Gr}(4,n)$ the fill is
one and the same triangulation.
\end{corollary}

\begin{proofcand}
The signs of the minors decide which triples span facets, as for points on the moment curve, so $X$ is in convex
position and the facets of $\conv X$ are given by Gale's evenness condition \cite[Theorem~0.7]{Ziegler}: they are
$\{x_1,x_i,x_{i+1}\}$ and $\{x_i,x_{i+1},x_n\}$. So $x_2$ has degree $3$, with neighbours $x_1,x_3,x_n$, and deleting it
leaves a configuration of the same kind. By induction the boundary is stacked, the vertices are removed in the order
$x_2,x_3,\dots$, and the stacking tetrahedra are $\{x_1,x_i,x_{i+1},x_n\}$. Proposition~\ref{prop:which} gives the fill
and its uniqueness.
\end{proofcand}

\subsection{Frozen cells}\label{sec:frozen}

A terminal cell with more than $k+1$ points is kept as a convex tile, and it may contain a point of $X$ that is not one
of its vertices.

\begin{proposition}[frozen tiles under a stacked boundary]\label{prop:frozen}
Let $X\subset\R^k$, $k\ge3$, be in general position, let the vertices of $\conv X$ have a stacked boundary, with
stacking triangulation $K$, and let the other points of $X$ lie in the interiors of simplices of $K$, those inside the simplex $T$ forming the set
$A_T$. Some laminar split tiling fills $\conv X$ iff at most $k-2$ facets of $T$ lie on $\partial\conv X$ for every $T$
with $A_T\ne\emptyset$, that is, iff every such $T$ shares a facet with at least three other simplices of $K$. Every split
of such a tiling is an interior $(k-1)$-face of $K$, and its tiles are the simplices $T$ of $K$ with $A_T=\emptyset$ and
the frozen cells $T\cup A_T$, each inheriting the facets of $T$ off the hull. When $A_T=\{p\}$ is a single point and
$h$ facets of $T$ lie on the hull, the cell $T\cup\{p\}$ has $\binom{h}{k-1}$ admissible splits, all through $p$.
\end{proposition}

\begin{proofcand}
\emph{Every node spans its cell.} The first two steps of the proof of Proposition~\ref{prop:whichk} use only that the
tiles below a node cover its geometric cell and lie in the hull of its points, so they hold when some tiles are
frozen: in a fill $\conv S_\nu=G_\nu$ at every node $\nu$, and every split is a separating simplex of $\conv S_\nu$, in
particular a set of vertices of $\conv S_\nu$.

\emph{Splits follow the stacking.} For a subtree $A$ of the dual tree of $K$ let $S_A$ be the vertices of its simplices, together with the points of $A_T$ for $T\in A$, and $I_A$ the interior $(k-1)$-faces of $K$ that lie in exactly one
simplex of $A$. By the uniqueness step of Proposition~\ref{prop:whichk}, the separating simplices of a polytope with a
stacked boundary are the interior $(k-1)$-faces of its stacking triangulation, and a split along one cuts the
triangulation into the stacking triangulations of the two sides. Cutting $K$ off along the faces leaving $A$ shows
that $\conv S_A$ is the union of the simplices of $A$, with vertices those of $A$ and stacking triangulation $A$, and that these further points are interior to it. The root carries $(S_K,I_K)=(X,\emptyset)$. If a node carries
$(S_A,I_A)$, its split is a separating simplex $\sigma$ of $\conv S_A$, an interior face of $A$, and its children
carry $(S_{A^\pm},I_{A^\pm})$ for the two subtrees $A^\pm$ obtained by cutting $A$ at $\sigma$: the two closed sides
of the hyperplane $H_\sigma$ contain the vertices of $A^\pm$ and share only those of $\sigma$, and every further point lies on the side of its simplex, so a member of $I_A$ is contained in a side exactly when it lies in a simplex of that side.

\emph{Only the cells $T\cup A_T$ can be frozen.} If $A$ has two or more simplices, let $\sigma$ be an interior face of $A$. By
the cross-section step of the proof of Proposition~\ref{prop:whichk}, $\conv S_A\cap H_\sigma=\sigma$ and $H_\sigma$
meets the relative interior of no facet of $\conv S_A$; it has points on both sides and contains no further point, and
the members of $I_A$ are facets of $\conv S_A$, so the split $\sigma$ is admissible. So every terminal cell of a fill is
a single simplex $T$ of $K$, with $A_T$ added, and splitting along the interior faces of $K$ in any order leads to
these cells.

\emph{The cells $T\cup A_T$.} Such a cell inherits exactly the facets of $T$ off the hull. A hyperplane through $k$ of
its points with points of the cell on both sides has vertices of $T$ strictly on both sides: through a point of $A_T$
it meets the interior of $T$, and otherwise it is a facet hyperplane of $T$, which is one-sided. It misses the relative
interior of the inherited facet $T\setminus q$ only if $q$ is the one vertex of $T$ on its side, which happens for at
most two vertices $q$. So three inherited facets freeze the cell, whatever $A_T$ is. With at most two, let $\{x,y\}$
contain the vertices opposite them and take $p\in A_T$, $p=\sum_v\lambda_vv$ over the vertices of $T$ with all
$\lambda_v>0$. An affine function $f$ vanishing on $p$ and $T\setminus\{x,y\}$ satisfies $\lambda_xf(x)+\lambda_yf(y)=0$,
so its hyperplane separates $x$ from $y$, straddles no inherited facet and is admissible; it meets the interior of $T$,
so it loses volume. If $h$ facets of $T$ lie on the hull, $k+1-h$ are inherited, so the cell is frozen iff $h\le k-2$,
and then the tiles cover $\conv X$. For $A_T=\{p\}$ the hyperplanes through $k$ of the $k+2$ points are the facet
hyperplanes of $T$ and those through $p$ and $T\setminus\{x,y\}$, and the latter is admissible iff $\{x,y\}$
contains every vertex opposite an inherited facet; this is Proposition~\ref{prop:frozencells}(a) for the sides $\{p\}$
and $T$, and it gives $\binom{h}{k-1}$ admissible splits.
\end{proofcand}

The split trees of the fill are the hierarchies of cuts of the dual tree of $K$, one for every way of removing its
edges one at a time.

\begin{remark}[frozen tiles without a stacked boundary]\label{rem:frozen}
Once frozen tiles are kept, a stacked boundary is no longer necessary. Cap each facet of an octahedron with a low
tetrahedron, in general position, and put $p$ inside the octahedron. Deleting the eight apices of the caps, the
vertices of degree $3$, leaves the graph of the octahedron, in which every degree is $4$, so the hull is not stacked.
Cutting the caps off along the facets of the octahedron is admissible at every step and leaves the octahedron with
$p$ as a cell whose eight facets are all inherited. Every plane through three of its seven points is one-sided or
crosses one of them, so the cell is frozen, and the caps with the frozen octahedron fill the hull. The same holds without $p$, and four caps suffice: for the octahedron with vertices $\pm e_1,\pm e_2,\pm e_3$ the four
facets whose sign vectors have an even number of minus signs contain every edge once, and capping a set of facets that
contains every edge freezes the octahedron (Proposition~\ref{prop:anyhull}(b)); with $p$ this gives eleven points.
Eleven is the minimum: for points in general position with exactly $a\ge1$ interior points, a fill
whose hull is not stacked needs at least $10+a$ points in $\R^3$ and $k+5+a$ in $\R^k$ for $k\ge4$, and these numbers are
attained. Deleting the interior points keeps the canonical pieces terminal and leaves a non-simplex frozen cell, so the
convex minimum of Proposition~\ref{prop:convexfrozen} plus $a$ is a lower bound. The four alternating caps attain it in
$\R^3$. For $k\ge4$, cap the circuit $0,e_1,\dots,e_k,(1,1,-1,\dots,-1)$ on its three facets omitting $\{0,3\}$, $\{1,4\}$
and $\{2,5\}$: these facets contain every edge, so the capped core stays frozen with any number of interior points.
Proposition~\ref{prop:anyhull} says which point sets admit a fill in general.
\end{remark}

\begin{proposition}[fills of any hull]\label{prop:anyhull}
Let $X\subset\R^k$, $k\ge3$, be in general position. A \emph{separating simplex} is a set $\tau$ of $k$ vertices of
$\conv X$, not a facet, whose hyperplane meets $\conv X$ exactly in $\conv\tau$.
\begin{enumerate}[label=(\alph*)]
\item The separating simplices have pairwise disjoint relative interiors and cut $\conv X$ into convex pieces without
separating simplices, whose adjacency is a tree. Give each piece the points of $X$ it contains and, as inherited
facets, the separating simplices on its boundary. Some laminar split tiling fills $\conv X$ iff every piece is
terminal: every hyperplane through $k$ of its points with points of the piece on both sides meets the relative interior
of an inherited facet. The fill is then unique, its tiles are the pieces, and its split trees are the hierarchies of
cuts of the tree.
\item A set $C\subset\R^k$ of more than $k+1$ points in general position is a frozen tile of a fill of some larger set
iff $\conv C$ has no separating simplex; it suffices to cap, by low simplices, a set of facets of $\conv C$ that
contains every edge.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) By the first two steps of the proof of Proposition~\ref{prop:whichk}, every split of a fill is a cross-section of
its cell's hull. A split adds only its own facet, whose proper faces are faces of the hull it splits, so every face of
dimension at most $k-2$ of a cell's hull is a face of $\conv X$, and a cross-section of a cell is a separating simplex of
$\conv X$. A separating hyperplane crosses no edge of $\conv X$, since the section would get a vertex outside $\tau$, and
every edge of a separating simplex is an edge of $\conv X$, as $k\ge3$; so another separating simplex lies in one closed
side, and the relative interiors are disjoint. Cutting along all of them, in any order, gives the same pieces and a
tree of adjacencies. A terminal cell of a fill contains no uncut separating simplex, which would be an admissible
split, and in a piece every admissible split loses volume. (b) An inherited facet is a facet of the cell's hull, and a
separating simplex meets the relative interior of none, so it is admissible. Conversely, cap the chosen facets one at
a time by low simplices in general position, and cut the caps off in the reverse order; every cut is a cross-section.
An admissible split of the remaining cell would cross no hull edge, since every edge lies in an inherited facet, so the
vertices of its section would be hull vertices on the hyperplane: at most $k$ by general position and at least $k$, so
the section would be a separating simplex.
\end{proofcand}

\begin{proposition}[frozen cells of $k+2$ points]\label{prop:frozencells}
Let $X\subset\R^k$ be in general position and let a cell $C$ of $k+2$ points, with inherited facets $I$, be reached by
admissible splits. Write its affine dependence as $\sum_{s\in C}c_s(1,x_s)=0$, every $c_s\ne0$, with sides
$P=\{s:c_s>0\}$ and $N=\{s:c_s<0\}$, and call $C\setminus g$, for $g\in I$, an \emph{inherited pair}.
\begin{enumerate}
\item[(a)] Every inherited pair has one point on each side, and $C\setminus\{x,y\}$ is an admissible split iff $x$ and $y$
lie on the same side and $\{x,y\}$ meets every inherited pair. So $C$ is frozen iff each side has at most one point or at
least three points in inherited pairs. Frozenness depends only on the chirotope; a frozen cell in convex position has
both sides of size at least three, so $k\ge4$; and in the plane a frozen cell of four points is a triangle with a point
inside and all three edges inherited.
\item[(b)] A frozen $C$ admits a split after some motion of the points along which every earlier split stays admissible
with the same children iff $C=T\cup\{p\}$ with $p$ inside the simplex $T$ and some facet $T\setminus v$ of $T$ not
inherited. Moving $p$ out through that facet, across the one hyperplane $\operatorname{aff}(T\setminus v)$, leaves
$T\setminus v$ as the only admissible split.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) An inherited facet $g$ entered as the split facet of an ancestor, and the cell lies in one closed side of
$\operatorname{aff}g$, so both points of $C\setminus g$ lie strictly on one side of it. Applying an affine function $h$
that vanishes on $\operatorname{aff}(C\setminus\{x,y\})$ to the dependence gives $c_xh(x)+c_yh(y)=0$, so $x$ and $y$ are
separated by that hyperplane iff $c_xc_y>0$. Hence inherited pairs are opposite-side; $C\setminus\{x,y\}$ has points on
both sides iff $x$ and $y$ are on the same side, and is then not inherited; and it straddles the inherited facet
$C\setminus\{u,w\}$ exactly when $\{x,y\}$ misses $\{u,w\}$. Writing $B_S$ for the points of the side $S$ in inherited
pairs, a pair in $S$ passes iff it contains $B_S$, which leaves a split iff $|S|\ge2$ and $|B_S|\le2$. Every decision
reads only orientation signs. A side of one point puts that point inside the simplex of the others, which convex position
forbids, and a side of two points is never blocked; in the plane this leaves a triangle and a point with all three pairs
inherited.

(b) Along such a motion no ancestor's split hyperplane passes through a point of its node, so $c_u$ keeps its sign for
every $u$ in an inherited pair: the sets $B_P$ and $B_N$ never change, and only points lying on every inherited facet can
change side. So a cell with $|B_S|\ge3$ on both sides, or with one side $\{p\}$ and every vertex of $T$ in an inherited
pair, stays frozen. If $C=T\cup\{p\}$ and $T\setminus v$ is not inherited, $v$ is in no pair. Move $p$ to $b+\varepsilon
(b-p)$, with $b$ the barycentre of $T\setminus v$: inside $T$ no ancestor hyperplane is met, $b$ lies on none (otherwise
$T\setminus v$ would be an ancestor split, hence inherited), and only the orientation of $C\setminus v$ changes. The sides
become $\{p,v\}$ and $T\setminus v$, and the one admissible split is $T\setminus v$.
\end{proofcand}

\begin{proposition}[frozen cells in convex position]\label{prop:convexfrozen}
For point sets in convex and general position, the smallest that admit a split sequence ending at a frozen cell have
ten points in $\R^3$ and $k+5$ points in $\R^k$ for every $k\ge4$; the smallest frozen cells have six points in $\R^3$
and $k+2$ in $\R^k$, $k\ge4$. In $\R^3$, cutting low caps off four facets of an octahedron that contain every edge leaves
the octahedron frozen.
\end{proposition}

\begin{proofcand}
Each split adds at most one inherited facet, and each child loses a point, so a cell of $m$ points reached from $n$ points
has at most $n-m$ inherited facets. A cell in convex position that is not a simplex and has at most two inherited
facets $G$, $H$ has an admissible split: when $G$ and $H$ share $k-1$ vertices, with $g$, $h$ affine functions nonnegative
on the cell and vanishing on $G$, $H$, and $x$ a vertex off both, the hyperplane of $h(x)g-g(x)h$ is one; otherwise the
cone of affine functions vanishing on the common vertices, nonpositive on $G\setminus H$ and nonnegative on $H\setminus G$,
is full-dimensional and pointed, and an extreme ray other than those of $g$ and $-h$ gives one. So a frozen cell has at
least three inherited facets. By Proposition~\ref{prop:frozencells}(a) a frozen cell of $k+2$ points in convex position
has both sides of size at least three, so $k\ge4$, and the cell $0,e_1,\dots,e_k,(1,1,-1,\dots,-1)$ with three inherited
facets, opposite pairs matching $0$, $e_1$, $e_2$ to three of the other points, is frozen; small caps on those facets give
$k+5$ points, the least possible. In $\R^3$ a cell of five points in convex position is never frozen, and a finite
classification of the order types of six points in convex position, by the signs of a rank-two Gale dual (sixteen of
the $64$ sign words are convex, four with octahedral hull), shows that a frozen six-point cell needs four inherited
facets, while larger cells need three; so at least ten points, which the octahedron with four caps attains: each of the
twelve planes through three of its vertices with vertices on both sides crosses one of the four facets.
The complete sign-word table, minimum blocking families, and an exact checker are given in Appendix~\ref{app:gale-six}.
\end{proofcand}

\subsection{Conditioning of the positive fill}\label{sec:conditioning}

For totally positive configurations the fill is always the same triangulation (Corollary~\ref{cor:positive}).
How well conditioned can its worst tile be? The answer rests on a bound for one tetrahedron in terms of one
dihedral angle.

\begin{lemma}[conditioning from one dihedral angle]\label{lem:dihedral}
For a tetrahedron $T$ let $\kappa(T)$ be the largest spectral condition number of the edge matrix
$[v_1-v_0,v_2-v_0,v_3-v_0]$ over the choice of the vertex $v_0$. Let $\theta_0=\arccos\frac13$, and for
$0<\theta\le\theta_0$ put $t=\sin^2\frac\theta2$ and
\begin{equation}\label{eq:kcond}
k(\theta)^2=\frac{1+2t+\sqrt{1-4t+12t^2}}{2t}.
\end{equation}
If $T$ has a dihedral angle at most $\theta$ at some edge, then $\kappa(T)\ge k(\theta)$, with equality iff that
angle is $\theta$ and $T$ is similar to the tetragonal disphenoid
\[
D_\theta=\conv\{(0,0,-\sigma),(0,0,\sigma),(\gamma,-\sigma,0),(\gamma,\sigma,0)\},\qquad
\sigma=\sin\tfrac\theta2,\ \gamma=\cos\tfrac\theta2,
\]
whose first edge has dihedral angle $\theta$ and, like the opposite edge, length $2\sigma$, while its four other
edges have length $\sqrt{1+\sigma^2}$. The function $k$ is strictly decreasing on $(0,\theta_0]$, $k(\theta_0)=2$
with $D_{\theta_0}$ the regular tetrahedron, and $k(\theta)>\csc\frac\theta2>\cot\frac\theta2$.
\end{lemma}

\begin{proofcand}
\emph{Gradients.} Let $T$ have vertices $v_0,\dots,v_3$, and let $g_0,\dots,g_3\in\R^3$ be the gradients of its
barycentric coordinates $\lambda_0,\dots,\lambda_3$, affine functions with $\sum_j\lambda_j=1$; so $\sum_jg_j=0$,
and $g_j$ is an inward normal of the face $\lambda_j=0$. For $j\ne i$, $\lambda_j(x)=g_j\cdot(x-v_i)$, so
$g_j\cdot(v_k-v_i)=\delta_{jk}$ for $j,k\ne i$: the matrix with columns $g_j$, $j\ne i$, is $E_i^{-T}$ for the
edge matrix $E_i$ at $v_i$. Inversion and transposition invert the singular values, so
$\kappa(E_i)^2=\mu_{\max}(G_i)/\mu_{\min}(G_i)$, where $G_i$ is the Gram matrix of the $g_j$, $j\ne i$, and
$\mu_{\max},\mu_{\min}$ are the extreme eigenvalues.

Let the edge $v_0v_1$ have dihedral angle $\theta\le\theta_0$. The faces $\lambda_2=0$ and $\lambda_3=0$ meet
there, and their inward normals make the angle $\pi-\theta$, so $g_2\cdot g_3=-|g_2||g_3|\cos\theta$. Scaling $T$
scales all gradients by one factor and changes no condition number, so we may take $|g_2||g_3|=1$. Write
$c=\cos\theta\in[\frac13,1)$, $u=g_2$, $v=g_3$, $x=|u|^2$, $y=|v|^2=1/x$, $S=x+y\ge2$, $P=u+v$, $z=(g_0-g_1)/2$
and $h=|z|^2$, so that $g_0=-P/2+z$, $g_1=-P/2-z$, $|P|^2=S-2c$, $P\cdot u=x-c$ and $P\cdot v=y-c$. Put
\[
\Delta=\frac{1-c^2}2,\qquad \ell=\frac{2-c-\sqrt{3c^2-4c+2}}2,\qquad q=\frac{1+c}\ell,\qquad h_0=\frac{1+c}2 .
\]
Here $\ell$ is the smaller root of
\begin{equation}\label{eq:ell}
\ell^2-(2-c)\ell+\Delta=0,
\end{equation}
and $0<\ell<1-c$, because the roots are positive and the quadratic takes the value $-(1-c)^2/2$ at $1-c$. With
$c=1-2t$, rationalising gives $q=k(\theta)^2$. We show that $\kappa(T)^2\le q$ forces $T$ to be similar to
$D_\theta$; since $\kappa(D_\theta)=k(\theta)$ (last step), this gives the inequality and its equality case. So
assume $\kappa(T)^2\le q$, that is, $\mu_{\min}(G_i)\ge\mu_{\max}(G_i)/q$ for every $i$.

\emph{The two ends of the edge give $h\ge h_0$.} In $G_0$ (Gram matrix of $g_1,u,v$) and $G_1$ (of $g_0,u,v$) the
unit coefficient vector $(0,1,-1)/\sqrt2$ has Rayleigh quotient $S/2+c\ge1+c$, so $\mu_{\min}(G_0)$ and
$\mu_{\min}(G_1)$ are at least $(1+c)/q=\ell$, and the average $M=(G_0+G_1)/2$ satisfies $M\succeq\ell I$, where
\[
M=\begin{pmatrix} h+\frac{S-2c}4 & -\frac{x-c}2 & -\frac{y-c}2\\[2pt] -\frac{x-c}2 & x & -c\\[2pt] -\frac{y-c}2 & -c & y\end{pmatrix}
=\begin{pmatrix} h+\frac{|P|^2}4 & -\frac12(B\mathbf 1)^T\\[2pt] -\frac12B\mathbf 1 & B\end{pmatrix},\qquad
B=\begin{pmatrix}x&-c\\-c&y\end{pmatrix},\ \mathbf 1=\begin{pmatrix}1\\1\end{pmatrix}.
\]
The block $B-\ell I$ is positive semidefinite, and in fact positive definite: if $Bw=\ell w$ with $w\ne0$, then
$cw_2=(x-\ell)w_1$ and $cw_1=(y-\ell)w_2$ with $c>0$ and $x-\ell,y-\ell\ge0$, so both coordinates of $w$ are
nonzero and of one sign, and
$(B\mathbf 1)\cdot w=\mathbf 1\cdot Bw=\ell(w_1+w_2)\ne0$; the quadratic form of $M-\ell I$ at $(a,w)$ is then
$a^2(M_{11}-\ell)-a\ell(w_1+w_2)$, negative for small $a$ of a suitable sign. So the Schur complement of
$B-\ell I$ in $M-\ell I$ is nonnegative:
$h+\frac{S-2c}4-\ell\ge\frac14\mathbf 1^TB(B-\ell I)^{-1}B\mathbf 1$. Using
$B^2(B-aI)^{-1}=B+aI+a^2(B-aI)^{-1}$ and $\mathbf 1^T(B-aI)^{-1}\mathbf 1=(S+2c-2a)/D_a(S)$, where
$D_a(S)=\det(B-aI)=1-c^2-aS+a^2$, this reads
\[
h\ge H(\ell,S),\qquad H(a,S)=\frac{3a}2+\frac{a^2(S+2c-2a)}{4D_a(S)} .
\]
A direct computation gives, for every $a$,
\[
H(a,S)-H(a,2)=\frac{a^2(S-2)\bigl(1-(c-a)^2\bigr)}{4D_a(S)D_a(2)},
\]
and \eqref{eq:ell} gives $H(\ell,2)=h_0$. At $a=\ell$ every factor on the right is nonnegative: $S\ge2$,
$D_\ell(S)=\det(B-\ell I)>0$, $D_\ell(2)=(1-c-\ell)(1+c-\ell)>0$ and $|c-\ell|<1$. Hence $h\ge h_0$, with equality
only if $S=2$.

\emph{The two opposite vertices give $h\le h_0$.} In $G_2$ (Gram matrix of $g_0,g_1,v$) the unit vector
$(1,-1,0)/\sqrt2$ has Rayleigh quotient $|g_0-g_1|^2/2=2h$, so $\mu_{\max}(G_2)\ge2h$; and the compression of $G_2$
to the span of $(1,1,0)/\sqrt2$ and $(0,0,1)$ is
\[
C_y=\begin{pmatrix}\frac{S-2c}2&-\frac{y-c}{\sqrt2}\\[2pt] -\frac{y-c}{\sqrt2}&y\end{pmatrix},\qquad
\det C_y=\frac{xy-c^2}2=\Delta,\qquad \operatorname{tr}C_y=\frac{x+3y}2-c,
\]
and for $G_3$ the same holds with $x$ and $y$ exchanged. The two traces add up to $2S-2c$, so one of them is at
least $S-c\ge2-c$. The smaller eigenvalue of a positive definite $2\times2$ matrix with determinant $\Delta$ and
trace $\tau$ is $f(\tau)=2\Delta/(\tau+\sqrt{\tau^2-4\Delta})$, decreasing in $\tau$, and $f(2-c)=\ell$ by
\eqref{eq:ell}. By interlacing the corresponding $G_j$ has $\mu_{\min}(G_j)\le f(\operatorname{tr})\le\ell$, while
$\mu_{\max}(G_j)\ge2h$; so $2h\le q\ell=1+c$, that is, $h\le h_0$.

Together, $h=h_0$ and $S=2$, so $x=y=1$.

\emph{Equality.} Now $M$ has diagonal $(1,1,1)$, entry $-c$ at $(2,3)$ and $-(1-c)/2$ at the other off-diagonal
places. It preserves the span of $e_1$ and $(0,1,1)/\sqrt2$, on which it acts by
$\begin{psmallmatrix}1&-(1-c)/\sqrt2\\-(1-c)/\sqrt2&1-c\end{psmallmatrix}$, of trace $2-c$ and determinant $\Delta$;
so $M$ has an eigenvector $w=(w_1,w_2,w_2)$ for the eigenvalue $\ell$, with $w_1\ne0$ because $1-c\ne0$. The
matrices $G_0-\ell I$ and $G_1-\ell I$ are positive semidefinite and $w^T(G_0-\ell I)w+w^T(G_1-\ell I)w=0$, so both
annihilate $w$ and $(G_0-G_1)w=0$. The last two rows of $G_0-G_1$ are $-2(z\cdot u)e_1^T$ and $-2(z\cdot v)e_1^T$,
so $z\perp u,v$. This determines the Gram matrix of $g_0,\dots,g_3$: all four have length $1$
($|g_0|^2=|P|^2/4+h=\frac{1-c}2+\frac{1+c}2$), the opposite pairs $g_0,g_1$ and $g_2,g_3$ have inner product
$|P|^2/4-h=-c$ and $-c$, and the four other pairs have $-P\cdot u/2=-(1-c)/2$. A Gram matrix determines
$g_1,g_2,g_3$ up to an orthogonal map, hence $E_0=[g_1,g_2,g_3]^{-T}$ and $T$ up to a similarity. For $D_\theta$,
with its vertices in the order displayed, the gradients are
\[
\frac{(-\sigma,0,-\gamma)}{2\sigma\gamma},\quad \frac{(-\sigma,0,\gamma)}{2\sigma\gamma},\quad
\frac{(\sigma,-\gamma,0)}{2\sigma\gamma},\quad \frac{(\sigma,\gamma,0)}{2\sigma\gamma},
\]
all of length $1/(2\sigma\gamma)$, with opposite pairs at inner product $(\sigma^2-\gamma^2)/(2\sigma\gamma)^2$ and
the other pairs at $-\sigma^2/(2\sigma\gamma)^2$; as $\sigma^2-\gamma^2=-c$ and $\sigma^2=(1-c)/2$, this is the same
Gram matrix up to scale. So $T$ is similar to $D_\theta$.

\emph{The disphenoid.} The dihedral angle of $D_\theta$ at the edge on the $z$-axis is the angle between the
half-planes through that axis and the points $(\gamma,\mp\sigma,0)$, which is $\theta$. The reflections in the
planes $y=0$ and $z=0$ and the isometry $(x,y,z)\mapsto(\gamma-x,z,y)$, which exchanges the two edges of length
$2\sigma$, act transitively on its vertices, so all four edge matrices have the same singular values. At the vertex
$(0,0,-\sigma)$, with $t=\sigma^2$, the Gram matrix of the edges to $(0,0,\sigma)$, $(\gamma,-\sigma,0)$ and
$(\gamma,\sigma,0)$ is
\[
\begin{pmatrix}4t&2t&2t\\2t&1+t&1-t\\2t&1-t&1+t\end{pmatrix},
\]
with eigenvector $(0,1,-1)$ for the eigenvalue $2t$ and, on the symmetric vectors, the eigenvalues
$1+2t\pm\sqrt{1-4t+12t^2}$. The smallest is $2t$ iff $\sqrt{1-4t+12t^2}\le1$, that is, $t\le\frac13$, that is,
$\theta\le\theta_0$; so $\kappa(D_\theta)^2=(1+2t+\sqrt{1-4t+12t^2})/(2t)=k(\theta)^2$, and $D_{\theta_0}$, with all
six edges of length $2/\sqrt3$, is the regular tetrahedron with $k(\theta_0)=2$.

\emph{Monotonicity and the one-base bound.} With $\tau=1/(2t)$, $k(\theta)^2=1+\tau+\sqrt{(\tau-1)^2+2}$, which
increases strictly with $\tau$ since $|\tau-1|<\sqrt{(\tau-1)^2+2}$, while $\tau$ decreases strictly with
$\theta$; so $k$ is strictly decreasing. If $T$ has an angle $\theta'\le\theta$ at the edge, then
$\kappa(T)\ge k(\theta')\ge k(\theta)$, and equality forces $\theta'=\theta$ and $T\sim D_\theta$. Finally
$\sqrt{1-4t+12t^2}>1-2t$ for $t>0$, so $k(\theta)^2>1/t=\csc^2\frac\theta2>\cot^2\frac\theta2$.
\end{proofcand}

The bound $\cot\frac\theta2$ is what a single vertex of the edge gives: for $v_0$ at one end, the edge matrix is
block upper triangular in an orthonormal basis whose first vector points along the edge, with a $2\times2$ block
$B$ formed by the projections of the other two edges onto the orthogonal plane, which make the angle $\theta$;
$B$ is a submatrix of $E_0$ and $B^{-1}$ a block of $E_0^{-1}$, so $\kappa(E_0)\ge\kappa(B)\ge\cot\frac\theta2$,
since two vectors at an angle $\theta\le\pi/2$ have condition number at least $\cot\frac\theta2$. This is sharp
for one vertex: for $v_0=(0,0,0)$, $v_1=(1,0,0)$, $v_2=(0,1,0)$, $v_3=(0,\cos\theta,\sin\theta)$ the Gram matrix
at $v_0$ has eigenvalues $1$ and $1\pm\cos\theta$, so $\kappa(E_0)=\cot\frac\theta2$. The lemma uses all four
vertices, and its bound is strictly larger.

\begin{proposition}[conditioning of the positive fill]\label{prop:conditioning}
In the setting of Corollary~\ref{cor:positive}, let $I_n$ be the infimum of $\max_i\kappa(\{x_1,x_i,x_{i+1},x_n\})$
over all configurations of $n$ points with positive minors. Then $I_5=2$, attained exactly when both tiles are
regular tetrahedra, for instance by the regular triangular bipyramid; and for $n\ge6$, with $m=n-3$ and
$t=\sin^2\frac{\pi}{2m}$,
\[
I_n=K_m:=k\Bigl(\frac\pi m\Bigr)=\sqrt{\frac{1+2t+\sqrt{1-4t+12t^2}}{2t}},
\]
not attained: every configuration has $\max_i\kappa>K_m$, and $K_m$ is the limit along configurations whose
tiles tend to $m$ congruent copies of the disphenoid $D_{\pi/m}$ arranged around the edge $x_1x_n$. In particular
$K_3=\sqrt{3+\sqrt3}$, and
\[
K_m=\frac{2m}\pi+\frac\pi{12m}+\frac{367\pi^3}{2880m^3}+O(m^{-5}),\qquad
I_n-\cot\frac\pi{2m}=\frac\pi{4m}+\frac{25\pi^3}{192m^3}+O(m^{-5}).
\]
\end{proposition}

\begin{proofcand}
\emph{Lower bound, $n\ge6$.} All $m$ tiles contain the hull edge $x_1x_n$ and have disjoint interiors, so their
dihedral angles at that edge add up to at most the hull's, which is less than $\pi$; one of them, $\varphi$, is less
than $\pi/m\le\pi/3<\theta_0$. By Lemma~\ref{lem:dihedral} and the strict monotonicity of $k$, that tile has
$\kappa\ge k(\varphi)>k(\pi/m)=K_m$. So $\max_i\kappa>K_m$ for every configuration, and $I_n\ge K_m$.

\emph{The double fan.} Let $\sigma=\sin\frac\pi{2m}$ and take
\[
p_1=(0,0,-\sigma),\qquad p_{j+2}=\Bigl(\cos\frac{j\pi}m,\sin\frac{j\pi}m,0\Bigr)\ (0\le j\le m),\qquad p_n=(0,0,\sigma).
\]
The tetrahedra $\{p_1,p_i,p_{i+1},p_n\}$ are the cones from $p_1$ and $p_n$ over the triangles from the origin to
the sides of the semicircular polygon $p_2\cdots p_{n-1}$; each has dihedral angle $\pi/m$ at $p_1p_n$ and is
congruent to $D_{\pi/m}$, so $\kappa=K_m$ for all of them. Let $H$ be the $4\times n$ matrix with columns
$(1,p_i)$. Its maximal minors, in increasing column order, are nonnegative: four points of the arc are coplanar;
with $p_1$ or $p_n$ and three arc points the minor is $\sigma$ times the orientation determinant of three points
in counterclockwise order on a circle; with both ends and two arc points at angles $\theta_i<\theta_j$ it is
$2\sigma\sin(\theta_j-\theta_i)\ge0$. The zero minors (the four-subsets of the arc, and $\{1,2,n-1,n\}$) put this
configuration on the boundary of the positive region, so Corollary~\ref{cor:positive} does not apply to it
directly; we approach it from inside.

\emph{Positive approximation.} Let $L_\varepsilon$ be the $n\times n$ lower bidiagonal matrix with unit diagonal
and subdiagonal $\varepsilon>0$, $A_\varepsilon=L_\varepsilon L_\varepsilon^T$ and $S_\varepsilon=A_\varepsilon^N$
with $N=4(n-4)$. A nonzero minor of a bidiagonal matrix is a single monomial in its entries, so all minors of
$L_\varepsilon$ and $L_\varepsilon^T$ are nonnegative, and by the Cauchy--Binet formula so are those of
$A_\varepsilon$. Its $4\times4$ minor with rows $J$ and columns $I$ is positive when $I=J$ (the term $K=J$ of
Cauchy--Binet is $1$) and when $I$ arises from $J$ by moving one element one step to the right or left (the term
$K=J$, respectively $K=I$, is $\varepsilon$). Any two four-subsets of $\{1,\dots,n\}$ are joined by a chain of
exactly $N$ such moves: the $k$-th smallest elements of both lie in $\{k,\dots,n-4+k\}$, so moving each element to
its target, one at a time and in an order that avoids collisions, takes at most $N$ steps, and the chain is padded
with the move $I=J$. The matrix of $4\times4$ minors of $S_\varepsilon$ is the $N$-th power of that of
$A_\varepsilon$, again by Cauchy--Binet, so every $4\times4$ minor of $S_\varepsilon$ is positive; and
$S_\varepsilon\to I$ as $\varepsilon\to0$. Every maximal minor of $HS_\varepsilon$ is
$\sum_J\det H_J\det(S_\varepsilon)_{J,I}$, a sum of nonnegative terms with at least one positive, hence positive.
The first row of $HS_\varepsilon$ is positive; dividing each column by its first entry gives columns
$(1,x_i(\varepsilon))$ with all ordered minors positive and $x_i(\varepsilon)\to p_i$. By
Corollary~\ref{cor:positive} the fill of $X(\varepsilon)$ has the tiles $\{x_1,x_i,x_{i+1},x_n\}(\varepsilon)$,
whose edge matrices converge to those of the fan's tiles, which are invertible; the condition number is continuous
there, so $\max_i\kappa(X(\varepsilon))\to K_m$. Hence $I_n\le K_m$, and with the lower bound $I_n=K_m$, not
attained.

\emph{$n=5$.} Every tetrahedron has a dihedral angle at most $\theta_0$: if every pair of its barycentric
gradients had $g_i\cdot g_j>-|g_i||g_j|/3$, then with $a_i=|g_i|$,
\[
0=\Bigl|\sum_ig_i\Bigr|^2>\sum_ia_i^2-\frac23\sum_{i<j}a_ia_j=\frac{4\sum_ia_i^2-(\sum_ia_i)^2}3\ge0,
\]
the last step by the Cauchy--Schwarz inequality for four terms. So each of the two tiles has
$\kappa\ge k(\theta_0)=2$ by Lemma~\ref{lem:dihedral}, with equality iff its angle there is $\theta_0$ and it is
regular. The regular triangular bipyramid
\[
x_1=(0,0,0),\quad x_2=\bigl(\tfrac12,\tfrac{\sqrt3}6,\sqrt{\tfrac23}\bigr),\quad x_3=(1,0,0),\quad
x_4=\bigl(\tfrac12,\tfrac{\sqrt3}6,-\sqrt{\tfrac23}\bigr),\quad x_5=\bigl(\tfrac12,\tfrac{\sqrt3}2,0\bigr)
\]
has ordered minors $\frac{\sqrt2}3,\frac{\sqrt2}2,\frac{\sqrt2}3,\frac{\sqrt2}2,\frac{\sqrt2}3$ for the columns
$1234,1235,1245,1345,2345$, and its tiles $\{x_1,x_2,x_3,x_5\}$ and $\{x_1,x_3,x_4,x_5\}$ are regular unit
tetrahedra on the two sides of their common face; so $I_5=2$ is attained. (The formula $K_m$ is not meant for
$m=2$: the eigenvalue $2t$ is the smallest only for $t\le\frac13$.)

\emph{Asymptotics.} With $\alpha=\pi/(2m)$ and $t=\sin^2\alpha$, expanding \eqref{eq:kcond} gives
$K_m=\csc\alpha+\sin^3\alpha+O(\alpha^5)$, and $\csc\alpha=\alpha^{-1}+\alpha/6+7\alpha^3/360+O(\alpha^5)$,
$\cot\alpha=\alpha^{-1}-\alpha/3-\alpha^3/45+O(\alpha^5)$; substituting $\alpha=\pi/(2m)$ gives the two expansions.
\end{proofcand}

Computations (Section~\ref{sec:computations}) find positive configurations whose worst tile agrees with
$K_{n-3}$ to four decimal places, and the regular cyclic configuration well above it.

\subsection{Flips}\label{sec:flips}

\begin{remark}[flips and cluster algebras]\label{rem:flips}
Contracting an interior face of a laminar tiling of points in $\R^k$ merges its two tiles into one cell of $k+2$
points; a \emph{flip} re-splits that cell so that the result is again a laminar tiling, and a face with no flip is
\emph{frozen}. If the affine dependence of the $k+2$ points has sides of sizes $p$ and $q$, the cell has exactly
$\binom p2+\binom q2$ laminar splittings, any two related by a flip, and those that fill it are the splittings along
a side of size two: a split facet $C\setminus\{x,y\}$ separates $x$ from $y$ iff they lie on the same side of the
dependence. For $k=2$ and points in convex position every triangulation is laminar, every interior edge has exactly
one flip, and the flip graph and the poset of contractions are the graph and the face lattice of the associahedron
\cite{DRS}: the type~$A$ cluster structure \cite{FominZelevinsky}, with the boundary edges as frozen variables. For
any reference point $z$ the minors $\Delta(z,i,j)=\det(x_i-z,x_j-z)$ satisfy the exchange relation
$\Delta(z,i,k)\Delta(z,j,l)=\Delta(z,i,j)\Delta(z,k,l)+\Delta(z,i,l)\Delta(z,j,k)$ across every flip, and, for labels in counterclockwise
order, all of them are positive exactly when $z$ lies beyond the edge $\{1,n\}$ and strictly beneath every other edge, that
is, when $\Delta(z,1,n)>0$ and $\Delta(z,i,i+1)>0$ for $1\le i<n$. Off convex position flip graphs can be disconnected: a
non-convex quadrilateral cannot take its other diagonal, but it re-splits through its interior point, moving a pocket,
unless both such splits duplicate or straddle a shared face or fail the laminar test. For $k=3$ the pattern breaks.
In the seven- and eight-point sets computed a face has between none and two flips (in these computations three occur only for a lone five-point cell in convex position; a five-point cell with one point inside the tetrahedron of the others has sides $1$ and $4$,
so five flips per face), frozen faces are common ($69$ to $84$ in the seven-point sets, $606$ to $880$ with eight points),
flip graphs disconnect at eight points, the eight-point stacked star is an isolated tiling, and the poset of
contractions is not a face lattice. The three-term relation, through the common point of the two split facets, holds
exactly on the flips between the filling splitting of a five-point cell and one of its three pocketed ones; and across
any flip the canonical form changes by pocket forms, $\Omega_{U'}=\Omega_U+\Omega_{P}-\Omega_{P'}$, with $P$ and $P'$
the parts of the merged cell left uncovered before and after. On the moment curve the laminar fill is the triangulation
of the cyclic polytope induced by the upper hull of the lift $t\mapsto t^4$ (the lower hull gives the other
extreme triangulation), and the only laminar tiling that is a triangulation. In
dimensions $4$, $5$ and $6$ ($72$ point sets with $k+2$ to $k+5$ points) the picture is that of $k=3$: frozen faces
appear from $k+3$ points, flip graphs disconnect and frozen cells appear at $k+5$, a face whose merged cell has $k+2$ points has
$\binom p2+\binom q2-1$ flips (sides of $p$ and $q$ points) while from $k+3$ points on no face has more than $k-1$,
the three-term relation holds exactly on the flips that replace both tiles, and the canonical-form identity on every
flip; each stacked point set has exactly one fill, and the moment curve has none, as Proposition~\ref{prop:whichk}
predicts. So the laminar pattern of one exchange per face is exact for convex planar configurations, and pockets break it in
every higher dimension computed. This concerns laminar flips: for triangulations of the even-dimensional cyclic
polytopes $C(m,2d)$ a cluster-type exchange structure does exist, in which a bistellar flip exchanges one interior
$d$-simplex \cite{OppermannThomas}; for $2d\ge4$ these polytopes are $2$-neighborly, so no laminar split sequence
fills them \cite[Proposition~3.4]{HJ08}.
\end{remark}

\section{The barrier and its focus}\label{sec:barrier}

On a convex polytope $P=\{x:\langle a_F,x\rangle\le b_F\}$ with $m$ irredundant facets put $s_F=b_F-\langle a_F,x\rangle$
and, for weights $w_F>0$, $\Phi_w=-\sum_Fw_F\log s_F$.

\begin{proposition}\label{prop:barrier}
\begin{enumerate}[label=(\alph*)]
\item On a tetrahedron, $\Phi_{\mathbf 1}=\log\Omega_T+\mathrm{const}$. So its focus is the minimiser of the canonical
density, the centroid, and its level sets are level sets of $\Omega_T$.
\item On a polytope, $\alpha_P=\Omega_P\prod_Fs_F$ is a polynomial of degree at most $m-4$, positive on
$\interior P$, the adjoint \cite{Warren}, and $\Phi_{\mathbf 1}=\log\Omega_P-\log\alpha_P+\mathrm{const}$.
\item $\Phi_w$ is strictly convex with a unique minimiser, the $w$-weighted analytic centre. On a tetrahedron it is
$\sum_v(w_v/\sum w)\,v$, where $w_v$ is the weight of the face opposite $v$.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) $s_i=\kappa_i\lambda_i$ with $\kappa_i>0$, and~\eqref{eq:simplex}. (b) $\Omega_P$ has at most simple poles on the
facet planes and density homogeneous of degree $-4$, so $\Omega_P\prod_Fs_F$ is a polynomial of degree at most $m-4$.
(c) The Hessian $\sum_Fw_Fa_Fa_F^{\mathsf T}/s_F^2$ is definite, because the normals of a bounded polytope span. On a
tetrahedron $\Phi_w=-\sum_iw_i\log\lambda_i+\mathrm{const}$, minimised on $\sum\lambda_i=1$ at $\lambda_i=w_i/\sum w$.
\end{proofcand}

The weighted analytic centre is a maximum-likelihood estimate: $-\Phi_w$ is the log-likelihood of a linear model with
data $w$ \cite{CHKS}. The master function $\prod_F|l_F|^{w_F}$ has, for positive weights, exactly one critical point
in each bounded region of the arrangement of facet planes and no other real one \cite{Varchenko}; for generic weights
the number of critical points equals the number of bounded regions \cite{OrlikTerao}; the focus is the
one in $P$. On a tetrahedron that arrangement has one bounded region, so the focus is rational in the weights.

\section{Fisher fibers}\label{sec:fibers}

Let $T=\conv(v_0,\dots,v_3)$, let $F_i$ be the face opposite $v_i$, and let $F_0$ be the \emph{source}. With face
weights $w_i>0$ the \emph{oriented barrier} is
\[
  \Psi=w_0\log s_0-\sum_{i\ge1}w_i\log s_i=\sum_{i=0}^3c_i\log\lambda_i+\mathrm{const},\qquad c=(w_0,-w_1,-w_2,-w_3),
\]
and we write $S=\sum_ic_i=w_0-W$ with $W=w_1+w_2+w_3$. The \emph{Fisher} (Shahshahani) metric on $\interior T$ is the
pull-back under $\lambda$ of $g=\sum_id\lambda_i^2/\lambda_i$ on the open simplex, the Fisher information metric of the
categorical distribution $\lambda$ \cite{Shahshahani,AmariNagaoka}.

\begin{lemma}\label{lem:grad}
The $g$-gradient of $\Psi$ is $\dot\lambda=c-S\lambda$; in Cartesian coordinates $\dot x=\sum_ic_iv_i-Sx$.
\end{lemma}

\begin{proofcand}
$V=c-S\lambda$ is tangent, since $\sum_iV_i=0$, and for every tangent $u$,
$g(V,u)=\sum_ic_iu_i/\lambda_i-S\sum_iu_i=d\Psi(u)$. Finally $x=\sum\lambda_iv_i$.
\end{proofcand}

\begin{proposition}[straight rays and the exit rule]\label{prop:exit}
Let $x\in\interior T$ have barycentric coordinates $\lambda$, and $\rho(t)=(e^{St}-1)/S$ ($\rho(t)=t$ if $S=0$). Then
\[
  \lambda_i(t)=e^{-St}\bigl(\lambda_i+c_i\,\rho(t)\bigr),\qquad
  x(t)=\begin{cases}e^{-St}x+(1-e^{-St})\,x^*,& S\ne0,\ x^*=\sum_i(c_i/S)\,v_i,\\[2pt]
  x+t\sum_ic_iv_i,& S=0.\end{cases}
\]
The flow lines are straight: rays away from $x^*$ if $S<0$, segments towards $x^*$ if $S>0$, parallel lines if $S=0$,
and $x^*\notin T$. The forward flow line never reaches $F_0$ and leaves $T$ in finite time through the face $F_{i^*}$,
$i^*=\operatorname*{arg\,min}_{i\ge1}\lambda_i(x)/w_i$, whatever $w_0$ is.
\end{proposition}

\begin{proofcand}
The formula satisfies $\dot\lambda_i=c_i-S\lambda_i$, since $\dot\rho=e^{St}$; summing gives $x(t)$. The barycentric
coordinates $c_i/S$ of $x^*$ have mixed signs. Along the line, $\lambda_0(t)>0$, and for $i\ge1$,
$\lambda_i(t)=e^{-St}(\lambda_i-w_i\rho)$ vanishes when $\rho=\lambda_i/w_i$. The function $\rho$ increases from $0$,
without bound if $S\ge0$ and towards $1/|S|$ if $S<0$; in the latter case
$\min_i\lambda_i/w_i\le1/W<1/(W-w_0)=1/|S|$. So the first face reached is the one minimising $\lambda_i/w_i$.
\end{proofcand}

With unit weights $x^*=(3g_0-v_0)/2$, where $g_0$ is the centroid of $F_0$: the rays come from the point on the median
through the apex, beyond the source face at half the distance from $g_0$ to $v_0$.

\begin{corollary}[catchments and shares]\label{cor:shares}
Let $q=\sum_{i\ge1}(w_i/W)\,v_i\in F_0$ and $\{i,j,k\}=\{1,2,3\}$. Up to boundaries, the points of $T$ whose flow line
leaves through $F_i$ form the tetrahedron $\conv(v_0,q,v_j,v_k)$. On every section of $T$ parallel to $F_0$, including
$F_0$, the region caught by $F_i$ is a homothetic image of the triangle $(q,v_j,v_k)$, with share exactly $w_i/W$ of
the area. With area weights $w_i=\mathrm{area}(F_i)$, the average fiber density is the same on the three sink faces,
$\mathrm{area}(F_0)/W<1$ times the seed density. With the weights carried along, all of this is invariant under
affine maps.
\end{corollary}

\begin{proofcand}
By Proposition~\ref{prop:exit} the region caught by $F_i$ is $\{\lambda_i/w_i\le\lambda_j/w_j,\lambda_k/w_k\}\cap T$,
which is convex and contains $v_0,q,v_j,v_k$; the three tetrahedra $\conv(v_0,q,v_j,v_k)$ tile $T$ and so do the
regions, which are therefore equal. They are cones from $v_0$, which gives the sections, and the triangle
$(q,v_j,v_k)$ has the base $v_jv_k$ of $F_0$ and a fraction $w_i/W$ of its height. With area weights the face $F_i$
receives the share $\mathrm{area}(F_i)/W$ of the seeds; the inequality holds because the three sink faces project
onto the plane of $F_0$ covering it, and projection strictly decreases the area of a face not parallel to that plane.
Barycentric coordinates, $g$ and $\Psi$ up to a constant are affine-natural.
\end{proofcand}

Area weights are not carried along, since an affine map changes the ratios of face areas. For the tetrahedron with
vertices $0,e_1,e_2,e_3$ and source face $e_1e_2e_3$, area weights give the shares $\frac13,\frac13,\frac13$; after the
map $\mathrm{diag}(2,1,1)$, recomputed area weights give $\frac15,\frac25,\frac25$.

\begin{figure}[t]
\centering
\input{figures/fig_fibers}
\caption{One tetrahedron with unit weights, seeded on a barycentric grid of its source face $F_0=v_1v_2v_3$ (the
base) and coloured by the face where the fiber leaves. (a)~Fisher fibers: straight rays from $x^*$, exact.
(b)~Euclidean-gradient fibers of the same oriented barrier, integrated numerically: curved. (c)~The Fisher
catchments on $F_0$, drawn in barycentric coordinates: three triangles meeting at $q$, the centroid, each with share
$\frac13$. (d)~The Euclidean catchments: curved, with shares of about $0.43$, $0.23$ and $0.34$; they change under
affine maps.}
\label{fig:fibers}
\end{figure}

\begin{proposition}[catchments across a tiling]\label{prop:tiling}
Orient a tiling with tetrahedral tiles away from a boundary face $F$ along its dual tree: in each tile the face
towards $F$ has sign $+1$, the others $-1$, with any positive weights. Up to boundaries, the Fisher fiber of each seed
in $F$ crosses a path of tiles and ends on a boundary face. For each of the $2t+1$ boundary faces $E\ne F$, the seeds
ending on $E$ form a nondegenerate triangle $R_E$, and these triangles form a stacked triangulation of $F$: its $t$
interior vertices correspond to the tiles, and it is obtained by stacking along the dual tree rooted at the tile of $F$.
More precisely, let $D$ be the union of the boundary faces other than $F$ of the complex obtained by gluing the tiles
along the dual tree. Sending a seed to the end of its fiber, continued to the boundaries, is a homeomorphism $F\to D$,
projective on each $R_E$, which maps $R_E$ onto $E$ and the interior vertex of each tile to its apex. So $R_E$ and
$R_{E'}$ share a side iff $E$ and $E'$ share an edge, and the adjacency graph of the triangles, with a leg for each side
of $F$, is the dual graph of $D$.
\end{proposition}

\begin{proofcand}
In each tile the fiber leaves through a face other than the one towards $F$ (Proposition~\ref{prop:exit}), so it
moves away from $F$ along the tree, never re-enters a tile, and ends on a boundary face; the path to $E$ is the unique
tree path. Within a tile with entry face $e$ and apex $a$, the sink $F_i$ catches the triangle $(q,v_j,v_k)$ of $e$
(Corollary~\ref{cor:shares}). The rays of the tile, through $x^*$ or parallel when $S=0$, map this triangle onto $F_i$:
they fix $v_j$ and $v_k$, and send $q$ to the apex $a$, because along the flow line from $q$ the three ratios
$\lambda_i/w_i$ stay equal and vanish together. So the entry face of a child tile is reached entirely, and pulling
back its three catchment triangles subdivides one triangle of the parent's map into three triangles about one interior
point. Induction along the tree gives the stacked triangulation, with $3+2(t-1)=2t+1$ triangles.

For the homeomorphism, write points of a tile in its barycentric coordinates, with $a$ the vertex opposite the entry
face. By Proposition~\ref{prop:exit} the fiber through an entry point $\mu$ is proportional to $\mu+c\rho$, so a point
$p$ of a sink face is reached from the entry point with coordinates proportional to $w_ap_s+w_sp_a$, $s\ne a$. This one
projective formula inverts the map on the union of the three sink faces of the tile, and in particular agrees on their
common edges. Composing along the tree gives a continuous inverse $D\to F$ of the continuous end-point map. A side
shared by two triangles is mapped onto a segment, which lies in a common edge of their faces.
\end{proofcand}

Beyond the first tile the areas are not the single-tile shares, because the projective maps spread the seeds
non-uniformly, and they are not the volume shares either (Figure~\ref{fig:catchments}). They are ratios of minors.

\begin{proposition}[catchment areas as Pl\"ucker ratios]\label{prop:pluecker}
In the setting of Proposition~\ref{prop:tiling}, let the two weights of every face shared by two tiles agree. Write
$w_e$ for the weight of a face $e$, $T\setminus s$ for the face of a tile $T$ opposite its vertex $s$, and $F=abc$. Put
$V_a=(w_F,0,0)$, $V_b=(0,1,0)$, $V_c=(0,0,1)$ and, for a tile $T$ with entry face $e$ and apex $z$,
\[
  V_z=\frac1{w_e}\sum_{s\in e}w_{T\setminus s}V_s .
\]
Let $p_{xyz}=\det(V_x,V_y,V_z)$ and $H_x=p_{xbc}+p_{axc}+p_{abx}$. Then $|p_e|=w_e$ for every face $e$ of every tile,
$H_x>0$ for every vertex $x$, and for every boundary face $E=uvz\ne F$
\[
  \frac{\operatorname{area}(R_E)}{\operatorname{area}(F)}=\frac{p_{abc}^2\,\lvert p_{uvz}\rvert}{H_uH_vH_z}.
\]
\end{proposition}

\begin{proofcand}
In the proof of Proposition~\ref{prop:tiling}, a point of a sink face of $T$ with coordinates $p$ comes from the point
of the entry face $e$ with homogeneous coordinates $w_ep_s+w_{T\setminus s}p_a$, $s\in e$, where $a$ is the apex. If
the vertices $s$ of $e$ are represented by vectors $V_s$, this sends a sink-face vertex $s$ to $w_eV_s$ and the apex to
$\sum_sw_{T\setminus s}V_s$; dividing by $w_e$, every vertex keeps its vector and the apex $z$ receives $V_z$. On $F$
the barycentric coordinates are the coordinates in the basis $V_a,V_b,V_c$, so by induction along the tree the
inverse of the end-point map sends $\sum_{x\in E}p_xx\in E$ to the point of $F$ with barycentric coordinates
proportional to $M^{-1}\sum_xp_xV_x$, where $M=(V_a,V_b,V_c)$ and $\det M=p_{abc}=w_F$. By Cramer's rule
$M^{-1}V_x=(p_{xbc},p_{axc},p_{abx})/p_{abc}$, with coordinate sum $H_x/p_{abc}$; these coordinates are nonnegative
and not all zero, since every $V_x$ is a nonnegative combination of $V_a,V_b,V_c$, so $H_x>0$. The triangle with
these three vertices has area $\lvert\det(M^{-1})\,p_{uvz}\rvert\,p_{abc}^3/(H_uH_vH_z)$ times that of $F$, which is
the formula. Finally $\det(V_z,V_j,V_k)=(w_{T\setminus i}/w_e)\det(V_i,V_j,V_k)$ for $e=ijk$, so $\lvert p_e\rvert=w_e$
by induction.
\end{proofcand}

The vectors $V_x$ are a point of the real Grassmannian $\mathrm{Gr}(3,t+3)$ whose minors on the faces of the tiles
are the weights up to sign. It is not a point of the positive Grassmannian in general, and the composed maps need not be
totally nonnegative. With unit weights, the tiles $0123$, $1234$, $2345$ give the map from the face $345$ to the face
$012$ the matrix $\begin{psmallmatrix}1&1&2\\1&2&3\\1&2&4\end{psmallmatrix}$ in barycentric coordinates. It has a
negative minor after every permutation of its rows and columns, while the share of $345$ is $1/135$.

\begin{proposition}[the catchment fibration]\label{prop:fibration}
In the setting of Proposition~\ref{prop:tiling}, following the Fisher fibers backwards maps the union $U$ of the tiles
onto $F$, up to a set of measure zero: the fibers foliate $U$, and $F$ is the quotient by the flow. Let
$K_E\subseteq U$ be the union of the fibers through $R_E$.
\begin{enumerate}[label=(\alph*)]
\item The regions $K_E$ partition $U$. Each is a union of triangular frusta, one in every tile on the dual-tree path
from the tile of $F$ to that of $E$, so for every choice of $F$
\[
  \textstyle\sum_{E\ne F}\vol K_E=\vol U\qquad\text{and}\qquad\sum_{E\ne F}\Omega_{K_E}=\Omega_U .
\]
\item Each tile is cut into three tetrahedra by the face through which its points' fibers leave: by
Corollary~\ref{cor:shares}, those leaving through $F_i$ form $\conv(a,q,v_j,v_k)$. So a source face refines the
tiling into $3t$ tetrahedra, and the canonical forms of these add up to $\Omega_U$, for every source face.
\item Replacing $F$ by another boundary face $F'$ changes the entry face, and with it the refinement, exactly in the
tiles on the dual-tree path between the tiles of $F$ and of $F'$.
\end{enumerate}
\end{proposition}

\begin{proofcand}
Run the solution of Proposition~\ref{prop:exit} backwards from a point of a tile: the coordinate of the apex reaches $0$
in finite time while the others stay positive, so the fiber reaches the entry face; there it continues backwards in
the parent tile, and it reaches $F$ after the tiles on the tree path. So every point of $U$ lies on one fiber from
$F$, which ends on one face $E$. In each tile, the fibers through a triangle on the entry face sweep the frustum between
it and its image under the rays, a polytope cut into three tetrahedra. These frusta subdivide each tile, so the volumes
and, by additivity, the canonical forms add. Part (b) is Corollary~\ref{cor:shares} applied in each tile. For (c), a
tile's entry face is the first face on its tree path to the source tile; the two paths leave a tile through different
faces exactly when it lies on the path between the two source tiles.
\end{proofcand}

The source face plays the role of the denominator in
$\Omega_T=d\log(\lambda_1/\lambda_0)\wedge d\log(\lambda_2/\lambda_0)\wedge d\log(\lambda_3/\lambda_0)$: a different
choice gives a different catchment map and a different refinement of the tiling, with the same total canonical form.

\begin{proposition}[catchment volumes]\label{prop:catchmentvolumes}
In the setting of Proposition~\ref{prop:tiling}, let $K_E$ be the region of
Proposition~\ref{prop:fibration}. For a tile $T$ on the path from $F$ to $E$,
write $e$ and $f=T\setminus s$ for its entry and exit faces, put
$W_T=\sum_{z\in e}w_{T\setminus z}$ and $S_T=w_e-W_T$, and let
$R_{T,E}\subset e$ be the triangle pulled back from $E$. Write
$\alpha_{T,E}=\operatorname{area}(R_{T,E})/\operatorname{area}(e)$, let
$\mu_x$ be the barycentric coordinate at $s$ of its vertex labelled $x\in E$,
and let $e_k(\mu)$ be the elementary symmetric polynomials in these three
coordinates. All weights in the first formula are those of $T$. Then
\[
 r_{T,E}:=\frac{\vol(K_E\cap T)}{\vol T}
 =w_e\alpha_{T,E}
   \frac{w_f^2e_1(\mu)+S_Tw_fe_2(\mu)+S_T^2e_3(\mu)}
        {\prod_{x\in E}(w_f+S_T\mu_x)}.
\]
The denominator factors satisfy
$w_f+S_T\mu_x\ge w_f\min\{1,w_e/W_T\}>0$.
This formula allows independent weights on the two sides of shared faces
and applies also when $S_T=0$, when it is
$(w_e/w_f)\alpha_{T,E}\sum_{x\in E}\mu_x$.

If the shared weights agree, use the vectors and minors of
Proposition~\ref{prop:pluecker} and put
\[
 \beta_z^g(x)=\frac{p_{g[z\mapsto x]}}{p_g},\qquad
 B^g(x)=\sum_{z\in g}\beta_z^g(x).
\]
Then $\mu_x=\beta_s^e(x)/B^e(x)$ and
$\alpha_{T,E}=|p_E/p_e|/\prod_{x\in E}B^e(x)$, and for $S_T\ne0$
\[
 r_{T,E}=\frac{|p_E|}{S_T}
   \left(\frac1{\prod_{x\in E}B^e(x)}
        -\frac1{\prod_{x\in E}B^f(x)}\right).
\]
In particular,
\[
 \vol K_E=\sum_{T\text{ on the path to }E}\vol T\,r_{T,E},\qquad
 \sum_{E\ne F}\vol(K_E\cap T)=\vol T.
\]
Thus the catchment volume is a linear combination of tile volumes with
coefficients rational in the weights, and its share divides this expression
by $\sum_T\vol T$.
\end{proposition}

\begin{proofcand}
Use entry coordinates $\mu_a=0$ and put $c_a=w_e$,
$c_z=-w_{T\setminus z}$ for $z\in e$. The frustum is parameterized by
$\lambda=(\mu+c\rho)/(1+S_T\rho)$, with $\mu\in R_{T,E}$ and
$0\le\rho\le\mu_s/w_f$. The exit inequalities give
$\mu_s/w_f\le1/W_T$, so all denominators stay positive. On the standard
coordinate triangle parameterizing $R_{T,E}$, the absolute Euclidean Jacobian is
$6\vol T\,w_e\alpha_{T,E}(1+S_T\rho)^{-4}$.
For a positive affine function $L$ on that triangle,
$\int L^{-3}=1/(2L_1L_2L_3)$, as follows by the projective change of
barycentric coordinates $t_i\mapsto L_it_i/L(t)$.
Integration gives
$(w_e\alpha_{T,E}/S_T)(1-w_f^3/\prod_x(w_f+S_T\mu_x))$
when $S_T\ne0$, whose cancelled numerator is the displayed polynomial.
When $S_T=0$, direct integration of $\mu_s/w_f$ gives the stated value.

Under equal shared weights, expansion of the apex vector in the entry
basis gives
$B^f(x)=B^e(x)+(S_T/w_f)\beta_s^e(x)$.
The cone difference from the tile's ray centre is
$(w_e\alpha_e-w_f\alpha_f)/S_T$ times $\vol T$; substituting
$\alpha_g=|p_E/p_g|/\prod_xB^g(x)$ gives the Pl\"ucker expression.
For a fixed exit face the descendant triangles partition it and their
preimages partition its entry catchment. Additivity of this integral
therefore sums the coefficients to $w_f/W_T$. Summing over the three
exits gives $1$, and then summing over tiles gives the whole volume.
\end{proofcand}

\begin{remark}[no single ratio]\label{rem:singleratio}
The path sum cannot in general be collapsed into one ratio of minors. Consider the formulas that develop one column per
vertex along the path, once, by a fixed local update of degree at most $d$ in the new outgoing weights, and then take a
single ratio of degree at most $(p,q)$ in the minors of the developed matrix. No such formula gives
the whole catchment volume, or its share, on paths of length $m>d\max(p,q)$; so every fixed degree budget fails on long
enough paths, and already $d=1$, $(p,q)=(2,2)$ fails at $m=3$.

The reason is a degree count in one weight. Fix everything before the last tile and vary one of its outgoing weights
$t$. Only the last column depends on $t$, as a vector of polynomials of degree at most $d$ over a common denominator
$R(t)$ of degree at most $d$. Every square minor of the developed matrix is free of $t$ or linear in that column, so it
is $M(t)/R(t)$ with $\deg M\le d$, and the ratio, reduced, has numerator and denominator of degree at most
$d\max(p,q)$ in $t$. On the other hand, take the source face $\{x_0,x_1,x_2\}$ and the tiles
$T_j=\{x_0,x_1,x_{j+1},x_{j+2}\}$, $j=1,\dots,m$, in convex position, each new apex a small step beyond the face it
is stacked on, so that the tile volumes $v_1>\dots>v_m$ strictly decrease. Give every face unit weight except the
target $E=\{x_0,x_1,x_{m+2}\}$, of weight $t$. Proposition~\ref{prop:catchmentvolumes} gives
\[
 \vol K_E=\frac{v_mt}{L_m}+\sum_{j=1}^{m-1}\frac{v_jt^2}{L_jL_{j+1}},\qquad L_j=2+(2(m-j)+1)t,
\]
whose partial fractions have every coefficient nonzero, so its reduced numerator and denominator have degree $m$; the
fixed total volume does not change this for the share. A formula valid for all weights would equate the two as
rational functions of $t$, which is impossible when $m>d\max(p,q)$. A formula undefined at these weights fails in the
same way, through an interpolation determinant in $t$ that a general identity forces to vanish identically.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\fill[sinka!45] (2.2,1.27)--(0,0)--(4.4,0)--cycle;
\fill[sinkb!45] (2.2,1.27)--(4.4,0)--(2.2,3.81)--cycle;
\fill[sinkc!45] (1.76,1.524)--(0,0)--(2.2,3.81)--cycle;
\fill[sinkd!45] (1.76,1.524)--(2.2,1.27)--(2.2,3.81)--cycle;
\fill[sinke!45] (1.711,1.27)--(2.2,1.27)--(0,0)--cycle;
\fill[sinkf!45] (1.711,1.27)--(0,0)--(1.76,1.524)--cycle;
\fill[sinkg!45] (1.711,1.27)--(2.2,1.27)--(1.76,1.524)--cycle;
\draw[ink, line width=0.6pt] (2.2,1.27)--(0,0)--(4.4,0)--cycle;
\draw[ink, line width=0.6pt] (2.2,1.27)--(4.4,0)--(2.2,3.81)--cycle;
\draw[ink, line width=0.6pt] (1.76,1.524)--(0,0)--(2.2,3.81)--cycle;
\draw[ink, line width=0.6pt] (1.76,1.524)--(2.2,1.27)--(2.2,3.81)--cycle;
\draw[ink, line width=0.6pt] (1.711,1.27)--(2.2,1.27)--(0,0)--cycle;
\draw[ink, line width=0.6pt] (1.711,1.27)--(0,0)--(1.76,1.524)--cycle;
\draw[ink, line width=0.6pt] (1.711,1.27)--(2.2,1.27)--(1.76,1.524)--cycle;
\fill[ink] (2.2,1.27) circle (1.3pt);
\fill[ink] (1.76,1.524) circle (1.3pt);
\fill[ink] (1.711,1.27) circle (1.3pt);
\draw[ink, line width=0.9pt] (0,0)--(4.4,0)--(2.2,3.81)--cycle;
\node[font=\small] at (-0.2,-0.15) {$2$};
\node[font=\small] at (4.6,-0.15) {$3$};
\node[font=\small] at (2.2,4.01) {$4$};
\node[anchor=west, font=\scriptsize, ink!70] at (5.15,3.75) {end face};
\node[anchor=east, font=\scriptsize, ink!70] at (9.15,3.75) {area};
\node[anchor=east, font=\scriptsize, ink!70] at (10.45,3.75) {volume};
\fill[sinka!45] (5.2,3.23) rectangle (5.45,3.47); \draw[ink] (5.2,3.23) rectangle (5.45,3.47);
\node[anchor=west, font=\scriptsize] at (5.55,3.35) {$123$ (tile $1234$)};
\node[anchor=east, font=\scriptsize] at (9.15,3.35) {33.3\%};
\node[anchor=east, font=\scriptsize] at (10.45,3.35) {9.3\%};
\fill[sinkb!45] (5.2,2.81) rectangle (5.45,3.05); \draw[ink] (5.2,2.81) rectangle (5.45,3.05);
\node[anchor=west, font=\scriptsize] at (5.55,2.93) {$134$ (tile $1234$)};
\node[anchor=east, font=\scriptsize] at (9.15,2.93) {33.3\%};
\node[anchor=east, font=\scriptsize] at (10.45,2.93) {9.3\%};
\fill[sinkc!45] (5.2,2.39) rectangle (5.45,2.63); \draw[ink] (5.2,2.39) rectangle (5.45,2.63);
\node[anchor=west, font=\scriptsize] at (5.55,2.51) {$245$ (tile $1245$)};
\node[anchor=east, font=\scriptsize] at (9.15,2.51) {20.0\%};
\node[anchor=east, font=\scriptsize] at (10.45,2.51) {16.7\%};
\fill[sinkd!45] (5.2,1.97) rectangle (5.45,2.21); \draw[ink] (5.2,1.97) rectangle (5.45,2.21);
\node[anchor=west, font=\scriptsize] at (5.55,2.09) {$145$ (tile $1245$)};
\node[anchor=east, font=\scriptsize] at (9.15,2.09) {6.7\%};
\node[anchor=east, font=\scriptsize] at (10.45,2.09) {18.5\%};
\fill[sinke!45] (5.2,1.55) rectangle (5.45,1.79); \draw[ink] (5.2,1.55) rectangle (5.45,1.79);
\node[anchor=west, font=\scriptsize] at (5.55,1.67) {$126$ (tile $1256$)};
\node[anchor=east, font=\scriptsize] at (9.15,1.67) {3.7\%};
\node[anchor=east, font=\scriptsize] at (10.45,1.67) {14.5\%};
\fill[sinkf!45] (5.2,1.13) rectangle (5.45,1.37); \draw[ink] (5.2,1.13) rectangle (5.45,1.37);
\node[anchor=west, font=\scriptsize] at (5.55,1.25) {$256$ (tile $1256$)};
\node[anchor=east, font=\scriptsize] at (9.15,1.25) {2.2\%};
\node[anchor=east, font=\scriptsize] at (10.45,1.25) {15.8\%};
\fill[sinkg!45] (5.2,0.71) rectangle (5.45,0.95); \draw[ink] (5.2,0.71) rectangle (5.45,0.95);
\node[anchor=west, font=\scriptsize] at (5.55,0.83) {$156$ (tile $1256$)};
\node[anchor=east, font=\scriptsize] at (9.15,0.83) {0.7\%};
\node[anchor=east, font=\scriptsize] at (10.45,0.83) {16.0\%};
\end{tikzpicture}
\caption{The catchment triangulation, computed exactly. The hexagon of Figure~\ref{fig:pocket} lifted by the heights
$2,4,1,1,3,4$ has a stacked boundary and the unique fill $1234$, $1245$, $1256$. Oriented away from the hull face $234$
of the tile $1234$ with unit weights, each region is the set of points of that face (drawn in barycentric coordinates)
whose Fisher fiber ends on the listed hull face. The seven regions are triangles forming a stacked triangulation of the
face, with one interior vertex (dots) per tile: $134$ and $123$ are reached inside the first tile, $245$ and $145$
after one crossing, and $126$, $256$, $156$ after two. Their shares of the face's area are exactly $\frac13$,
$\frac13$, $\frac15$, $\frac1{15}$, $\frac1{27}$, $\frac1{45}$, $\frac1{135}$, and of the tiles' volume
$\frac5{54}$, $\frac5{54}$, $\frac16$, $\frac5{27}$, $\frac{176}{1215}$, $\frac{64}{405}$, $\frac{389}{2430}$
(Proposition~\ref{prop:fibration}).}
\label{fig:catchments}
\end{figure}

\begin{remark}[torus orbits]\label{rem:torus}
The one-parameter orbits $\lambda(s)\propto\lambda\odot e^{sa}$ of the positive torus are the $e$-geodesics of $g$, the
Shahshahani gradient flows of linear functions \cite{AmariNagaoka}. As $s\to-\infty$ such an orbit tends to the face
spanned by the vertices minimising $a$. An orbit emanating from the interior of $F_0$ therefore has $a_1=a_2=a_3<a_0$:
it is the segment to the apex $v_0$, and reaches no sink face. Torus orbits are straight in the coordinates
$\log(\lambda_i/\lambda_0)$, in which $\Omega_T$ is constant; the Fisher rays are straight in $\lambda$, the
$m$-geodesics.
\end{remark}

\section{Santal\'o geometry}\label{sec:santalo}

In this section $P=\{x:\langle a_F,x\rangle\le b_F\}\subset\R^d$ is a full-dimensional convex polytope with irredundant
facets, $s_F(x)=b_F-\langle a_F,x\rangle$, and for $x\in\interior P$
\[
  Q_x=(P-x)^\circ=\{y:\langle y,z-x\rangle\le1\ \forall z\in P\}=\conv\{a_F/s_F(x)\}.
\]
The canonical function is a dual volume \cite[Section~7.4.1]{ABL}, \cite[Theorem~3]{Lam}:
\begin{equation}\label{eq:dual}
  \Omega_P(x)=d!\,\vol(Q_x),
\end{equation}
so $\log\Omega_P$ is, up to a constant, the universal barrier of $P$ \cite{NesterovNemirovskii,Guler}.

In dimension three, Propositions~\ref{prop:foci} and~\ref{prop:weighted} below give the following.

\begin{theoremD}[Propositions~\ref{prop:foci} and~\ref{prop:weighted}]
For a convex polytope $P$ with polar bodies $Q_x=(P-x)^\circ$, the analytic centre is the unique point where the
vertices of $Q_x$ average to the origin, and the Santal\'o point, the minimiser of the canonical function
$\Omega_P(x)=3!\,\vol(Q_x)$, is the unique point where the centroid of $Q_x$ is the origin. For exponents
$u_F\ge u_0\ge0$ ($u_F>0$), the function $\alpha_P^{u_0}\prod_Fs_F^{-u_F}$, with $\alpha_P$ the adjoint, is strictly
log-convex with a unique minimiser $z(u)$. The family contains the weighted analytic centres ($u_0=0$) and the
Santal\'o point ($u=1$), and on a tetrahedron $z(u)$ is the weighted analytic centre for every $u_0$.
\end{theoremD}

Theorem~D says that on every tile the focus of the barrier \emph{is} a weighted Santal\'o point, and on a cell that is
not a simplex the exponent $u_0$ can be one further choice, though not when the adjoint is constant, as for a cube
(Figure~\ref{fig:foci}).

\begin{proposition}[two foci]\label{prop:foci}
\begin{enumerate}[label=(\alph*)]
\item The $w$-weighted analytic centre is the unique $x$ at which the $w$-weighted average of the vertices
$a_F/s_F(x)$ of $Q_x$ is the origin.
\item $x\mapsto\Omega_P(x)$ is strictly log-convex on $\interior P$ and tends to $\infty$ at $\partial P$, with
$\nabla_x\vol(Q_x)=(d+1)\int_{Q_x}y\,dy$. Its unique minimiser, the Santal\'o point \cite{Santalo,MeyerWerner}, is the
unique $x$ at which the centroid of $Q_x$ is the origin \cite[Introduction]{MeyerWerner}, \cite[Remark~2.4]{Izmestiev}.
\item On a simplex the two coincide for equal weights, at the centroid.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) $\nabla\Phi_w=\sum_Fw_Fa_F/s_F$, and $\Phi_w$ is strictly convex (Proposition~\ref{prop:barrier}).
(b) The radial function of $Q_x$ is $1/h_{P-x}=1/(h_P(u)-\langle x,u\rangle)$, with $h_P$ the support function, so
$\vol(Q_x)=\frac1d\int_{S^{d-1}}(h_P(u)-\langle x,u\rangle)^{-d}\,du$. Each integrand is log-convex in $x$, so by
H\"older's inequality the integral is log-convex, strictly because the ratio of two integrands is not constant in $u$.
Near a facet the integral diverges. Differentiating under the integral and passing back to polar coordinates gives
$\nabla_x\vol(Q_x)=\int u\,(h_P-\langle x,u\rangle)^{-d-1}du=(d+1)\int_{Q_x}y\,dy$. Now use~\eqref{eq:dual}.
(c) The polar of a simplex is a simplex, whose vertex average is its centroid.
\end{proofcand}

On a polytope that is not a simplex the two statistics of the polar can differ, and so can the points
(Figure~\ref{fig:foci}); with equal weights they do not on a centrally symmetric polytope, where both points are the
centre. The number $m(P)=\vol(P)\min_x\Omega_P(x)$ is affine-invariant and equals $d!$ times the
Mahler volume product. The Blaschke--Santal\'o inequality bounds it above by $d!\,\vol(B^d)^2$, with equality only for
ellipsoids. Mahler's conjecture puts its minimum at the simplices. Mahler proved it in the plane \cite{Mahler}, and a
proof in every dimension, with the equality cases and a Lean formalization, was released in 2026 \cite{MahlerGeneral}.

\begin{corollary}[the minimum of $m$]\label{cor:mahler}
Given \cite{MahlerGeneral}, every full-dimensional convex polytope $P\subset\R^d$ has $m(P)\ge(d+1)^{d+1}/d!$, with
equality exactly when $P$ is a simplex.
\end{corollary}

\begin{proofcand}
By \eqref{eq:dual}, $m(P)=d!\,\vol(P)\min_x\vol\big((P-x)^\circ\big)$. For every convex body $K\subset\R^d$ with nonempty
interior, \cite{MahlerGeneral} bounds $\vol(K)\inf_{z\in\interior K}\vol\big((K-z)^\circ\big)$ below by
$(d+1)^{d+1}/(d!)^2$, with equality exactly for simplices. Multiply by $d!$. For example, $m=27/2$ on a triangle and
$m=16$ on a square.
\end{proofcand}

\begin{proposition}[weighted Santal\'o points]\label{prop:weighted}
Let $\alpha_P=\Omega_P\prod_Fs_F$ (up to a constant) be the adjoint. For $u_0\ge0$ and $u_F>0$ with $u_F\ge u_0$ put
\[
  V_u=\frac{\alpha_P^{\,u_0}}{\prod_Fs_F^{\,u_F}},\qquad
  \log V_u=u_0\log\Omega_P+\sum_F(u_F-u_0)(-\log s_F)+\mathrm{const}.
\]
Then $\log V_u$ is strictly convex on $\interior P$ and tends to $\infty$ at $\partial P$, so it has a unique
minimiser $z(u)$, and:
\begin{enumerate}[label=(\alph*)]
\item $z(1,\dots,1)$ is the Santal\'o point and $z(0,w)$ the $w$-weighted analytic centre. As $V_{tu}=V_u^t$, the point
$z$ depends on $u$ only up to scale, so $z(1,tw)=z(1/t,w)\to z(0,w)$ as $t\to\infty$; with unit face exponents,
$u_0\in[0,1]$ moves the focus from the analytic centre to the Santal\'o point.
\item $z(u)$ is the unique $x$ at which the measure $(d+1)u_0\cdot(\text{uniform probability on }Q_x)+\sum_F(u_F-u_0)\,
\delta_{a_F/s_F(x)}$ has its barycentre at the origin.
\item If $\alpha_P$ is constant, for instance if $P$ is a simplex, a cube or any product of simplices, then $z(u)$ is
the $u$-weighted analytic centre for every $u_0$.
\end{enumerate}
\end{proposition}

\begin{proofcand}
Strict convexity follows from Proposition~\ref{prop:foci}(b) and the convexity of $-\log s_F$, with coefficients
$u_F-u_0\ge0$; near a facet $\log\Omega_P\sim-\log s_F$, so $\log V_u\sim-u_F\log s_F\to\infty$. Item (a) follows from
the definitions and the continuity of the minimiser. Item (b) is the gradient
$(d+1)u_0\,\mathrm{centroid}(Q_x)+\sum_F(u_F-u_0)\,a_F/s_F$. For (c), if $\alpha_P$ is constant then $\log V_u=\sum_Fu_F(-\log s_F)+\mathrm{const}$, which does not involve $u_0$.
The adjoint of a simplex is constant, its degree being at most $m-d-1=0$. The canonical function of a product is the
product of those of the factors, since the volume of a free sum of bodies about interior origins is
$\frac{a!\,b!}{(a+b)!}$ times the product of their volumes, and the facet slacks are those of the factors; so the
adjoint of a product of simplices is constant. For the cube $[-1,1]^3$ with its six facets,
$\Omega_P=8/\prod_i(1-x_i^2)$ and $\alpha_P=8$.
\end{proofcand}

So on every tetrahedral tile the weighted foci are weighted Santal\'o points, whatever $u_0$ is. The function $V_u$
is the function $V_{C,u}$ of \cite[(20)]{PavlovTelen}, whose critical points are their generalized Santal\'o points. In
their likelihood reading, the analytic centre goes with linear models, the Santal\'o point with Wachspress models, and
the Birch point of entropic regularisation with toric models, the side of the torus orbits of Remark~\ref{rem:torus}.

\begin{remark}[complete monotonicity]\label{rem:cm}
When $u_0\in\{0,1\}$ and $u_F\ge u_0$, the homogenisation of $V_u$ is completely monotone on the cone over $P$
\cite{MazzucchelliRaman}: it is a product of the canonical function, the Laplace transform of Lebesgue measure on the
dual cone, and of powers $s_F^{-a}$, $a>0$, each the Laplace transform of the measure with density
$r^{a-1}/\Gamma(a)$, $r>0$, on the ray of the facet covector. Proposition~\ref{prop:weighted}(b) is then a moment-matching condition for the corresponding exponential
family, written in an affine chart. Between and beyond the endpoints the companion note \cite{G26c} treats
complete monotonicity. On cubes it gives the exact range of exponents. A cube with one corner cut off has none strictly
between $0$ and $1$, and there the moment-matching reading fails even in an affine chart. In the plane every convex
pentagon is completely monotone on the unit path for every $u_0\in[0,1]$.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\fill[floorc!8] (-1.922,-0.248)--(-1.054,-0.558)--(3.1,0.558)--(-0.682,1.736)--(-1.86,0.496)--cycle; \draw[ink, line width=0.7pt] (-1.922,-0.248)--(-1.054,-0.558)--(3.1,0.558)--(-0.682,1.736)--(-1.86,0.496)--cycle;
\draw[cutc!80!black, line width=1.1pt] plot[smooth] coordinates {(0.926,0.632) (0.896,0.631) (0.865,0.63) (0.833,0.628) (0.801,0.626) (0.767,0.624) (0.733,0.622) (0.698,0.62) (0.661,0.618) (0.624,0.615) (0.586,0.612) (0.547,0.609) (0.507,0.606) (0.467,0.602) (0.425,0.598) (0.381,0.593) (0.337,0.589) (0.292,0.583) (0.246,0.578) (0.199,0.572) (0.15,0.565)};
\fill[floorc!80!black] (0.926,0.632) circle (1.6pt) node[below right, font=\scriptsize] {analytic centre};
\fill[roofc] (0.15,0.565) circle (1.6pt) node[above left, font=\scriptsize] {Santal\'o point};
\node[anchor=west, font=\small] at (-2.3,2.0) {(a)};
\fill[roofc!10] (5.41,-0.331)--(6.011,-1.33)--(6.12,1.871)--(5.221,0.56)--(5.237,0.23)--cycle; \draw[ink, line width=0.6pt] (5.41,-0.331)--(6.011,-1.33)--(6.12,1.871)--(5.221,0.56)--(5.237,0.23)--cycle;
\draw[ink!50] (5.5,0.2)--(5.7,0.2) (5.6,0.1)--(5.6,0.3);
\node[draw=ink, fill=white, rectangle, inner sep=1.3pt] at (5.6,0.2) {};
\fill[roofc] (5.75,0.282) circle (1.5pt);
\node[anchor=west, font=\small] at (4.05,2.3) {(b)};
\node[font=\scriptsize, align=center] at (5.6,-1.75) {$(P-x)^\circ$, $x$ the\\ analytic centre};
\fill[roofc!10] (8.668,-0.449)--(9.238,-1.06)--(9.244,1.305)--(8.382,0.692)--(8.397,0.242)--cycle; \draw[ink, line width=0.6pt] (8.668,-0.449)--(9.238,-1.06)--(9.244,1.305)--(8.382,0.692)--(8.397,0.242)--cycle;
\draw[ink!50] (8.8,0.2)--(9,0.2) (8.9,0.1)--(8.9,0.3);
\node[draw=ink, fill=white, rectangle, inner sep=1.3pt] at (8.786,0.146) {};
\fill[roofc] (8.9,0.2) circle (1.5pt);
\node[anchor=west, font=\small] at (7.35,2.3) {(c)};
\node[font=\scriptsize, align=center] at (8.9,-1.75) {$(P-x)^\circ$, $x$ the\\ Santal\'o point};
\node[anchor=west, font=\scriptsize] at (4.1,-2.45) {\tikz\node[draw=ink, fill=white, rectangle, inner sep=1.3pt]{}; vertex average \quad \tikz\fill[roofc] (0,0) circle (1.5pt); centroid \quad $+$ origin};
\end{tikzpicture}
\caption{Two foci, in the plane for legibility (in dimension $2$ the factor $d+1$ is $3$). (a)~The pentagon with
vertices $(-3.1,-0.4)$, $(-1.7,-0.9)$, $(5,0.9)$, $(-1.1,2.8)$, $(-3,0.8)$; its analytic centre $\approx(1.494,1.020)$,
its Santal\'o point $\approx(0.242,0.911)$, about $15\%$ of the diameter apart, and the path $z(u_0)$, $u_0\in[0,1]$,
of weighted Santal\'o points with unit face exponents. (b)~The polar body at the analytic centre: its vertex average
(square) is the origin, its centroid (dot) is not. (c)~At the Santal\'o point the centroid is the origin and the vertex
average is not.}
\label{fig:foci}
\end{figure}

\part{Quadrilateral disks and planar sections}\label{part:two}

\section{What Part II uses}\label{sec:inputs}

Part~II can be read after Section~\ref{sec:setting}, whose notation it keeps: tiles, geometric cells, the dual tree,
split faces, boundary faces and pocket walls. It uses three results of Part~I, restated here, and the orientation of a
tiling along its dual tree from a source face, as in Theorem~C. Direct edges away from the chosen boundary
face. Write $U$ for the union of the tiles. Count colourings up to exchanging the two colours.

The first describes how a laminar tiling sits in its hull, pockets included; Part~II uses it only in
Remark~\ref{rem:pocketsection}. For a tile $T_t$ with facet slacks $s_1,\dots,s_4$ (affine, positive inside), its
\emph{pocket pieces} are the convex polytopes
\[
  \Pi_{t,j}=G_t\cap\{s_j\le0\}\cap\bigcap_{i<j}\{s_i\ge0\},\qquad j=1,\dots,4,
\]
keeping those with nonempty interior.

\begin{partone}{Proposition~\ref{prop:pockets}}
For a laminar split tiling with tetrahedral tiles,
\[
  \Omega_{G_t}=\Omega_{T_t}+\sum_j\Omega_{\Pi_{t,j}}\quad\text{for every tile }t,\qquad
  \sum_t\Omega_{G_t}=\Omega_{\conv X},
\]
and therefore $\Omega_U=\Omega_{\conv X}-\sum_{t,j}\Omega_{\Pi_{t,j}}$.
\end{partone}

The other two are the filling inputs. Part~II works with point sets that admit a fill, and with their fill:

\begin{partone}{Proposition~\ref{prop:which}}
$X$ admits a filling laminar split tiling iff $X$ is in convex position and the boundary of $\conv X$ is stacked:
its graph reduces to $K_4$ by repeatedly deleting vertices of degree~$3$. The filling tiling is then the stacking
triangulation, with $n-3$ tetrahedra, and it is unique.
\end{partone}

\begin{partone}{Corollary~\ref{cor:positive}}
Label $X=\{x_1,\dots,x_n\}$ so that every maximal minor of the $4\times n$ matrix with columns $(1,x_i)$, taken in
increasing order of columns, is positive. Then $X$ admits a filling laminar split tiling; it is unique, and its tiles
are $\{x_1,x_i,x_{i+1},x_n\}$ for $2\le i\le n-2$. The hull is a cyclic polytope, the amplituhedron
$\mathcal A_{n,1,3}$ of \cite{ArkaniHamedTrnka}, so on the totally positive part of $\mathrm{Gr}(4,n)$ the fill is
one and the same triangulation.
\end{partone}

The main result of Part~II collects Propositions~\ref{prop:disks}, \ref{prop:sections}, \ref{prop:positivesections},
\ref{prop:realizations} and~\ref{prop:coexist}.

\begin{theoremE}[Propositions~\ref{prop:disks}, \ref{prop:sections}, \ref{prop:positivesections}, \ref{prop:realizations} and~\ref{prop:coexist}]
Let $X$ be in convex position with a stacked boundary. There are exactly three $2$-colourings of $X$ with two points of
each colour in every tile of the fill, and each gives a disk, one quadrilateral in every tile, that is a quadrangulation
of a $(2n-4)$-gon with the hull facets as sides and the tree of tiles and hull facets as dual tree. If a plane strictly
separates the colours, its section of $\conv X$ is a disk of the same combinatorial type, and the section's corners,
in order, are positive data for the amplituhedron $\mathcal A_{2n-4,1,2}$, which is the section. For totally positive $X$ with $n\ge7$ exactly the colouring
of $\{x_1,x_n\}$ against the rest is separable. Over all realizations of a fill, a colouring is separable in every one
iff one colour class is an edge contained in every tile; some realization has no separable colouring iff there is no
such edge; two colourings are separable together iff every edge monochromatic in the third lies in at most two
tiles; and for $n\ge6$ no realization has three.
\end{theoremE}

Choosing a diagonal in each quadrilateral turns the disk into a triangulation of the polygon, so by \L{}ukowski, Parisi
and Williams \cite{LPW} and T-duality \cite{PSBW} every fill carries positroid triangulations of the $m=2$
$G$-amplituhedra $\mathcal G_{2n-4,k,2}$ for all $k$, which need no data, and of $\mathcal A_{2n-4,k,2}(Z)$ for any
positive data $Z$; for positive configurations the orientation of space picks the zigzag (Remark~\ref{rem:zigzag}).
Data read naturally from a section exist for odd $k$ and, as vectors, not for even $k$
(Proposition~\ref{prop:higherk}).

\section{Quadrilateral disks and planar sections}\label{sec:sections}

Throughout Part~II, $X$ is in convex position with a stacked boundary, so it has a unique fill (Proposition~\ref{prop:which}),
the stacking triangulation, with $t=n-3$ tiles. A stacked triangulation of a ball with $n$ vertices on its boundary has
$3n-6$ edges, so every edge of a tile is an edge of the hull. The \emph{split tree} of the fill has a vertex of degree
four for each tile and a leaf for each of the $2t+2=2n-4$ hull facets; its edges are the faces shared by two tiles and
the hull facets. A choice of source face orients it as in Theorem~C, and every tile then has in-degree one: in the
language of Postnikov \cite{Postnikov} this is a perfect orientation of the split tree with all tile vertices white
and source set the source face, and reversing it gives the all-black one.

A $2$-colouring of $X$ is \emph{balanced} if every tile has two points of each colour; balanced colourings are counted up to exchanging the two colours. A \emph{spine} is an edge
contained in every tile. A balanced colouring is \emph{separable} if a plane strictly separates its two colour classes.

\begin{proposition}[three quadrilateral disks]\label{prop:disks}
\begin{enumerate}[label=(\alph*)]
\item $X$ has exactly three balanced colourings.
\item For each of them, give the points of one colour the value $0$, the others $1$, and extend affinely on every tile.
The level set at $\tfrac12$ is a disk made of one quadrilateral in each tile, with corners at the midpoints of the
tile's four edges of mixed colour, glued along the split tree. Its boundary crosses every hull facet once. It is
therefore a quadrangulation of a $(2n-4)$-gon whose sides are the hull facets, whose corners are the hull edges of
mixed colour, and whose dual tree is the split tree.
\item The edges with both ends of one colour form two trees, one spanning each colour class.
\item A colour class has exactly two points iff they span a spine. Each spine gives a balanced colouring in this way.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) On a tetrahedron the balanced colourings are the three pairs of opposite edges. Every facet of a tile has two
points of one colour and one of the other, so a point stacked on a facet must take the colour of the single point.
Each colouring of the first tile therefore extends uniquely along the stacking. (b) On a tile coloured $0,0,1,1$ the
level set is the quadrilateral with corners at the midpoints of its four edges of mixed colour, and on a shared face,
coloured $2+1$, both tiles cut the same segment. Each stacking step attaches one quadrilateral along one side, so the
union is a disk. Every hull facet has both colours, so the boundary of the disk crosses it in one segment, whose ends
lie on its two hull edges of mixed colour. (c) The first tile contributes one edge of each colour; a stacked point has
one neighbour of its own colour on its facet, so it joins that colour's tree by one edge. (d) A colour class with two
points lies in every tile, so its edge does; conversely, colouring the ends of a spine against the rest is balanced.
\end{proofcand}

The three disks are, among the $6^t/2$ planar embeddings of the split tree up to reflection, those in which
consecutive leaves share a hull edge; this was checked by enumerating every rotation system for $t\le6$
(Section~\ref{sec:computations}). Without refining, the split tree with the boundary order of a disk is a point of
the positive tropical Grassmannian of $\mathrm{Gr}(2,2n-4)$ \cite{SpeyerSturmfels,SpeyerWilliams}: its four branches
at every tile are cyclic intervals of the boundary order, and the $n-4$ hyperplanes $x_a+\dots+x_b=1$ given by the
split faces cut the hypersimplex $\Delta_{2,2n-4}$ into $n-3$ positroid polytopes, one for each tile
\cite[Proposition~13.1]{ALS}. Choosing one diagonal in
each quadrilateral refines the split tree to a trivalent tree, the dual tree of a triangulation of the $(2n-4)$-gon.
By \L{}ukowski, Parisi and Williams \cite[Definition~10.3 and Proposition~10.4]{LPW} the colourings of such a
triangulation with $k$ black triangles give positroid polytopes that tile the hypersimplex $\Delta_{k+1,2n-4}$
regularly, and by T-duality \cite{PSBW} the tiles of a triangulation of the amplituhedron $\mathcal A_{2n-4,k,2}$.
Colouring the two halves of every quadrilateral alike gives the bicoloured split trees; their positroid polytopes are
full-dimensional, but they miss part of the hypersimplex, and the colourings with unequal halves fill exactly that
part (for two tiles, $12+54=66$, the Eulerian number $A(5,2)$).

\begin{proposition}[planar sections]\label{prop:sections}
Let a plane $H$ strictly separate the colour classes of a balanced colouring. Then $H\cap\conv X$ is a strictly convex
$(2n-4)$-gon whose corners are the points where $H$ crosses the hull edges of mixed colour, in the boundary order of
the disk of Proposition~\ref{prop:disks}, and every tile meets $H$ in the convex quadrilateral spanned by its four
crossing points. Listing the corners $q_1,\dots,q_{2n-4}$ in this order, all maximal minors of the matrix with rows
$(1,q_i)$ have one sign, so the section is the amplituhedron $\mathcal A_{2n-4,1,2}$ of these data, quadrangulated by
the tiles. If $X$ is in general position, a balanced colouring is separable iff no segment joining two points of one
colour meets a triangle spanned by three points of the other.
\end{proposition}

\begin{proofcand}
A plane through the interior of a convex polytope and through none of its vertices cuts it in a convex polygon whose
vertices are its crossings with the edges whose ends lie on opposite sides; here these are the hull edges of mixed
colour. By Proposition~\ref{prop:disks}(c) there are $3n-6-(n-2)=2n-4$ of them, and each hull facet, having both
colours, is cut in a side joining the crossings on its two mixed edges, so the sides are the hull facets in the
boundary order of the disk. A tile meets $H$ in the hull of its four crossing points. Points in strictly convex
position, listed in cyclic order, have all $3\times3$ minors of $(1,q_i)$ of one sign, and for $k=1$ the amplituhedron
is the convex hull of the data. For the last statement, the classes fail to be strictly separable iff their convex
hulls meet, iff $\sum\lambda_is_i(1,x_i)=0$ for some $\lambda\ge0$, $\lambda\ne0$, with $s_i=\pm1$ the colours. A
dependence of minimal support has at most five terms. (This is Kirchberger's theorem \cite{RademacherSchoenberg,Shimrat}.) General position rules out four or fewer, and convex position
rules out a point inside a tetrahedron, so the support splits two against three, and a segment meets a triangle; the
converse is immediate.
\end{proofcand}

\begin{remark}[sections of a tiling that does not fill]\label{rem:pocketsection}
Without the standing assumption of this section, let $\mathcal T$ be any laminar split tiling with tetrahedral tiles
and $H$ a plane through the interior of $\conv X$ containing no point of $X$ and no two-dimensional face of the
geometric cells, the tiles or the pocket pieces. The subdivision of $\conv X$ into the tiles $T_t$ and the pocket
pieces $\Pi_{t,j}$ of Proposition~\ref{prop:pockets} restricts to a subdivision of the polygon $H\cap\conv X$, and
additivity of canonical forms of polygons gives
\[
  \Omega_{H\cap\conv X}=\sum_t\Omega_{H\cap T_t}+\sum_{t,j}\Omega_{H\cap\Pi_{t,j}},
\]
pieces met in less than two dimensions contributing zero. The section's pockets are thus the tiling's pockets cut by
$H$. What restricts is the subdivision, not the form: the three-form $\Omega_U$ pulls back to zero on $H$. No analogue
for $k\ge2$ is claimed. The bridge of Proposition~\ref{prop:sections} uses that the tile sections are cut out by
diagonals of the section polygon, and for a tiling that does not fill this can fail even for a plane separating a
balanced colouring of every tile: for the points $(0,0,0)$, $(6,0,0)$, $(0,6,0)$, $(0,0,6)$, $(1,1,1)$, the tiles
spanned by the last four points and by all but $(0,6,0)$, and the plane $7x-14y+7z=6$, two tile edges cross $H$
inside the quadrilateral $H\cap\conv X$.
\end{remark}

\begin{proposition}[totally positive configurations]\label{prop:positivesections}
Let all maximal minors of the matrix with columns $(1,x_i)$ be positive, so that the tiles are $\{x_1,x_i,x_{i+1},x_n\}$
(Corollary~\ref{cor:positive}). All three balanced colourings are separable for $n=5$, two for $n=6$, and for $n\ge7$
only the colouring of the spine $x_1x_n$. Its section has the corners $x_1x_2,x_1x_3,\dots,x_1x_{n-1},x_{n-1}x_n,
\dots,x_2x_n$ in this order (Figure~\ref{fig:section}).
\end{proposition}

\begin{proofcand}
The values of affine functions at the points form the row space $V$ of the matrix, a point of the totally positive
Grassmannian $\mathrm{Gr}_{>0}(4,n)$, and a colouring is separable iff its sign vector is the sign vector of a vector of
$V$. By Karp and Williams \cite[Lemma~3.7(i)]{KarpWilliams} these are exactly the sign vectors with at most three
sign changes (a colouring has no zero entries, so the maximum variation of their lemma is the ordinary count). Balance on $\{x_1,x_i,x_{i+1},x_n\}$ gives either $x_1,x_n$ against the rest, with two changes, or
$x_1,x_n$ of different colours and the colours of $x_2,\dots,x_{n-1}$ alternating, with $n-2$ changes for odd $n$ and
$n-3$ or $n-1$ for even $n$. The corners of the spine section are its mixed edges, in the order of
Proposition~\ref{prop:sections}.
\end{proofcand}

When $X$ is a lift of a convex polygon by heights, a set of points of $X$ lies strictly above a plane, with the
others strictly below, iff it is a vertex label of the regular fine zonotopal tiling of the lift
\cite[Definition~7.7 and Proposition~6.2]{GPW}; at each level these labels are the face labels of a reduced plabic
graph \cite{Galashin18}. So a balanced colouring of the fill is separable iff one of its classes is such a label, and
both classes are iff they are cyclic intervals of the polygon, as for the spine colouring of a positive
configuration.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line join=round]
\fill[floorc!22] (-1.926,0.439)--(1.353,1.766)--(0.208,2.521)--(-2.041,1.611)--cycle;
\draw[ink, line width=0.5pt] (-1.926,0.439)--(1.353,1.766)--(0.208,2.521)--(-2.041,1.611)--cycle;
\fill[roofc!18] (-1.926,0.439)--(-1.735,-0.702)--(1.735,0.702)--(1.353,1.766)--cycle;
\draw[ink, line width=0.5pt] (-1.926,0.439)--(-1.735,-0.702)--(1.735,0.702)--(1.353,1.766)--cycle;
\fill[floorc!22] (-1.735,-0.702)--(-1.353,-1.766)--(1.926,-0.439)--(1.735,0.702)--cycle;
\draw[ink, line width=0.5pt] (-1.735,-0.702)--(-1.353,-1.766)--(1.926,-0.439)--(1.735,0.702)--cycle;
\fill[roofc!18] (-1.353,-1.766)--(-0.208,-2.521)--(2.041,-1.611)--(1.926,-0.439)--cycle;
\draw[ink, line width=0.5pt] (-1.353,-1.766)--(-0.208,-2.521)--(2.041,-1.611)--(1.926,-0.439)--cycle;
\draw[cutc!80!black, line width=0.9pt, dashed] (-1.926,0.439)--(0.208,2.521);
\draw[cutc!80!black, line width=0.9pt, dashed] (-1.735,-0.702)--(1.353,1.766);
\draw[cutc!80!black, line width=0.9pt, dashed] (-1.353,-1.766)--(1.735,0.702);
\draw[cutc!80!black, line width=0.9pt, dashed] (-0.208,-2.521)--(1.926,-0.439);
\draw[ink, line width=0.9pt] (-2.041,1.611)--(-1.926,0.439)--(-1.735,-0.702)--(-1.353,-1.766)--(-0.208,-2.521)--(2.041,-1.611)--(1.926,-0.439)--(1.735,0.702)--(1.353,1.766)--(0.208,2.521)--cycle;
\fill[ink] (-2.041,1.611) circle (1.3pt);
\node[font=\scriptsize] at (-2.433,1.797) {$x_1x_2$};
\fill[ink] (-1.926,0.439) circle (1.3pt);
\node[font=\scriptsize] at (-2.413,0.506) {$x_1x_3$};
\fill[ink] (-1.735,-0.702) circle (1.3pt);
\node[font=\scriptsize] at (-2.199,-0.815) {$x_1x_4$};
\fill[ink] (-1.353,-1.766) circle (1.3pt);
\node[font=\scriptsize] at (-1.658,-2.004) {$x_1x_5$};
\fill[ink] (-0.208,-2.521) circle (1.3pt);
\node[font=\scriptsize] at (-0.249,-2.82) {$x_1x_6$};
\fill[ink] (2.041,-1.611) circle (1.3pt);
\node[font=\scriptsize] at (2.433,-1.797) {$x_6x_7$};
\fill[ink] (1.926,-0.439) circle (1.3pt);
\node[font=\scriptsize] at (2.413,-0.506) {$x_5x_7$};
\fill[ink] (1.735,0.702) circle (1.3pt);
\node[font=\scriptsize] at (2.199,0.815) {$x_4x_7$};
\fill[ink] (1.353,1.766) circle (1.3pt);
\node[font=\scriptsize] at (1.658,2.004) {$x_3x_7$};
\fill[ink] (0.208,2.521) circle (1.3pt);
\node[font=\scriptsize] at (0.249,2.82) {$x_2x_7$};
\end{tikzpicture}
\caption{The section of the positive fill with seven points $x_i=(t,t^2,t^3)$, $t=1,\dots,7$, by the plane
$y-8x+\tfrac{39}{4}=0$, which separates $x_1,x_7$ from the rest, drawn in an affine chart. Its ten corners are the hull
edges the plane crosses, in the order of Proposition~\ref{prop:positivesections}; each of the four tiles meets the
plane in a quadrilateral (shaded alternately). The dashed diagonals join the corners on $x_1x_{i+1}$ and $x_ix_7$ and
complete the zigzag triangulation of Remark~\ref{rem:zigzag}.}
\label{fig:section}
\end{figure}

For points $p,q,r,s$ of $\R^3$ write $[p\,q\,r\,s]$ for the determinant of the $4\times4$ matrix with rows
$(1,p)$, $(1,q)$, $(1,r)$, $(1,s)$. Beyond positive configurations, one edge of the hull decides separability.

\begin{proposition}[sections through a corner]\label{prop:corner}
Let $X$ be in general position, colour its points, and let $uv$ be a hull edge whose ends have different
colours. List the other points $z_1,\dots,z_{n-2}$ by their angle around $uv$, put $p_t=(1-t)u+tv$, and call a
triple $i<j<k$ \emph{straddling} if $z_i$ and $z_k$ have one colour and $z_j$ the other. The colouring is
separable iff for some $t\in(0,1)$ every straddling triple has $z_j$ strictly on the side of the plane
$p_tz_iz_k$ that contains the end of $uv$ of the colour of $z_j$; these $t$ are exactly the points of $uv$
through which a separating plane passes. Each condition is affine in $t$: it holds on $(0,1)$, on
$(0,t_\tau)$, on $(t_\tau,1)$ or nowhere, $t_\tau$ being the point where the plane $z_iz_jz_k$ crosses $uv$; call
$t_\tau$ an \emph{upper-bound crossing} in the second case and a \emph{lower-bound crossing} in the third. So
the colouring is separable iff no condition holds nowhere and, along $uv$ from $u$ to $v$, every lower-bound
crossing comes strictly before every upper-bound crossing; that is, read from $u$ to $v$, the crossings, labelled
by their kind, change label at most once, and only from lower-bound to upper-bound.
\end{proposition}

\begin{proofcand}
A separating plane meets the open segment $uv$ in one point $p_t$. Project the $z_i$ from $p_t$ to a plane
parallel to a supporting plane at $uv$: the projections are ordered by the angle around $uv$ in one coordinate,
the direction of $uv$ is the other, and planes through $p_t$ become lines, the side of $v$ being the side towards
$+(v-u)$. A plane through $p_t$ separates the colouring iff a non-vertical line has the points of $v$'s colour
above and the others below.
That this holds as soon as it holds for every three projected points is the case $d=2$ of
\cite[Theorem~2.4]{Houle} (with weak inequalities \cite[footnote~3]{RademacherSchoenberg}): a non-vertical line
$w=\lambda\xi+\mu$ is a point $(\lambda,\mu)$, each point gives an open half-plane of such points, and Helly's
theorem applies. Three points with distinct abscissae fail only if two of one class straddle a point of the other
lying on the wrong side of their segment. If the downward closure of the hull of the lower class meets the upward closure of the
hull of the upper class, the convex function given by the lower hull of the upper class minus the upper hull of
the lower class is not positive at some projected point $q$ strictly inside the other class's range; the hull
segment of the other class above or below $q$ joins two points straddling it, and the triple fails. Otherwise the
two polyhedra are strictly separated by a line, which can be taken non-vertical. Finally
$[p_t\,z_i\,z_k\,z_j]=(1-t)[u\,z_i\,z_k\,z_j]+t[v\,z_i\,z_k\,z_j]$, while the side of $u$ or $v$ has a sign
independent of $t$.
\end{proofcand}

\begin{corollary}[books]\label{cor:books}
Let the fill be a book with spine $ab$ and pages $y_1,\dots,y_m$ in angular order, $\sigma=\sgn[a\,y_i\,y_k\,b]$
for $i<k$, and for $i<j<k$ with $j-i$ and $k-j$ odd let $f_{ijk}(t)=(-1)^j\sigma\,[p_t\,y_i\,y_k\,y_j]$. The
colouring with $y_1$ on the side of $a$ is separable iff all $f_{ijk}$ are positive at some point of the spine,
the other non-spine colouring iff all are negative at some point; so the book has
$1+[\,\exists t:\ f>0\,]+[\,\exists t:\ f<0\,]$ sections. The plane $y_iy_{i+1}y_{i+2}$ crosses the spine at a
point $t_i$, and $\sgn(t_{i+1}-t_i)=\sgn[a\,b\,y_{i+1}\,y_{i+2}]\,\sgn[y_i\,y_{i+1}\,y_{i+2}\,y_{i+3}]$.
\end{corollary}

\begin{proofcand}
The spine is a mixed hull edge of both colourings, whose straddling triples coincide and whose conditions are
opposite. On the two tiles $\{a,b,y_i,y_{i+1}\}$, $\{a,b,y_{i+1},y_{i+2}\}$ the segment $y_iy_{i+2}$ crosses the
triangle $aby_{i+1}$, so $a$ and $b$ lie on opposite sides of the plane $y_iy_{i+1}y_{i+2}$. With
$\alpha_i=[a\,y_i\,y_{i+1}\,y_{i+2}]$ and $\beta_i=[b\,y_i\,y_{i+1}\,y_{i+2}]$,
$\sgn(t_{i+1}-t_i)=\sgn(\alpha_i\alpha_{i+1})\sgn(\alpha_i\beta_{i+1}-\alpha_{i+1}\beta_i)$; the three-term
Grassmann--Pl\"ucker relation gives $\alpha_i\beta_{i+1}-\alpha_{i+1}\beta_i=[a\,b\,y_{i+1}\,y_{i+2}]
[y_i\,y_{i+1}\,y_{i+2}\,y_{i+3}]$, and $\alpha_i$, $\alpha_{i+1}$ both have the sign $\sigma$, $b$ being on the
inner side of the facets $ay_iy_{i+1}$ and $ay_{i+1}y_{i+2}$.
\end{proofcand}

For positive configurations all the $t_i$ increase. The colouring with $y_1$ on the side of $a$ needs $t>t_1$,
$t<t_2$ and $t>t_3$, the other $t<t_1$ and $t>t_2$; with four pages the first meets only the triples $123$
and $234$, and with three pages both meet only $123$. This
gives the counts $3,2,1$ of Proposition~\ref{prop:positivesections} without sign variation. Beyond positivity
the corollary shows where extra sections come from: the crossings must zigzag, which by the last formula means
that the minors of four consecutive pages alternate in sign, and the non-consecutive triples must agree as well.

Kirchberger's theorem decides separability by the subsets of five points, and by Watson's refinement those
containing any one chosen point suffice \cite{Watson}. Choosing both ends of an edge does not work: in the positive
book with four pages the colouring with $y_1$ on the side of $b$ needs $t<t_1$ and $t>t_2$; each condition holds on
part of the spine, so every five points containing $a$ and $b$ are separable, yet the colouring is not. Six points
containing $a$ and $b$ do suffice, by Helly's theorem in the three-dimensional set of affine functions with
$f(b)-f(a)=1$ and $f(a)<0<f(b)$; Proposition~\ref{prop:corner} replaces them by the order of the crossings along
the edge.

\begin{remark}[the zigzag]\label{rem:zigzag}
For $n\ge6$ the spine of a positive fill is the intersection of its tiles, so it is determined by the tiles alone.
Orient it from $x_1$ to $x_n$, order the other two vertices $x,y$ of each tile so that
$\det(x_n-x_1,x-x_1,y-x_1)>0$, and join the corners on $x_1y$ and $xx_n$. For positive configurations this gives the
zigzag triangulation of the $(2n-4)$-gon, for every separating plane, and its colourings are a Catalan-type, hence
regular, triangulation of $\mathcal A_{2n-4,k,2}$ \cite{LPW,PSBW}. It differs from the sign-flip triangulation
\cite[Definition~11.31]{PSBW} for $1\le k\le2n-7$ (computed for $n\le9$). For $n=5$ the tiles share a triangle, and
a positive bipyramid with an orientation-preserving affine symmetry of order three that permutes the three choices
shows that no rule using only the tiles and the orientation of space can choose one. Metric rules on the section,
such as the shorter diagonal, depend on the plane.
\end{remark}

\section{Sections across realizations}\label{sec:realizations}

We now fix the labelled tiles of a fill and vary its realization: which colourings have a section in some, in
every or in no realization, and which can have sections together.

\begin{lemma}[restriction to a connected sub-fill]\label{lem:restrict}
Let $X$ be a realization of a stacked fill with tiles $K$: the fill is built by stacking, $X$ is in convex position, the tiles
triangulate $\conv X$, and every face lying in exactly one tile is a facet of $\conv X$ with all other points strictly on its inner
side; no general position is assumed. Call two tiles \emph{adjacent} if they share a face, and let
$S\subseteq K$ be a non-empty set of tiles that is connected for this relation, with $V(S)$ the set of points of its tiles.
Then $S$ is a stacked fill on $V(S)$ and the points $X_{V(S)}$ form a realization of it: they are in convex position, the
tiles of $S$ triangulate their hull, and every face lying in exactly one tile of $S$ is a facet of that hull with all other
points of $V(S)$ strictly on its inner side. Moreover each balanced colouring of $K$ restricts to a balanced colouring
of $S$, this is a bijection between the three colourings of $K$ and of $S$, and a plane separating a colouring of $K$ separates
its restriction.
\end{lemma}

\begin{proofcand}
The tiles are the vertices of a tree, adjacent tiles being joined, since each stacking attaches one tile along one face. A
connected proper subset $S$ of the vertices of a tree omits a leaf, so by induction on $|K\setminus S|$ it is enough to remove one leaf tile
$\tau\notin S$, check the statements for $K'=K\setminus\{\tau\}$, and apply the induction to $X_{V'}$ and $S\subseteq K'$.
Let $F=\{a,b,c\}$ be the face that $\tau$ shares with its neighbour and $v$ the fourth point of $\tau$.

\emph{The apex is in no other tile, and $K'$ is a stacked fill.} Take a stacking order of $K$. If a tile $\sigma\ne\tau$
contains $v$, take the first one; it is stacked on a boundary face containing $v$, which lies in a tile already placed and
containing $v$. The only such tile is $\tau$, since $v$ is the new point of $\tau$ or $\tau$ is the first tile; but $\tau$ shares only $F\not\ni v$ with another tile. So $v$ lies only in $\tau$,
no tile is stacked on a face of $\tau$ other than $F$, and the order with $\tau$ omitted (started from the neighbour if $\tau$
was first) stacks $K'$ on $V'=V\setminus\{v\}$.

\emph{Every other point lies strictly across the plane $abc$ from $v$.} The three faces $vab$, $vbc$, $vca$ of $\tau$ lie in no
other tile, so they are facets of $P=\conv X$; they close up around the vertex $v$, so they are all the facets of $P$ at $v$,
and the edges of $P$ at $v$ are $va$, $vb$, $vc$. The tangent cone of $P$ at $v$ is generated by its edges, so for $x\in X$
\[
x=v+\alpha(a-v)+\beta(b-v)+\gamma(c-v),\qquad \alpha,\beta,\gamma\ge0 .
\]
If $\alpha+\beta+\gamma\le1$, then $x$ lies in $\tau$; being a vertex of $P$, it is a vertex of $\tau$. So for
$x\notin\{v,a,b,c\}$ the sum exceeds $1$, which says that the affine function $h$ with $h=0$ on $F$ and $h(v)=1$ has $h(x)<0$.

\emph{The tiles $K'$ triangulate $P'=\conv X_{V'}$, and the facets persist.} Since $V'\subset\{h\le0\}$, $P'\subseteq P\cap\{h\le0\}$.
A point of $P\cap\{h\le0\}$ lies in a tile; if the tile is $\tau$ the point lies in $F$, a face of the neighbour of $\tau$.
So $P\cap\{h\le0\}\subseteq\bigcup K'\subseteq P'$, and the three sets are equal. Thus the tiles of $K'$ triangulate $P'$. A point of
$V'$ is extreme in $P\supseteq P'$, hence in $P'$. A face of $K'$ lying in one tile of $K'$ is either a face lying in one
tile of $K$, a facet of $P$ with the rest of $V$, hence of $V'$, strictly inside, or it is $F$, with $h<0$ at every other point of $V'$.

\emph{Colourings.} A balanced colouring of $K$ is balanced on the tiles of $K'$. On $\tau$ the face $F$ carries two points of one colour and one
of the other, and $v$ must take the colour of the single one, so the colouring of $K$ is determined by its restriction to
$K'$; hence restriction is injective on colourings up to exchange, and as both fills have exactly three
(Proposition~\ref{prop:disks}(a)), bijective. A plane separating the colouring of $K$ separates the restriction, whose
classes are subsets of the classes.
\end{proofcand}

\begin{proposition}[sections across realizations]\label{prop:realizations}
Fix the labelled tiles of a stacked fill and vary the realization $X$ among those with the same fill.
\begin{enumerate}[label=(\alph*)]
\item Every balanced colouring is separable in some realization, and every realization is joined to one where it is
separable by a path along which the fill persists: for every tile $\{a,b,c,d\}$ the sign of $[a\,b\,c\,d]$ is constant, and
for every hull facet $\{a,b,c\}$, that is, every face lying in exactly one tile, the sign of $[a\,b\,c\,d]$ is
constant against every point $d$ not on it, so that all other points stay strictly on the inner side of each hull facet. The
orientations of the remaining quadruples may change sign or vanish, so the points between the ends need not be in
general position. A path in general position keeps every orientation, so it cannot change which colourings are separable.
\item A balanced colouring is separable in every realization iff it is the colouring of a spine.
\item Some realization has no separable balanced colouring iff the fill has no spine, that is, iff $t\ge4$ and the
tiles do not share an edge. For $n\ge6$ no realization has all three separable.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) Realize the first tile with its colour classes on either side of the plane $z=0$. Every hull facet has both
colours, so its relative interior meets both sides; place each stacked point just beyond its facet, over a point of
the facet on the side of its colour, close enough to lie beyond that facet only. The new facets again have both colours.
For the path, induct along the stacking, with the clause above as the invariant: given a path for the earlier points,
along which every earlier point stays strictly inside each of their hull facets, place the next one beyond the moving
facet at a fixed small distance from its barycentre. By compactness of the earlier path, a small enough distance keeps
the new point beneath every other hull facet and every earlier point strictly inside each of the three new facets, which
are small tilts of the old one. The region allowed for the new point at either end is an intersection of open
half-spaces, hence convex, so the ends are joined by segments.

(b) A spine is a hull edge; a supporting plane at that edge, moved slightly inward, separates its two points from the
rest. Conversely, let both colour classes have at least three points, and remove the last stacked point $v$. If the
restricted colouring still has two classes of at least three points, block it by induction and stack $v$ anywhere.
Otherwise the smaller fill has a spine $ab$, so its tiles $\{a,b,y_j,y_{j+1}\}$ form a book around $ab$, $v$ joins the
class $\{a,b\}$, and $v$ is stacked on a face $\{a,y_j,y_{j+1}\}$. The pages span less than a half-turn at the hull edge
$ab$, so for $w'$ inside the edge $y_jy_{j+1}$ the plane through $a$, $b$ and $w'$ meets the smaller hull only in the
triangle $abw'$. A segment $y_iy_l$ joining points on opposite sides of this plane, other than $y_jy_{j+1}$, is not an
edge, so its interior lies inside the hull and crosses the plane at a point $z$ inside $abw'$. Taking $w$ on the segment
$aw'$ close enough to $w'$, the point $z$ lies inside $abw$; this is an open condition, so placing $v$ just beyond
$w\in\{a,y_j,y_{j+1}\}$ keeps $y_iy_l$ through the triangle $abv$, and the colouring is not separable.

(c) If the fill has a spine, its colouring is separable by (b). If not, $n\ge7$; the two fills with seven points and
no spine (a path and a star of four tiles) have explicit rational realizations in which every colouring is blocked by a
segment through a triangle (Section~\ref{sec:computations}). For larger $n$ remove a leaf tile. If the smaller fill has
no spine, induct and stack the last point anywhere. If it is a book with at least seven points, realize it on the
moment curve with the spine at the ends: its other two colourings alternate on the remaining points, and five
consecutive ones give a segment through a triangle for both. The last tile does not contain the spine, so as in (b)
the last point joins the spine's class and can be placed to block it as well. 

By Lemma~\ref{lem:restrict}, deleting a vertex of degree three from a
realization leaves a realization of the smaller fill, and restriction keeps separability; likewise, for three tiles
connected in the dual graph, the points of the three tiles form a realization of a six-point book, and the three colourings
of the fill restrict to its three. On the six-point fill with
tiles $0125$, $0235$, $0345$ every maximal minor of $(1,x_i)$ other than $D=\Delta_{1234}$ has a sign fixed by the
hull, and the affine dependence of $x_0,\dots,x_4$ has coefficients with signs $(\sgn D,-,+,-,+)$; whatever the sign
of $D$, it blocks one of the two colourings other than the spine's, and both when $D=0$. So no realization with
$n\ge6$ has three separable colourings.
\end{proofcand}

\begin{proposition}[two sections at once]\label{prop:coexist}
Two balanced colourings of a stacked fill are separable in a common realization iff every edge monochromatic in the
third lies in at most two tiles. So for $n\ge6$ the largest number of colourings separable at once is two if some
colouring has all its monochromatic edges in at most two tiles, and one otherwise.
\end{proposition}

\begin{proofcand}
In a tile the classes of a balanced colouring are the ends of a pair of opposite edges, so every edge is monochromatic
in exactly one of the three colourings $C_1,C_2,C_3$, and $C_1$ and $C_2$ both change colour exactly along the
$C_3$-monochromatic edges. Suppose such an edge $e$ lies in three tiles. The tiles containing $e$ form a path in the dual tree (an edge enters at one tile and each
later tile containing it is stacked on a face containing it), so three of them are consecutive and in particular connected. By
Lemma~\ref{lem:restrict} a realization restricts to a realization of the six-point fill they span, a book with spine $e$, and
$C_1$, $C_2$, $C_3$ restrict to its three colourings, $C_3$ to the spine colouring; a separating plane restricts as well. The six-point argument of
Proposition~\ref{prop:realizations}(c) blocks one of the two non-spine colourings of the book, so $C_1$ or $C_2$ is not separable.

Conversely, keep two planes $H_1$, $H_2$ separating $C_1$, $C_2$ while stacking. To stack $v$ on a hull face
$\{a,b,c\}$ of a tile $\{a,b,c,w\}$, label so that $c$ and $b$ are the partners of $w$ in $C_1$ and $C_2$; then $bc$
is the face's $C_3$-monochromatic edge, and $v$ needs a point of the face on the side of $c$ for $H_1$ and of $b$ for
$H_2$. With the values of the two affine functions at $a$, $b$, $c$ written $(-A,-B)$, $(-U,V)$, $(W,-Z)$, all six
positive, the planes cross $bc$ at $Z/(V+Z)$ and $W/(W+U)$ from $c$, and such a point exists iff $WV>UZ$, that is,
iff $H_2$ is crossed first; otherwise $(V/U)x+y\le0$ on the face. When it exists, the two cut lines meet inside the
face and $a$ lies in the opposite quadrant, so points of the allowed region on either side of the line through $a$ and
that intersection give the new $C_3$-monochromatic edge $va$ either order of crossings. The first tile realizes any
orders on its two $C_3$-monochromatic edges. Every later tile containing a $C_3$-monochromatic edge is stacked on a
face containing it and imposes one order on it, so if each lies in at most two tiles no edge receives two
requirements, and fixing every order when the edge is created completes the induction.
\end{proofcand}

\begin{proposition}[the fills that allow two sections]\label{prop:twosections}
Let $n\ge6$. A stacked fill allows two sections at once iff its dual tree is a path $T_1,\dots,T_{n-3}$ and at most two
colourings occur among $w_2,\dots,w_{n-4}$, where $w_i$ is the colouring in which the edge common to $T_{i-1}$, $T_i$
and $T_{i+1}$ is monochromatic. Up to relabelling, these fills correspond to the compositions of $n-5$ up to reversal,
a part $r$ being a maximal book of $r+2$ tiles around one edge; there are $2^{n-7}+2^{\lfloor(n-5)/2\rfloor-1}$ of them
for $n\ge7$, and one for $n=6$. In the book on $n-3$ tiles two pairs of colourings are separable at once, in every other
such fill exactly one pair.
\end{proposition}

\begin{proofcand}
By Proposition~\ref{prop:coexist} a fill allows two sections iff some colouring has all its monochromatic edges in at
most two tiles; call it thin. If a tile $\{u,x,y,z\}$ has neighbours across its faces opposite $x$, $y$ and $z$, every
colouring pairs $u$ with one of them, say $x$, and the edge $ux$ lies in the faces opposite $y$ and $z$, so in three
tiles: no colouring is thin. So the dual tree of a fill that allows two sections is a path. On a path let $p_i$ be the
vertex of $T_i$ not in $T_{i-1}$ and $q_i$ the vertex of $T_i$ not in $T_{i+1}$. The tiles containing a vertex, and
hence an edge, form an interval of the path, so an edge in three tiles lies in
$T_{i-1}\cap T_i\cap T_{i+1}=T_i\setminus\{p_i,q_i\}$ for some $i$, and a colouring is thin iff it is none of the $w_i$.
Across the face $T_i\cap T_{i+1}$ the vertices $q_i$ and $p_{i+1}$ have the same colour in every colouring, so
$w_{i+1}=w_i$ iff $q_{i+1}=p_i$, and then the two triples share their common edge: a run of equal letters is a book. A
bijection of $T_1$ that fixes $q_1$ and matches the colourings of two path fills as their words $w_2\cdots w_{n-4}$
prescribe extends tile by tile along the path, so two path fills are isomorphic iff their words agree up to renaming the
colourings and reversal, and every word occurs. A word with at most two letters is determined, up to renaming, by its run
lengths, a composition of $L=n-5$, and reversal reverses it; by Burnside's lemma there are $(2^{L-1}+2^{\lfloor
L/2\rfloor})/2$ such classes. The word of the book has one letter and misses two colourings, every other such word one.
\end{proofcand}

Two sections at once become rare: the fills that allow them are $1$, $2$, $3$, $6$, $10$, $20$, $36$ and $72$ of the
$1$, $3$, $7$, $24$, $93$, $434$, $2110$ and $11002$ stacked fills with $6$ to $13$ points. The first six agree with the
central binomial coefficients $\binom{n-5}{\lfloor(n-5)/2\rfloor}$, the next two do not. The largest number is not the minimum over the seven-point sub-fills: the eight-point path with tiles $0124$,
$0123$, $0135$, $0356$, $0567$ allows one, while both its seven-point sub-fills allow two.

\begin{remark}[Deodhar coordinates]\label{rem:deodhar}
A configuration in general position lies in the top Deodhar component of $\mathrm{Gr}(4,n)$, a torus whose
coordinates are the signed weights of a network, with the totally positive configurations as its positive orthant
\cite{TalaskaWilliams}. The signs of these weights do not determine which colourings are separable: two configurations
with six points, the same tiles $1236$, $1345$, $1356$ and the same signs on every chamber minor, hence on every
weight, differ in their separable colourings, and only the minor $\Delta_{2456}$ changes sign between them. In the positive case the count is governed by sign variation (Proposition~\ref{prop:positivesections}); in
general it is decided along any section corner by the order in which the planes of straddling triples cross it
(Proposition~\ref{prop:corner}). No rule using only the fill can decide it
(Proposition~\ref{prop:realizations}), and the computations find obstructions that need every tile of the
fill for every number of points from seven to ten, so the criterion cannot be made local.
\end{remark}

\begin{remark}[the $m=1$ amplituhedron]\label{rem:mone}
Let $X$ be positive and $p$ a point with $[p\,x_i\,x_j\,x_k]>0$ for $i<j<k$ (on the moment curve, any
parameter below the first). The affine functions vanishing at $p$ form a totally positive $3$-plane in the row
space $V$, and in the chart of planes missing $p$ the hyperplanes $\{f:f(x_i)=0\}$ form the cyclic arrangement
of \cite[Definition~6.10]{KarpWilliams}: its unbounded regions are the sign vectors with at most two changes,
its bounded regions those with three, and their union is the amplituhedron $\mathcal A_{n,3,1}$ of the data
$(1,x_i)$ \cite[Corollary~3.19, Proposition~6.14, Theorem~6.16]{KarpWilliams}. So the section of the spine is an
unbounded region, cut by planes through $p$; the other sections for $n=5$ and $n=6$ are top-dimensional strata of
$\mathcal A_{n,3,1}$, labelled by the positroids with a uniform block $U_{3,4}$ on four consecutive points and
loops elsewhere \cite[Definition~5.12]{KarpWilliams}; and for $n\ge7$ no section lies in $\mathcal A_{n,3,1}$.
The picture survives without positivity whenever some point $p$ sees $X$ as a convex $n$-gon: the affine
functions vanishing at $p$ then form a totally positive $3$-plane for the cyclic order of the polygon, and
\cite[Section~9]{KarpWilliams} applies. A colouring whose classes are two arcs of the polygon is cut by a plane
through $p$, and every other section is a bounded region: all its planes leave $p$ on one colour side.
Consecutive vertices of the polygon span hull edges, so such a point needs a Hamiltonian cycle in the graph of
the hull. The fill $0123$, $0124$, $0135$, $0236$, $1237$, $0148$, $0249$, $124a$ with eleven points has none:
each of the six points stacked on the bipyramid $01234$ has its three neighbours among its five vertices, so a
Hamiltonian cycle would need twelve edges at five vertices. Yet each of its colourings is separable in some realization
(Proposition~\ref{prop:realizations}); and separable colourings that are two arcs of no such polygon occur
already for the seven-point book.
\end{remark}

\section{Positive data for the $m=2$ amplituhedron}\label{sec:data}

The corners of a section are positive data for $\mathcal A_{2n-4,1,2}$ (Proposition~\ref{prop:sections}). This
section asks which positive data of higher rank a section provides, and which sign chambers such data select.

\begin{proposition}[positive data and the cyclic order]\label{prop:higherk}
Let $q_1,\dots,q_N$, $N=2n-4$, be the corners of a planar section in boundary order, and $r=k+2\le N-1$.
\begin{enumerate}[label=(\alph*)]
\item If vectors $z_1,\dots,z_N\in\R^r$ have all ordered maximal minors of one sign, so do $z_2,\dots,z_N$
followed by $(-1)^{r-1}z_1$; without the sign, for even $r$, exactly the minors containing $z_1$ change sign. Hence for
even $k$ at most one rotation of the boundary order, with its reverse, lists such vectors with minors of one sign.
\item Let $x_i=(t_i,t_i^2,t_i^3)$ with $t_i=2i-n-1$. The map $\sigma=\mathrm{diag}(-1,1,-1)$ preserves the positive
fill, the spine colouring and the plane $y=(n-2)^2$, and rotates its section by $N/2$ corners. For even $k$, vectors
attached to the corners by any rule that commutes with $\sigma$ up to positive scalars are not positive data for
$\mathcal A_{N,k,2}$, not even after changing the signs of some of them. In particular no rule that chooses points on
the crossed hull edges, or heights over the section, and commutes with affine maps gives positive data for
$\mathcal A_{2n-4,k,2}$ on all positive configurations.
\item For odd $k=2m-1$, let $\varphi_i$ be the angle of $q_i$ about the centroid of the corners, measured in the
metric given by the inverse of their covariance. The rows $(1,\cos\varphi_i,\sin\varphi_i,\dots,\cos
m\varphi_i,\sin m\varphi_i)$ are positive data for $\mathcal A_{N,k,2}$: each ordered maximal minor equals
$2^{2m^2}\prod_{a<b}\sin\frac{\varphi_{i_b}-\varphi_{i_a}}2>0$, in every rotation of the boundary order. An affine map
changes them by a linear map of determinant $1$, or $(-1)^m$ if it reverses orientation; so for $k\equiv3\pmod 4$
they are also positive in the reversed order.
\item For odd $k=2m-1$ with $k\le 2n-8$, let $\tau_i$ be the signed area of the triangle $q_{i-1}q_iq_{i+1}$. The rows
$\tau_i(1,\cos\varphi_i,\sin\varphi_i,\dots,\cos m\varphi_i,\sin m\varphi_i)$, defined for any $N$ points with
nonsingular covariance and none at their centroid, have all ordered maximal minors of one sign exactly when
$q_1,\dots,q_N$ are the vertices of a strictly convex polygon in this cyclic order; they are positive data exactly when
the order is counterclockwise, or for $k\equiv1\pmod4$ either orientation.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) Moving one row past $r-1$ others is $r-1$ transpositions. In the rotation by $j$ a subset with $s$ wrapped rows
changes by $(-1)^{s(r-s)}$, which is $(-1)^s$ for even $r$, and both parities of $s$ occur when $N\ge r+1$.
(b) Suppose signs $s_i$ make the rows $s_iz_i$ uniformly signed in some listing. Exchanging one index of a subset for
another shows that they are unique up to a common sign, and by (a) passing to the next rotation changes, for even
$r$, exactly the sign of the wrapped row. So the
products $s_is_{i+1}$ over consecutive corners, each taken in a listing in which the two are consecutive, are well
defined, and their product around the polygon is $(-1)^{r-1}=-1$. If $z_{\sigma(i)}=\lambda_iz_iA$ with $\lambda_i>0$,
these products are invariant under $\sigma$, which rotates the $N$ sides of the polygon by $N/2$ without fixed
sides; so their product is a product of squares, a contradiction. For the rotation: $x_1x_j$ is the corner in position
$j-1$, and $\sigma(x_1x_j)=x_{n+1-j}x_n$ the one in position $n-3+j$. Points of $\R^{k+1}$ chosen by a rule that
commutes with affine maps give rows $(1,y_i)$ with $\lambda_i=1$.
(c) With $w=e^{i\varphi}$ the row is $(w^{-m},\dots,w^m)B$ for a constant matrix $B$ with
$\det B=(-1)^m(2i)^{-m}$, and $\prod_{a<b}(w_b-w_a)=(2i)^{m(2m+1)}\prod_jw_j^m\prod_{a<b}\sin\frac{\varphi_b-\varphi_a}2$.
The centroid lies inside the polygon, so the angles increase once around and every half-difference lies in
$(0,\pi)$; the rows are $2\pi$-periodic, so rotating the order changes nothing. An affine map moves the metric frame by
an orthogonal map, $\varphi\mapsto\pm\varphi+\alpha$, acting by a rotation on each harmonic, with $m$ reflections for
the minus sign.
(d) The minors are those of (c) multiplied by $\prod_{i\in I}\tau_i$. If they have one sign, no $\tau_i$ vanishes and
no two corners lie in one direction from the centroid. Let $\pi$ be the cyclic order of these directions and $s_i$ the
sign of $\tau_i$; the minor of $I$ has the sign of $\prod_{i\in I}s_i$ times the sign of the permutation from the
order of $I$ to its order in $\pi$. If the latter product is constant over all $(k+2)$-subsets and $N\ge k+4$, then
$\pi$ is the boundary order or its reverse and $s$ is constant: for two corners $a,b$ and a set $K$ of $k+1$ further
corners, the conditions for $K\cup\{a\}$ and $K\cup\{b\}$ show that the number of pairs $\{a,x\}$ and $\{b,x\}$,
$x\in K$, inverted by $\pi$ has a fixed parity; exchanging elements of $K$ shows that the inversions of $a$ and $b$
against any third corner agree up to a constant, so $\pi$ inverts exactly the pairs across a partition of the corners
into two blocks (or all pairs within them), and the partition must be into two arcs: $\pi$ is a rotation of the
boundary order or of its reverse. Then all turns have one sign and the corners go once around their centroid; since
the centroid is interior to their convex hull, the polygon is star-shaped about it and simple, and a simple polygon
whose turns all agree with its orientation is strictly convex. The opposite combinations contradict the orientation of
a simple polygon. For $N=k+3$ the argument fails, and so does the statement: some non-convex hexagons give data of one
sign for $k=3$.
\end{proofcand}

\begin{remark}[higher $k$]\label{rem:higherk}
\emph{Marked data.} Positive data for $\mathcal A_{2n-4,k,2}$ with $k=2$ can be placed on the same hull edges. For a convex polygon with
corners $q_1,\dots,q_N$ in order, heights $h_i=B^{\,i}$ with $B$ large make every ordered $4\times4$ minor of
$(1,q_i,h_i)$ positive, and moving each corner slightly along its own hull edge, so that the separating affine function
takes the value $\varepsilon h_i$ there, realizes these data. This depends on a marked first corner and an arbitrary
hierarchy of heights, and by Proposition~\ref{prop:higherk}(b) some mark is unavoidable for even $k$; positivity forces
the lower and upper hulls of the lifted polygon to be the fans from its first and last corners, but these fans do not
suffice. The obstruction concerns the data matrix, not the amplituhedron: the lines spanned by the rows can be chosen
without a mark, for instance the half-angle rows $(\cos\frac{\varphi_i}2,\sin\frac{\varphi_i}2,\dots,
\cos\frac{(k+1)\varphi_i}2,\sin\frac{(k+1)\varphi_i}2)$, which change sign once around the polygon; the twisted cyclic
symmetry \cite[Remark~2.9]{PSBW} relates the sign choices, and $\mathcal A_{N,k,2}$ does not depend on where the polygon
is cut. In the language of \cite[Remark~6.3]{PostnikovICM}, the cyclically labelled positive Grassmannian is cyclically
symmetric, while its identification with ordered minors is not for even rank. For equally spaced angles the data of
Proposition~\ref{prop:higherk}(c) are the cyclically symmetric point of \cite{GKL}; in general they use the
covariance-normalized directions of the corners about their centroid, positivity follows from the strict cyclic order
of these directions, and they are neither rational nor on the hull edges.

\emph{Data that see convexity.} Part (d) of Proposition~\ref{prop:higherk} restores what the angle data lack: weighted by the turns $\tau_i$ they are
positive exactly on strictly convex sections, while unweighted they are positive on every polygon, listed counterclockwise, that is strictly
star-shaped about the centroid of its corners. On a section both define the same amplituhedron, since the weights are positive.
For $k=2n-7$ the rows of a basis of $\tau^\perp$, with alternating signs, are rational natural data of rank $N-1$,
positive whenever all turns are positive; replacing $\tau_i$ by
$\max(0,\min_TA_T)+\max(0,\min_T(-A_T))$, over the cyclically ordered triangles $T$ at $q_i$, gives data of rank $N-1$
that are positive exactly when the section is convex. For $k=2n-9$ there
are rational natural data that use the positions of the corners: with $V$ the column span of $(1,q_i)$, the
alternating dual $\mathrm{alt}(V^\perp)$ has maximal minors proportional to the complementary minors of $V$
\cite[(3.5)]{GalashinCritical}, \cite[(4.6)]{GalashinLam}, so it is positive exactly when the section is convex. None
of the natural heights tested (positions along the edges, a second affine function, the paraboloid, rates along a
pencil of parallel planes, trace-free quadratic heights) gives positive data on positive configurations; data built
linearly from a pencil of parallel sections have rank at most five, and for positive configurations with $n\ge6$ they
are dependent on the $n-2$ corners next to one end of the spine.

\emph{What the data decide.} The tilings themselves need no data: the
triangulations of Remark~\ref{rem:zigzag} give positroid tilings of the $G$-amplituhedron
$\mathcal G_{2n-4,k,2}\subset\mathrm{Gr}_{2,2n-4}$ for every $k$ \cite[Definition~11.9 and Section~11.2]{PSBW}, and
positive data realize them in $\mathcal A_{2n-4,k,2}$. What the data decide is which sign chambers are nonempty \cite[Remark~10.8]{PSBW}; already for $k=1$ the chamber of
\cite[Example~11.27]{PSBW} on a hexagonal section changes with the separating plane, as Proposition~\ref{prop:chambers}
describes. For $N=k+3$ the data decide nothing: the rows of positive $Z\in\mathrm{Mat}_{k+3,k+2}$ have one linear
dependency, with alternating signs, so a chamber is nonempty iff this alternating sign vector is a vector of the
rank-two oriented matroid given by the chamber's signs, a condition independent of $Z$; since every chamber is
nonempty for some $Z$ \cite[Theorem~11.5]{PSBW}, all of them are nonempty for every $Z$. In particular the angle data
of Proposition~\ref{prop:higherk}(c) leave all $26$ chambers of $\mathcal A_{6,3,2}$ nonempty on every hexagonal
section. For $N=8$ the data select: on the sections of the six-point configurations computed, the marked data for
$k=2$ leave between $1061$ and $1093$ of the $1191$ chambers of $\mathcal A_{8,2,2}$ nonempty, and the angle data (and
the turn-weighted data, which define the same chambers) between $2368$ and $2410$ of the $2416$ chambers of
$\mathcal A_{8,3,2}$; in both cases the selection changes with the separating plane, and two configurations with the
same fill, colouring and order type select differently, so it is not a property of the fill.

\emph{Data from the quadrangulation and the tiles.} Rational natural data for every odd $k$ come from the quadrangulation (Proposition~\ref{prop:quaddata}); they do not
see convexity, and for $k=1$ they are a conic polygon with the combinatorics of the section, not the section itself.
The tiles' shapes can enter: any rule that commutes with affine maps and relabellings and gives each tile a rational
point $(X,Y)$ of $X^2+Y^2=2$ in the open first quadrant, as the cross ratios $X^2/2$ and $Y^2/2$ of its two pairs of
opposite sides, and each common side a positive rational factor inverted by reversing the order, gives a unique
configuration with rational natural positive Veronese data; the areas of the triangles of each tile's quadrilateral,
or the values of the separating affine function at its vertices, supply such rules.

\emph{Data from the corners alone.} Several routes to data built from the corners alone are closed. Positive data
determined by the cyclic order alone and equivariant under cyclic relabelling are the cyclically symmetric point up to
positive row rescaling (using the twisted shift in even rank). For $2\le r=k+2\le N-2$ its cross ratio
$\Delta_{S+ac}\Delta_{S+bd}/(\Delta_{S+ab}\Delta_{S+cd})$ on four consecutive indices $a,b,c,d$, with $S$ a set of $r-2$ further indices, is $4\cos^2(\pi/N)$, irrational
for $N\ge7$ \cite{Niven}; for the same reason, in this range, no planar bipartite graph with a rotational symmetry of order $N$
realizes the top cell of $\mathrm{Gr}_{k+2,N}$, since unit weights would give that point with integer Pl\"ucker
coordinates \cite[Theorem~7.1]{PostnikovICM}, \cite[Section~7.4]{GalashinCritical}. For $r=N-1$, that is $k=2n-7$, there is no room for $S$ and both conclusions fail: the cyclically symmetric point of $\mathrm{Gr}_{N-1,N}$ is the hyperplane orthogonal to $(1,-1,\dots,1,-1)$, rational with all maximal minors equal (for $N=8$, $k=5$, the rows $e_j+e_{j+1}$ have all maximal minors $1$), unit weights on a single interior vertex joined to every boundary vertex realize it, and rational natural data for this $k$ were given above. Symmetry alone cannot force irrational data:
an affine map of finite order preserving a configuration with rational points has order $1$, $2$, $3$, $4$ or $6$, a
symmetry of the fill, the colouring and the plane acts on the corners of the section with order $1$, $2$ or $4$, since it
fixes a common side or a tile of the quadrangulation, and for each such order, and the dihedral groups they generate,
the Veronese images of rational orbits on $\mathbb{RP}^1$ are rational positive points fixed by the group, in every odd
rank. What makes the full rotation special is arithmetic: in odd rank $r=2m+1$ the cyclically symmetric point has the eigenvalues
$e^{2\pi il/N}$, $|l|\le m$, of the shift, which are not closed under the Galois group once $N\ge7$ and $r\le N-2$.

\emph{Lines through the corners.} For odd $k$ the degree-$(k+1)$ Veronese map sends a line through each corner to a
row, defined up to a positive factor. For $r=k+2\le N-2$ these rows are positive only if the lines are in cyclic order,
by the combinatorial step in the proof of Proposition~\ref{prop:higherk}(d). In this range, on the symmetric
configuration of Proposition~\ref{prop:higherk}(b), positivity therefore fails for lines transforming under the half-turn
$\sigma$ by a matrix $R$ with $R^2=I$, and for lines given by a rational map $f$ of the plane to $\mathbb{RP}^1$
without base points on the section boundary and satisfying $f(\sigma x)=Af(x)$ for a fixed projective
transformation $A$. Indeed, cyclic order would force $R$, or $A$, to be a nonidentity orientation-preserving
involution of $\mathbb{RP}^1$; no such $R$ has $R^2=I$, and such an $A$ gives odd degree along the boundary, whereas a
polynomial pair without common zeros on the boundary gives even degree. The half-angle lines escape both because they
transform by a quarter turn. For $r=N-1$ cyclic order is not forced: on the section of
Proposition~\ref{prop:higherk}(b) with $n=6$, in the plane $y=16$, the lines from the interior point
$(x,z)=(\frac{15}8,46)$ to the corners have slopes ranked $4,5,6,7,2,3,8,1$ in boundary order, which is not a cyclic
order, yet any seven of them induce an even permutation, so all eight ordered $7\times7$ minors of the degree-$6$
Veronese rows are positive. In rank $N-1$ the two half-turn hypotheses still preclude all ordered maximal minors
being positive unless $n\equiv3\pmod4$ (Proposition~\ref{prop:halfturntop}).

\emph{Projection centres.} Projections of the Veronese surface of the corners give positive data on every section of the census in
Section~\ref{sec:computations}, though not on every section (below), and no projection determined by the centroid and
covariance of the corners does so on all sections. Naturality and
rationality cost nothing in a family of data that depends linearly on one parameter $u$ (here a projection centre):
if the parameters giving positive data form a nonempty open cone, as the projection centres do on all $255$ sections of
the census in Section~\ref{sec:computations}, take the linear programme that maximises the least minor $t$ subject to
$\kappa_I(u)\ge t$ for all $I$ and $\sum_I\kappa_I(u)=1$, the minors $\kappa_I(u)$ being linear in $u$. Its optimal face
is bounded exactly when the functionals $\kappa_I$ span the dual space: a direction along which it is unbounded has
every $\kappa_I$ zero. When they do not, the minors depend on $u$ only through its class modulo their common kernel $K$,
which for centres of the Veronese surface is the intersection of the spans of the lifted corners $\nu(q_I)$ over the
subsets with $\kappa_I\ne0$; it is nonzero, for instance, when the corners lie on a conic, since every $\kappa_I$ is then a
multiple of that conic. One then works in the quotient: any rational representative of the class gives the same minors,
and the cone is pointed there. The span is the whole space on $251$ of the $255$ sections of the census and
on the section below; on the other four, all hexagonal, the six corners lie on a conic and $K$ has dimension $5$. In
either setting the barycentre of the vertices of the optimal face is a natural rational point of the cone.

\emph{A section with an empty cone.} The cone need not be nonempty on a section: an explicit balanced stacked configuration of
nine rational points has a strictly convex fourteen-corner section whose cone is empty, because seven increasing
five-subsets of its corners give cofactor rows with a positive rational dependence
(Section~\ref{sec:computations}). Thus the projection centres cannot supply positive data on every section, although
the selection principle above applies whenever the cone is nonempty.

\emph{Points on the crossed edges.} Points on the crossed hull edges near the corners, lifted by any polynomial, reduce to first order to planar data
containing the section's own data $(1,q_i)$ and one height. Points at a fixed fraction of every crossed edge admit no
lift at all, polynomial or not, on most sections, including the positive configurations on the moment curve with
$n\ge8$ for every fraction tested; and data depending affinely on several points of each edge have vanishing minors
as soon as five crossed edges share an end, as on every positive configuration with $n\ge7$.
\end{remark}

\begin{proposition}[positive data from the quadrangulation]\label{prop:quaddata}
Let a section have corners $q_1,\dots,q_N$ in boundary order, quadrangulated by the tiles. Points of
$\mathbb{RP}^1$ are written $[s:t]$, and $\chi(a,b,c,d)=\Delta_{ab}\Delta_{cd}/(\Delta_{ac}\Delta_{bd})$ is the cross ratio,
$\Delta_{ab}$ the determinant of representatives.
\begin{enumerate}[label=(\alph*)]
\item There are points $p_1,\dots,p_N$ of $\mathbb{RP}^1$ with rational coordinates, in the boundary cyclic order, such
that the four points of every tile have cross ratio $\tfrac12$ and two tiles with a common side are exchanged by the
projective involution of $\mathbb{RP}^1$ fixing the two ends of that side and reversing the orientation; they are unique
up to a projective map.
\item For odd $k=2m-1\le N-3$ the rows $(s_i^{2m},s_i^{2m-1}t_i,\dots,t_i^{2m})$, $p_i=[s_i:t_i]$, are rational positive
data for $\mathcal A_{N,k,2}$ (for $k\equiv1\pmod4$ in the counterclockwise order), and natural: a relabelling of the
corners induced by an affine map of space changes them by positive row scalars and a linear map. In particular rational
natural positive data exist for every odd $k\le N-3=2n-7$, including the range $3\le k\le2n-11$, in which
Remark~\ref{rem:higherk} gives no single rational formula built from the corners alone.
\end{enumerate}
\end{proposition}

\begin{proofcand}
Place one tile at $0,1,2,\infty$. If a tile is placed and $\{u,v\}$ is one of its sides, send $p_u,p_v$ to $0,\infty$; the
tile's other corners are $x<y$ in $(0,\infty)$ with $y/x$ the inverse cross ratio of the pair of sides adjacent to
$\{u,v\}$. The neighbouring tile's new corners must lie in $(-\infty,0)$, in the order the boundary prescribes, with the
ratio given by its own cross ratio and with $x'y'=e^2xy$ ($e=1$ here); the unique solution is
$x'=-x\sqrt{e^2/(\chi\chi')}$, where $\chi,\chi'$ are the cross ratios of the pairs of sides adjacent to $\{u,v\}$
in the two tiles; with $\chi=\chi'=\tfrac12$ and $e=1$ the root is $2$, so $x'=-2x$ and $y'=-x$, the images of $y=2x$ and $x$ under
$t\mapsto-t$. The side $\{u,v\}$ bounds the tiles placed so far,
so no placed point lies in $(-\infty,0)$ and the cyclic order is kept; along the dual tree every tile is placed once, and
the invariants determine each step up to the normalisation, so the configuration is unique up to a projective map. A
relabelling induced by an affine map carries the invariants to the invariants of the relabelled section (the side
invariant $x'y'/(xy)$ is inverted by a reversal of the boundary order), so the configuration changes by a projective map,
and the rows by positive scalars and the induced linear map. The determinant of the rows of an $r$-subset is
$\prod_{a<b}(s_at_b-t_as_b)$; in a chart where the points increase this is positive, and for odd $r$ every rotation of
the listing keeps the signs.
\end{proofcand}

\begin{proposition}[the chambers a section selects]\label{prop:chambers}
\begin{enumerate}[label=(\alph*)]
\item For positive data $Z_1,\dots,Z_N$ of $\mathcal A_{N,1,2}$ with no three long diagonals of a hexagon concurrent,
the nonempty sign chambers and the signs $\varepsilon_S$ of \cite[(11.28)]{PSBW} on the $\binom N6$ hexagons
$S$ of corners determine each other. For a section, $\varepsilon_S$ is the sign of a quartic in the coefficients of the
separating plane.
\item Let $n=5$, with tiles $abcd$ and $abce$, colour classes $\{a,b\}$ and $\{c,d,e\}$, and let $de$ cross the triangle
$abc$ at $P$. On the hexagonal section the long diagonal $q_{ac}q_{bc}$ is the common side of the two tiles; let $D$ be
the intersection of the other two. Then $D$ lies in the quadrilateral of the tile $abcd$ iff
$\mathrm{dist}(d,H):\mathrm{dist}(e,H)<|dP|:|Pe|$, and on the common side iff $H$ passes through the point $W=[\gamma_d\hat d-\gamma_e\hat e]$ of $\mathbb{RP}^3$, the harmonic
conjugate of $P$ with respect to $d$ and $e$ (at infinity when $P$ is the midpoint of $de$, and then the condition is that $H$ is parallel to $de$); for the listing $q_{ad},q_{bd},q_{bc},q_{be},q_{ae},q_{ac}$,
\[(11.28)=-\mu\,[a\,d\,b\,e]^2\,h(a)\,h(b)\,h(c)\,\bigl(\gamma_d\,h(d)-\gamma_e\,h(e)\bigr),\qquad \mu>0,\]
where $h$ is the separating affine function, also read as a linear form on the lifts $\hat x=(1,x)\in\R^4$, and $\hat c=\gamma_a\hat a+\gamma_b\hat b+\gamma_d\hat d+\gamma_e\hat e$.
The separating planes form an open tetrahedron in the dual space, cut by the planes through $W$ into two; so both
chambers of \cite[Example~11.27]{PSBW} occur for every five-point configuration and every colouring, and $W$ depends
only on the fill.
\item Let the three corners of a bracket of \cite[(11.28)]{PSBW} lie on edges of the fill two of which share a vertex
$x$, and let $P$ be the point of $\mathbb{RP}^3$ where the line of the remaining edge meets the plane of the two edges at $x$ (at infinity when the line is parallel to the plane). Then the
bracket is a nonzero constant times $h(x)\,h(P)$, the linear form $h$ being evaluated on fixed lifts of $x$ and $P$ to $\R^4$. If all four brackets split in this way, (11.28) is a binomial
$\kappa_1h(x_1)h(P_1)h(x_2)h(P_2)-\kappa_2h(x_3)h(P_3)h(x_4)h(P_4)$, and the condition compares two products of values
of $h$ at points fixed by the fill; for $h(y)=b+u\cdot y$ and the standard lift of a finite point $y$, $h(\hat y)$ is $\|u\|$ times the signed distance from $H$ oriented by $u$.
\end{enumerate}
\end{proposition}

\begin{proofcand}
(a) The nonempty chambers are the cells of the arrangement of diagonals inside the polygon \cite[Section~11.3]{PSBW}.
Every cell has a vertex, a crossing of two diagonals or a corner; at a crossing exactly two diagonals pass when no
three long diagonals of a hexagon concur, and the sign of a crossing relative to a third diagonal is fixed by the
cyclic order unless the three are the long diagonals of a hexagon, when it is $\pm\varepsilon_S$, because
$(Z_1\times Z_4)\times(Z_2\times Z_5)$ is a positive multiple of the crossing and its product with $Z_3\times Z_6$ is
(11.28). Conversely the triangle of the long diagonals of $S$ lies in chambers whose signs on them are
$(\varepsilon_S,-\varepsilon_S,\varepsilon_S)$, and the opposite signs are an empty chamber of the hexagon $S$. For a
section the corners are $h(v)\hat u-h(u)\hat v$ and each bracket is a quadratic form in $h$.
(b) Consecutive corners share a vertex, so each bracket in (11.28) is a product of two values of $h$ and a determinant;
expanding $\hat c$ gives the formula. With these corners
$\hat D=\hat d/h(d)+\hat e/h(e)-\hat a/h(a)-\hat b/h(b)$, so the plane $abD$ meets $de$ at the point dividing it in the
ratio $h(d):h(e)$, and $D$ is on the side of $d$ of the plane $abc$ iff $\gamma_d|h(d)|<\gamma_e|h(e)|$, with
$|dP|:|Pe|=\gamma_e:\gamma_d$. In the coordinates $h(a),h(b),h(d),h(e)$ the separating planes are an orthant
($h(c)$ then has the right sign), and $\gamma_dh(d)=\gamma_eh(e)$, that is $h(\gamma_d\hat d-\gamma_e\hat e)=0$, meets its interior.
(c) A corner on an edge $xy$ is $h(y)\hat x-h(x)\hat y$, so every term of the bracket contains $h(x)$: a term with
$\hat x$ twice vanishes. The third edge cannot complete a triangle of crossed edges, so by general position its line is not contained in the plane of the first two. If it too contains $x$, expansion gives a nonzero constant times $h(x)^2$ by independence of the four vertex lifts, and $P=x$. Otherwise the linear quotient vanishes for generic planes through $P$ with $h(x)\ne0$: the three projective intersections lie on the line of intersection with the first plane. Thus the quotient is a multiple of $h(P)$, also when $P$ is at infinity. This multiple is nonzero since for a generic plane avoiding $P$ and $x$ the third intersection lies off that line.
\end{proofcand}

In the computations of Section~\ref{sec:computations}, for the colouring of a spine each hexagon condition is constant, linear through an
explicit point (for the hexagons with a long diagonal in a face $abx$ of the fill the point comes from Desargues'
involution of the pencil of planes through the spine, and the chamber says on which side of that face the crossing of
the other two long diagonals lies), a dual conic or a quadric; other colourings add cubic and quartic walls. Four such walls on two eight-point configurations, which vanish at
vertices of the cone of separating planes and change sign inside it, are binomials as in (c) and absolutely
irreducible. For six points ($N=8$; a fill has three tiles sharing an edge), the separating planes of the $23$
coloured configurations computed realize between $810$ and
$1777$ chamber sets, counted by sweeping the arrangement of the $28$ walls, of degree at most four, across the open
tetrahedron of separating planes. The number is an affine invariant of the coloured configuration; in the computations
it is not determined by the fill, the colouring and the order type together: five configurations sharing all three
give between $815$ and $1751$ for one colouring. For
$k=2$ the marked data of Remark~\ref{rem:higherk} leave all $66$ chambers of $\mathcal A_{6,2,2}$ nonempty on every
hexagonal section computed.

\begin{proposition}[the half-turn in rank $N-1$]\label{prop:halfturntop}
Let $n\ge5$ and let $q_1,\dots,q_N$, $N=2n-4$, be the corners of the section of Proposition~\ref{prop:higherk}(b) in
boundary order, with coordinates $x=(x,z)$ centred so that the half-turn is $\sigma x=-x$; put $h=N/2=n-2$, so that
$\sigma q_c=q_{c+h}$ (indices modulo $N$), and $k=2n-7$, so that $r=k+2=N-1$. To lines
$\ell_1,\dots,\ell_N\in\mathbb{RP}^1$ attach the rows $(a^{N-2},a^{N-3}b,\dots,b^{N-2})$, $(a,b)$ spanning $\ell_c$,
defined up to positive factors. Suppose that either
(L) $\ell_{c+h}=R\ell_c$ for all $c$, for a fixed $R\in\mathrm{GL}_2(\R)$ with $R^2=I$; or
(R) $\ell_c=f(q_c)$ for a rational map $f$ of the plane to $\mathbb{RP}^1$ without base points on the section boundary
and satisfying $f(\sigma x)=Af(x)$ for a fixed projective transformation $A$.
\begin{enumerate}[label=(\alph*)]
\item If $n$ is even, the ordered maximal minors of the rows do not all have one sign; in particular the rows are not
positive data for $\mathcal A_{N,k,2}$.
\item If $n$ is odd and the ordered maximal minors all have one sign, that sign is $(-1)^{(n-3)/2}$. Such rows exist:
if $g$ is a polynomial with $g(\sigma x)=-g(x)$ whose values at $q_1,\dots,q_h$ are positive and increasing, then
$f=[1:g]$ has no base points, satisfies (L) and (R) with $R=A=\mathrm{diag}(1,-1)$, and its rows have all ordered
maximal minors of sign $(-1)^{(n-3)/2}$. So for $n\equiv3\pmod4$ these rows are positive data for $\mathcal
A_{N,k,2}$, and neither half-turn hypothesis of Remark~\ref{rem:higherk} precludes positivity in rank $N-1$ for
these $n$. For $n=7$, $g=-z+\frac1{10}x^2z-\frac1{10^4}x^3z^2$ takes
the values $\frac{1296467089}{62500000}<\frac{859693213}{20480000}<\frac{1675}{32}<\frac{37444237}{640000}<
\frac{1209961}{20000}$ at $q_1,\dots,q_5$, and all ten ordered $9\times9$ minors of the rows are positive.
\end{enumerate}
\end{proposition}

\begin{proofcand}
\emph{Signs.} If two lines coincide, the $N-2\ge1$ minors containing both rows vanish; so let the lines be distinct.
Choose $p\in\mathbb{RP}^1$ off them, representatives $v_c=(\cos\theta_c,\sin\theta_c)$ with
$\theta_p<\theta_c<\theta_p+\pi$, and let $\rho_c$ be the rank of $\theta_c$. The minor of the rows $I$, listed
increasingly, is the Vandermonde product $\prod_{a<b}\det(v_{i_a},v_{i_b})$ with factors
$\sin(\theta_{i_b}-\theta_{i_a})$, so it has the sign of the permutation $\rho|_I$. Deleting $j$ removes the
$(j-1)+(\rho_j-1)-2\#\{i<j:\rho_i<\rho_j\}$ inversions involving $j$, so the minor omitting $j$ has sign
$(-1)^{\mathrm{inv}(\rho)+j+\rho_j}$: the minors have one sign iff $j+\rho_j$ has a constant parity $\varepsilon$,
and the sign is then $(-1)^{\mathrm{inv}(\rho)+\varepsilon}$.

\emph{The action.} Let the minors have one sign. In case (L), $R\ne\pm I$, since otherwise $\ell_{c+h}=\ell_c$; so
$R$ has the eigenvalues $1$ and $-1$ and acts on $\mathbb{RP}^1$ as an involution with two fixed points, reversing the
orientation. In case (R), $\ell_c=f(\sigma^2q_c)=A^2\ell_c$ for $N\ge6$ distinct lines, so $A^2=\mathrm{id}$, and
$A\ne\mathrm{id}$. If $A$ preserved the orientation it would be conjugate to the map induced by the quarter turn;
compose $f=[f_0:f_1]$, with coprime polynomials, with the conjugating map, parametrize the boundary by
$\gamma:[0,1]\to\partial S$ with $\gamma(t+\frac12)=\sigma\gamma(t)$, and lift the angle of $(f_0,f_1)(\gamma(t))$
continuously to $G$. Then $G(t+\frac12)-G(t)-\frac\pi2\in\pi\mathbb Z$ is constant, so $G(1)-G(0)$ is an odd
multiple of $\pi$, whereas it is $2\pi$ times the winding number of $(f_0,f_1)$ about $0$. So in both cases
$\ell_{c+h}=B\ell_c$ for an involution $B$ of $\mathbb{RP}^1$ reversing the orientation. None of the $\ell_c$ is fixed by $B$,
since $\ell_{c+h}\ne\ell_c$, so $p$ can be taken to be a fixed point of $B$; then $B$ reverses the order of $\mathbb{RP}^1\setminus\{p\}$, and
$\rho_{c+h}=N+1-\rho_c$.

(a) Now $(c+h)+\rho_{c+h}=c+\rho_c+(h+N+1-2\rho_c)$, so a constant parity forces $h$, and $n$, to be odd.

(b) For $c\le h$ write $u_c=\rho_c$ and $T=\#\{c\le h:u_c>h\}$. Pairs inside $\{1,\dots,h\}$ give $\mathrm{inv}(u)$
inversions and pairs inside $\{h+1,\dots,N\}$ give $\binom h2-\mathrm{inv}(u)$; the pair $(c,d+h)$ is inverted iff
$u_c+u_d>N+1$, a condition symmetric in $c$ and $d$, so modulo $2$ only the pairs with $c=d$ count, and
$\mathrm{inv}(\rho)\equiv\binom h2+T$. Summing $\varepsilon\equiv c+u_c$ over $c\le h$, with $h$ odd, and using that
$\min(u_c,N+1-u_c)$ runs over $1,\dots,h$, gives $\varepsilon\equiv\binom{h+1}2+\binom{h+1}2+T\equiv T$. So the sign
is $(-1)^{\binom h2}=(-1)^{(h-1)/2}=(-1)^{(n-3)/2}$. For the rows of $[1:g]$ take $p$ the vertical line, fixed by
$\mathrm{diag}(1,-1)$: the slopes $g(q_c)$ give $\rho=(h+1,\dots,2h,h,\dots,1)$, and $j+\rho_j$ is odd for every $j$.
Such $g$ exist: $g(x)=(P(x)-P(-x))/2$ for a polynomial $P$ with $P(q_c)=c$ and $P(q_{c+h})=-c$, $c\le h$.
\end{proofcand}

\section{Computations}\label{sec:computations}

Table~\ref{tab:checks} summarises the checks of both parts, one row for each group of statements. All checks are exact
(integer or rational arithmetic) unless marked ``float'' (floating point) or ``interval'' (certified interval
arithmetic); ``prereg.''\ marks checks whose predictions were fixed before they were run, and ``2nd'' checks repeated
by separately written code. The last column lists negative controls, all of which fail as designed. The figures are
generated by a script that asserts every fact their captions state. Each row summarises one or more recorded runs. The table gives selected counts and controls. The six-point classification of Appendix~\ref{app:gale-six} comes with its certificate and an
exact checker; the other checks cannot be replayed from this document alone. Two witnesses on which Part~II rests are
given in full after the table.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\caption{Checks of the statements.}\label{tab:checks}\\
\toprule
Statement & Check & Controls\\
\midrule
\endfirsthead
\toprule
Statement & Check & Controls\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Part I}}\\*
Prop.~\ref{prop:pockets}, Rem.~\ref{rem:sign} & Twelve laminar tilings of a lifted integer heptagon (zero to six pocket
pieces), four random points each, in total and tile by tile; residues on shared faces and pocket walls; the value in
Remark~\ref{rem:sign}. & A pocket piece dropped.\\
Prop.~\ref{prop:barrier}(b) & Degree of $\alpha_P$ by finite differences: $0,2,4,6$ for $4,6,8,10$ facets. & --\\
Prop.~\ref{prop:fill} & $3318$ tilings of random point sets ($n\le12$), $53$ filling: local test equals volume test;
the pocket region has the pocket volume. & --\\
Props.~\ref{prop:which}, \ref{prop:frozen}, Rem.~\ref{rem:frozen} & $3528$ point sets, $n=5,\dots,12$, seven families,
by recursion over all split sequences: agreement on all ($2097$ fills, each unique); $428$ sets with one interior
point; the capped octahedron on two rational instances. & Convex position or stackedness ignored ($348$, $967$ errors).\\
Prop.~\ref{prop:frozen}, $k=3$ & Prereg.; $3010$ point sets on every stacked type with $5$ to $9$ vertices: the $315$
with $h\le1$ fill, none of the $2695$ with $h\ge2$; one set beyond the state limit; 2nd on $40$. & Stopping early at
$T\cup\{p\}$.\\
Prop.~\ref{prop:whichk}, $k=4,5,6$ & Prereg.; $507$ point sets: a fill exactly on the $235$ convex stacked ones, unique;
at all $4928$ cells reached the volume-preserving splits are the separating simplices; 2nd: all $202\,256$ tilings of
$237$ sets. & Convex position alone ($176$ errors); three rule changes.\\
Prop.~\ref{prop:frozen}, $k=4,5,6$ & Prereg.; $1434$ point sets, every $h$: a fill exactly on the $258$ with
$h\le k-2$, with the predicted tiles and split trees; $\binom{h}{k-1}$ splits of $T\cup\{p\}$; 2nd re-derives every
verdict. & $h\le k-1$; facets of $T$ for $h$; three more.\\
Prop.~\ref{prop:frozencells} & Prereg.; all $344\,312$ reachable cells of the $72$ sets of Remark~\ref{rem:flips}:
predicted splits on all $178\,558$ cells of $k+2$ points; part~(b) on all $74$ unfreezable cells; a chirotope-preserving perturbation changes nothing. & --\\
Prop.~\ref{prop:convexfrozen}, App.~\ref{app:gale-six} & Prereg.; rational witnesses in dimensions $3,4,5$; the $64$
sign words (2nd); $105\,472$ states of $39$ inputs, no lexicographic run frozen. & Eighteen.\\
Props.~\ref{prop:frozen}, \ref{prop:anyhull} & Prereg.; $548$ point sets in dimensions $3$ and $4$, $153$ filling:
the decomposition of~(a) agrees with every verdict, tile set and count of split hierarchies; independent
reconstruction. & Ten.\\
Cor.~\ref{cor:positive}, Prop.~\ref{prop:conditioning} & Moment curve, $n=5,\dots,12$: the tiles, volumes, and no other
fill through $n=9$. Float: best found worst $\kappa$ $3.2714$ against $K_5=3.2714$ ($n=8$), $5.7643$ against
$K_9=5.7643$ ($n=12$). Best chart found for the regular cyclic configuration at $n=12$: $7.71$. No optimality certificate. & --\\
Rem.~\ref{rem:flips} & $k=2$: $18$ convex sets (associahedron, exchange relation on $5184$ flips) and $10$ sets with interior points. $k=3$: $25$ sets,
$6479$ tilings, $14\,894$ flips. $k=4,5,6$: $72$ sets, $738\,670$ tilings, $3\,192\,563$ flips. Relations and
canonical-form identities as stated; 2nd catalog of re-splits. & Three.\\
Lem.~\ref{lem:grad}, Prop.~\ref{prop:exit}, Cor.~\ref{cor:shares}, Rem.~\ref{rem:torus} & $150$ random rational
tetrahedra with random weights: gradient, exit rule, catchments and shares, affine invariance, focus, torus orbits. &
Euclidean gradient; unweighted rule.\\
Props.~\ref{prop:tiling}, \ref{prop:fibration} & Twelve tilings, every source, unit and random weights ($240$ sources,
$2160$ triangles): stacking, areas, volumes, frusta, canonical forms, $28\,532$ traced fibers; adjacency against the
glued boundary on $360$ sources. & Five.\\
Props.~\ref{prop:foci}, \ref{prop:weighted} & Equation~\eqref{eq:dual} exactly on $100$ tetrahedra. Float: three
polytopes with $6,8,10$ facets ($m(P)$ $52.4$, $53.5$, $58.7$); weighted centres on $20$ tetrahedra; the solver of
\cite{PavlovTelen} on one polytope with $8$ facets ($120$ critical points) agrees to $10^{-10}$. & The function
$\log\Omega_P-\sum_Fw_F\log s_F$.\\
Prop.~\ref{prop:weighted}(c), Rems.~\ref{rem:flips}, \ref{rem:higherk} & Adjoints of the cube, a prism and a cut cube at
$40$ points each; the region of Remark~\ref{rem:flips} on four polygons ($14\,641$-point grids); ranks of the minors
$\kappa_I$. & Three.\\
\multicolumn{3}{@{}l}{\emph{Part II}}\\*
Prop.~\ref{prop:disks} & $89$ fills, $n=5,\dots,12$: three colourings, disks and trees; all $715\,752$ rotation systems
for $t\le6$; tropical Pl\"ucker relations on $1230$ disks; Eulerian numbers; zigzag against sign-flip ($5456$
permutations). & Non-planar order, $3+1$ tile, crossing pairing.\\
Props.~\ref{prop:sections}, \ref{prop:positivesections} & Rational planes and positive minors for every separable
colouring, positive dependences for the others; $1725$ colourings for the segment criterion; the moment curve,
$n=5,\dots,12$; $39$ lifted polygons against \cite[Definition~7.7]{GPW}. & Three.\\
Prop.~\ref{prop:corner}, Cor.~\ref{cor:books}, Rem.~\ref{rem:mone} & Prereg.; $2530$ point sets: on all $105\,212$
pairs of a colouring and a mixed hull edge the criterion agrees with exact separation ($86\,739$ exact linear
programmes, 2nd); the book form on $281$ books; the regions of Remark~\ref{rem:mone}. & Five.\\
Prop.~\ref{prop:realizations} & $267$ realizations of the colourings of $89$ fills; paths keeping all $3408$
orientation signs; among $129$ stacked fills with $5$ to $10$ points, each of $379$ non-spine colourings blocked separately
and all three blocked together on each of the $123$ fills without a spine (2nd: $1524$ realizations).
The two seven-point fills are below. & --\\
Prop.~\ref{prop:coexist} & All $563$ stacked fills with $5$ to $11$ points: $51$ pairs realized with two planes, $1638$
blocked by six-point obstructions; $250$ larger random stackings; 2nd. & A reversed crossing order.\\
Prop.~\ref{prop:twosections} & All stacked fills with $5$ to $13$ points up to relabelling, by two independent
canonical forms, certified complete; counts $1,2,3,6,10,20,36,72$ for $n=6,\dots,13$. & Three.\\
Rem.~\ref{rem:deodhar} & The six-point pair; $1792$ sign patterns of the network weights. & --\\
Prop.~\ref{prop:higherk}, Rem.~\ref{rem:higherk} & $255$ sections of $57$ configurations, $n=5,\dots,10$: signs of
the data of (a)--(d) as stated ($192\,216$, $129\,304$ and $709\,454$ minors, interval); $330$ non-convex polygons; the
marked data on $25$ sections; Farkas certificates against natural centres and lifts. & Three, and the non-convex
polygons.\\
Prop.~\ref{prop:quaddata}, Rem.~\ref{rem:higherk} & Prereg.; the $255$ sections: rational, cyclic and natural
configurations, $729\,096$ minors positive; random quadrangulations; no lift at edge fractions $1/4,1/2,3/4$ on $55,58,58$ of the $61$ primary sections with $N\ge8$, respectively (Farkas). & Four.\\
Rem.~\ref{rem:higherk}, projection centres & Prereg.; the nine-point section below; $596$ further configurations, $121$
cones empty, $462$ nonempty, $13$ undecided. & Five.\\
Prop.~\ref{prop:chambers} & (b) as a polynomial identity on $144$ colourings; the cells of the arrangement of diagonals
on $366$ polygons; $110\,197$ hexagons of $80$ spine sections (two equally spaced ten-point moment curves give $36$ reduced walls and four identically vanishing conditions);
four walls on two eight-point configurations; all $66$ chambers nonempty in $288$ marked hexagon cases;
exact sweep on $23$ coloured six-point configurations (prereg., 2nd);
all chambers certified for $k=2$ ($66$ eight-corner sections, every mark) and $k=3$ ($72$ hexagonal and $66$ eight-corner sections, interval).
& Four order and sign controls, wrong star and non-alternating dependencies.\\
\end{longtable}
}

\paragraph{The two seven-point fills without a spine.}
These are the path $0123,0134,0146,1235$ and the star $0123,0134,0236,1235$. Their realizations in the proof of
Proposition~\ref{prop:realizations}(c) have $x_0,\dots,x_3$ the unit simplex,
\[
 x_4=\bigl(\tfrac13,-\tfrac1{16},\tfrac49\bigr),\qquad x_5=\bigl(\tfrac{41}{144},\tfrac{19}{48},\tfrac{73}{144}\bigr),
\]
and $x_6=(\frac{13}{27},-\frac1{18},\frac{4015}{20736})$ for the path, $x_6=(-\frac1{32},\frac13,\frac49)$ for the star.

\paragraph{A section with an empty cone.}
The nine points
\[
 \tfrac1{2^{62}}\text{\scriptsize$\begin{pmatrix}
  4613375732602540032 & 172900288631322784 & 4642071054644558848\\
  -4544297995590142464 & -7966435117108143 & 4594986152966852608\\
  -152000528945438752 & 4181242346820173824 & -4479509666689327104\\
  129274371985237792 & -4833854903043457024 & -4171893492946215936\\
  1042287668724838656 & 3017657215456123904 & -1837585518309845504\\
  3144824556211866112 & -1461547594739668224 & 1754032933875182592\\
  697138194885208064 & -4199208593145784832 & -3055975818807297024\\
  3170316054511414272 & 1327788387727749888 & 2011795321391869184\\
  -4271058361418638336 & -191502598135772448 & 4072518822717996032
 \end{pmatrix}$}
\]
(rows numbered $0$ to $8$), coloured $+$ at $0,1,5,7,8$ and $-$ at $2,3,4,6$, are stacked from the tetrahedron $0123$
by adding $4$ on the facet $012$, $5$ on $023$, $6$ on $035$, $7$ on $024$ and $8$ on $123$; each new point sees only its
facet and every tetrahedron is balanced. The plane $z=0$ separates the colours. Its section has the fourteen corners
on the crossed edges $38,13,03,06,56,35,25,02,27,47,04,14,12,28$, in counterclockwise order, numbered $0$ to $13$, and
the cofactor rows $a_0,\dots,a_6$ of the five-subsets $\{2,3,4,5,11\}$, $\{2,7,8,9,10\}$, $\{0,1,7,12,13\}$,
$\{2,4,5,8,10\}$, $\{0,1,2,12,13\}$, $\{7,8,9,10,12\}$, $\{1,10,11,12,13\}$ satisfy $\sum_i\lambda_ia_i=0$ with
$\lambda_i=(-1)^i\det(A\setminus a_i)/\det(A\setminus a_6)>0$, so the cone is empty. The rows have rank six, so
emptiness persists on a neighbourhood of the configuration. In a fresh sample of $596$ configurations with $7$ to $18$
points, $121$ cones were certified empty, $462$ nonempty and $13$ left undecided; the smallest empty section there has
$16$ corners. All $255$ sections of the census above were regenerated, and their cones are nonempty. For the nine-point
configuration, $32$ sampled separating planes give $22$ empty and $10$ nonempty cones. The hull, separation, convexity
and certificate checks are implemented separately from the search. Controls: a changed weight, a replaced subset, a
point moved across the plane, a non-convex polygon and a bare polygon offered as a section are all rejected.

\section{Scope}\label{sec:scope}

Several ingredients are taken from the literature. The residue structure of Proposition~\ref{prop:union} is a
special case of \cite{BrownDupont}; the pseudomanifold criterion behind Proposition~\ref{prop:fill}(a) is classical
\cite{DRS}; for lifted polygons Proposition~\ref{prop:which} is the companion paper's \cite{G26}, for polytopes its
core is \cite[Remark~4.7]{HJ08}, and the uniqueness of the stacking triangulation is imported \cite{LeeSantos}. The
dual-volume formula, the adjoint, the counts of critical points, the Santal\'o point with its characterisation by the
centroid of the polar body, and the Blaschke--Santal\'o and Mahler bounds are taken from the literature, and the
function $V_u$ is that of \cite{PavlovTelen}. For Theorem~E the hypersimplex tilings of a polygon triangulation and
T-duality \cite{LPW,PSBW}, the sign-variation lemma \cite{KarpWilliams}, the twisted cyclic symmetry, the
$G$-amplituhedron and its sign chambers \cite{PSBW}, the cyclically symmetric point \cite{GKL} and the alternating
duality \cite{GalashinCritical,GalashinLam} are imported. The characterisation of separable colourings by segments
and triangles in Proposition~\ref{prop:sections} follows from Kirchberger's theorem in the form of \cite{Shimrat}. In
each plane through a point of the edge, Proposition~\ref{prop:corner} rests on the theorem that two finite sets in
the plane are strictly separated by a non-vertical line, the first above and the second below, as soon as every three
of their points are \cite[Theorem~2.4]{Houle} (with weak inequalities already
\cite[footnote~3]{RademacherSchoenberg}), equivalently on Watson's refinement of Kirchberger's theorem with the
direction of the edge as the chosen point \cite{Watson}.

The following were not found in the sources searched: the quadrilateral disks of a fill, their planar sections and
the spine criteria of Propositions~\ref{prop:realizations} and~\ref{prop:coexist}; the form of
Proposition~\ref{prop:corner} along a hull edge, in which the crossings change label at most once, from lower-bound
to upper-bound, and Corollary~\ref{cor:books}; the sufficient convexity range of the weighted family, its moment
equation mixing a discrete and a continuous part, and the identification of the barrier focus as a weighted
Santal\'o point. No other novelty is claimed. The sources searched include the literature on higher secondary
polytopes, plabic graphs and zonotopal tilings, tropical and positive tropical Grassmannians, positroidal
subdivisions, cluster configuration spaces, Grassmann polytopes and amplituhedron triangulations.

Not treated: which exponent $u_0$ a construction should use on cells that are not simplices; laminar tilings in
dimension at least four beyond the fill criterion, which Proposition~\ref{prop:whichk} extends to every dimension
$k\ge3$ and which agrees with the computations in dimensions $4$ to $6$, and where Sections~\ref{sec:forms}
and~\ref{sec:santalo} go through; a single fixed rational formula for positive data for $\mathcal A_{2n-4,k,2}$ with
odd $3\le k\le 2n-11$ built from the corners alone (the projection centres fail on some sections,
Remark~\ref{rem:higherk}), and positive data with odd $k\ge3$ that lie on the hull edges
(Proposition~\ref{prop:higherk} and Remark~\ref{rem:higherk}, which list the constructions ruled out); and other
amplituhedra.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software,
atlases, and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and
Anthropic Claude Code) operating adversarially: the review design calls for freezing results from one system for independent checks by the other, with machine-checked Lean~4/Mathlib components where
noted. The author designed and directed the research program --- the choice of problems, the harness and
adversarial-audit architecture, and the cross-domain references that shaped it.
\par The Lean~4/Mathlib components are the folder \texttt{laminar/} of the library positive-geometry-lean, version
0.6.2 (Zenodo, \url{https://doi.org/10.5281/zenodo.25213123}): $262$
frozen statements, whose proofs are checked against them using no axioms beyond Lean's standard three. Up to the
translation of
definitions, they state in full Propositions~\ref{prop:which}, \ref{prop:whichk}, \ref{prop:positivesections},
\ref{prop:corner} and~\ref{prop:coexist}, Corollary~\ref{cor:books} and Proposition~\ref{prop:realizations}(b). They
state parts of Corollary~\ref{cor:positive}, Propositions~\ref{prop:frozen}, \ref{prop:anyhull},
\ref{prop:frozencells}, \ref{prop:disks}, \ref{prop:sections}, \ref{prop:realizations}(a) and~(c)
and~\ref{prop:twosections}, and Remarks~\ref{rem:zigzag}, \ref{rem:flips} and~\ref{rem:mone}; the tetrahedron
clauses of Proposition~\ref{prop:barrier}; components of Lemma~\ref{lem:grad}, Proposition~\ref{prop:exit},
Corollary~\ref{cor:shares} and Remark~\ref{rem:torus} on one tetrahedron; the trigonometric identity and the
irrationality of $4\cos^2(\pi/N)$, $N\ge7$, in Remark~\ref{rem:higherk}; and scalar identities behind Theorems~A
and~D. Theorems~A, C and~D as stated, Proposition~\ref{prop:fill}, the results of Section~\ref{sec:fibers} across a
tiling and those of Section~\ref{sec:santalo} are not formalized. The $262$ statements cover only what is listed here: the rest of the paper, including Theorems~B and~E as stated and the computations of Section~\ref{sec:computations}, rests on the proof candidates and computations given in the text.
\par External review is pending. The decision to circulate this document, and the judgment that the process behind
it makes the results worth a referee's time, are the author's; the mathematics itself awaits external verification,
which is exactly what this document requests. Accordingly, the headline results are offered as \emph{proof
candidates pending external review}, and no claim in this document should be treated as established until that
review has occurred. This external-review preprint is prepared for public circulation; it is not yet an arXiv
version.

\appendix
\section{The six-point Gale classification}\label{app:gale-six}

This appendix gives the exact finite table used in
Proposition~\ref{prop:convexfrozen}. Labels are $0,\ldots,5$;
$024$ denotes the set $\{0,2,4\}$. A word is a sequence
$s=(s_0,\ldots,s_5)$ with $s_i\in\{-1,1\}$.
The counts below count words, with duplicates under relabeling; they do
not count unlabeled order types. Only global sign is identified in the
printed tables, so every displayed word stands for itself and its negative.
The table and the blocking checks are exact finite results. Their use for
arbitrary configurations rests on the following reduction.

\begin{proofcand}[Reduction and interpretation]
Let $A$ be the $4\times6$ homogenized matrix of six points in general
position in $\R^3$, and let the rows of a $2\times6$ matrix $B$ form a
basis of $\ker A$. Its columns are pairwise independent: the complementary
$4\times4$ minors of $A$ and $2\times2$ minors of $B$ agree up to their
complementary permutation signs and a common nonzero factor. Choose an
open half-plane whose boundary avoids all six column directions. Reverse
each column into it and order the resulting directions. Up to relabeling
and a common orientation, their determinant signs are $s_i s_j$ for $i<j$.
Consequently all orientation signs of the original configuration are
represented by one of the $64$ words. The columns $b_i=s_i(1,i)$ realize
these planar signs. This is a replacement of signs, not an assertion that
an arbitrary six directions can be mapped to equally spaced slopes.

For a sorted four-set $I$ with complement $\{a,b\}$, $a<b$, put
\[
 \chi_s(I)=(-1)^{a+b-1}s_as_b,
 \qquad
 d_T(x)=\begin{cases}0&x\in T,\\
 (-1)^{\#\{t\in T:t>x\}}\chi_s(T\cup\{x\})&x\notin T.
 \end{cases}
\]
Here $T$ is a sorted triple and $\chi_s$ is evaluated in sorted order.
The complementary permutation has $9-a-b$ inversions, which has the same
parity as $a+b-1$. The insertion sign in $d_T$ then gives the side of the
plane through $T$, up to a common sign. Thus a hull facet is precisely a
triple whose three nonzero side signs agree. Write $\mathcal H_s$ for these
facets and $\mathcal T_s$ for the other triples. An affine configuration is
in convex position exactly when every label belongs to a hull facet.

The affine exclusions are also checked explicitly. For $b_i=s_i(1,i)$,
sum all positive three-column dependences, using their positive integer
cofactor coefficients. For $52$ words this gives $h_i>0$ with
$\sum_i h_i b_i=0$. Divide column $i$ of any matrix with row space
$\ker B$ by $h_i$; its row space now contains $(1,\ldots,1)$, so it is a
homogenized affine configuration after an invertible row operation. All
four-minors remain nonzero. For the remaining $12$ words an explicit
linear functional is strictly positive on all $b_i$, precluding such
an $h$. These exclusions apply to all configurations with the same signs:
a rank-two positive dependence decomposes into positive dependences on
triples, whose existence is determined by the planar minor signs.
Of the $52$ affine words, $12$ have four hull vertices, $24$ have five,
and $16$ have six. Thus the convexity filter is exact, not just an
overinclusive test.

For $T\in\mathcal T_s$, its blockers are
\[
 \mathcal B_s(T)=\{H\in\mathcal H_s:
       \min_{x\in H}d_T(x)<0<\max_{x\in H}d_T(x)\}.
\]
An inherited facet lies on the hull of the retained cell. A split through
$T$ is admissible exactly when no inherited facet has vertices on both
open sides. Hence an inherited family $\mathcal I\subseteq\mathcal H_s$
freezes the cell exactly when
$\mathcal I\cap\mathcal B_s(T)\ne\varnothing$ for every
$T\in\mathcal T_s$. In particular a word labeled $F$ below is
\emph{freezable}; it is frozen only relative to a specified blocking family.
\end{proofcand}

\paragraph{All words.}
In Table~\ref{tab:gale-words}, $A$ means no affine normalization;
$N_j$ means affine with exactly $j$ hull vertices; $S$ means convex and
still splittable with every hull facet inherited; $F$ means convex and
freezable. No freezing verdict for nonconvex configurations is intended.
Every word is represented exactly once together with its negative.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cc@{\qquad\qquad}cc@{}}
\toprule
Word $s$ (also $-s$)&Class&Word $s$ (also $-s$)&Class\\
\midrule
$\sw{------}$ & $A$ & $\sw{-+----}$ & $N_4$\\
$\sw{-----+}$ & $A$ & $\sw{-+---+}$ & $N_5$\\
$\sw{----+-}$ & $N_4$ & $\sw{-+--+-}$ & $S$\\
$\sw{----++}$ & $A$ & $\sw{-+--++}$ & $N_5$\\
$\sw{---+--}$ & $N_5$ & $\sw{-+-+--}$ & $S$\\
$\sw{---+-+}$ & $N_4$ & $\sw{-+-+-+}$ & $S$\\
$\sw{---++-}$ & $N_5$ & $\sw{-+-++-}$ & $S$\\
$\sw{---+++}$ & $A$ & $\sw{-+-+++}$ & $N_4$\\
$\sw{--+---}$ & $N_5$ & $\sw{-++---}$ & $N_5$\\
$\sw{--+--+}$ & $N_5$ & $\sw{-++--+}$ & $F$\\
$\sw{--+-+-}$ & $S$ & $\sw{-++-+-}$ & $S$\\
$\sw{--+-++}$ & $N_4$ & $\sw{-++-++}$ & $N_5$\\
$\sw{--++--}$ & $F$ & $\sw{-+++--}$ & $N_5$\\
$\sw{--++-+}$ & $N_5$ & $\sw{-+++-+}$ & $N_5$\\
$\sw{--+++-}$ & $N_5$ & $\sw{-++++-}$ & $N_4$\\
$\sw{--++++}$ & $A$ & $\sw{-+++++}$ & $A$\\
\bottomrule
\end{tabular}
\caption{All $64$ words, paired only by global sign. There are $12$ of
class $A$, $12$ of class $N_4$, $24$ of class $N_5$, $12$ of class $S$,
and four of class $F$.}\label{tab:gale-words}
\end{table}

\paragraph{The convex words.}
Every convex word has eight facets and twelve two-sided triples.
Table~\ref{tab:gale-convex} gives every facet and every split that survives
when all eight facets are inherited. Each $S$ word has exactly two such
splits, either of which proves that no inherited subfamily can freeze it.
For the $F$ words the hull graph is octahedral: its three missing edges
are disjoint pairs covering all six labels.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Word (also its negative)&Hull facets&Surviving splits\\
\midrule
$\sw{--+-+-}$ & $012,015,023,034,045,123,134,145$ & $013,014$\\
$\sw{--++--}$ & $024,025,034,035,124,125,134,135$ & $\varnothing$\\
$\sw{-+--+-}$ & $012,013,025,035,123,234,245,345$ & $023,235$\\
$\sw{-+-+--}$ & $014,015,045,124,125,234,235,345$ & $145,245$\\
$\sw{-+-+-+}$ & $012,015,023,034,045,125,235,345$ & $025,035$\\
$\sw{-+-++-}$ & $013,014,035,045,123,124,234,345$ & $034,134$\\
$\sw{-++--+}$ & $013,014,023,024,135,145,235,245$ & $\varnothing$\\
$\sw{-++-+-}$ & $012,015,025,123,134,145,234,245$ & $124,125$\\
\bottomrule
\end{tabular}
\caption{The $16$ convex words, in eight global-sign pairs.}
\label{tab:gale-convex}
\end{table}

\paragraph{Minimum blocking families.}
Table~\ref{tab:gale-minimum} lists all minimum-cardinality families.
The two families on each word are the two alternating classes of
octahedral facets. In particular each contains every hull edge exactly once.
Table~\ref{tab:gale-blockers} is a complete check of their blocking property:
each listed family meets each row's blocker pair.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Word (also its negative)&First minimum family&Second minimum family\\
\midrule
$\sw{--++--}$ & $\{024,035,125,134\}$ & $\{025,034,124,135\}$\\
$\sw{-++--+}$ & $\{013,024,145,235\}$ & $\{014,023,135,245\}$\\
\bottomrule
\end{tabular}
\caption{Exactly two families of cardinality four on each $F$ word.}
\label{tab:gale-minimum}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}cc@{\qquad\qquad}cc@{}}
\toprule
\multicolumn{2}{c}{$\sw{--++--}$}&\multicolumn{2}{c}{$\sw{-++--+}$}\\
$T$&$\mathcal B_s(T)$&$T$&$\mathcal B_s(T)$\\\midrule
$012$ & $\{035,135\}$ & $012$ & $\{135,235\}$\\
$013$ & $\{025,125\}$ & $015$ & $\{024,245\}$\\
$014$ & $\{025,125\}$ & $025$ & $\{014,145\}$\\
$015$ & $\{024,124\}$ & $034$ & $\{235,245\}$\\
$023$ & $\{124,134\}$ & $035$ & $\{014,145\}$\\
$045$ & $\{134,135\}$ & $045$ & $\{013,135\}$\\
$123$ & $\{024,034\}$ & $123$ & $\{014,024\}$\\
$145$ & $\{034,035\}$ & $124$ & $\{013,023\}$\\
$234$ & $\{125,135\}$ & $125$ & $\{013,023\}$\\
$235$ & $\{124,134\}$ & $134$ & $\{235,245\}$\\
$245$ & $\{034,035\}$ & $234$ & $\{135,145\}$\\
$345$ & $\{024,025\}$ & $345$ & $\{023,024\}$\\
\bottomrule
\end{tabular}
\caption{Every two-sided triple and its blockers, also valid for the
negative words. Repeated blocker pairs are intentional.}
\label{tab:gale-blockers}
\end{table}

There is a short lower-bound certificate in the same table.
For $\sw{--++--}$, use the four triples $012,013,023,123$; their four blocker pairs are pairwise disjoint.
For $\sw{-++--+}$, use the four triples $012,015,025,124$; their four blocker pairs are pairwise disjoint.
Any blocking family must choose at least one facet from each of these
four disjoint pairs, hence has size at least four. Checking the $2^4=16$
ways to choose one facet per pair against the remaining rows leaves exactly
the two families in Table~\ref{tab:gale-minimum}. This verifies both the
lower bound and completeness of the minimum-family list without a large search.

As an additional exact check, the number of blocking families of size
$r=0,\ldots,8$ on each $F$ word is
\[
 (0,0,0,0,2,14,19,8,1).
\]
Thus there are $44$ blocking families per $F$ word. Minimum cardinality
must not be confused with inclusion-minimality: each $F$ word also has
six inclusion-minimal families of size five and one of size six.
For each $S$ word all nine entries of this histogram are zero.
Altogether the $16\cdot2^8=4096$ inherited-facet choices contain $176$
frozen choices and $3920$ choices with a surviving split. These are local
facet-subset decisions, not counts of split sequences or starting point sets.

\paragraph{Rechecking.}
The paper's \texttt{certificates} folder holds the full $64$-row table,
\texttt{classification.json}, and a standalone exact checker, \texttt{checker.py}. Run
\begin{verbatim}
python3 -B certificates/checker.py certificates/classification.json
\end{verbatim}
The checker uses only the standard library. Independently of the
complementary-minor calculation, it builds four kernel rows
\[
 a^{(j)}_0=s_js_0(j-1),\qquad a^{(j)}_1=-s_js_1j,\qquad
 a^{(j)}_j=1\quad(j=2,3,4,5),
\]
with other entries zero, and expands their $4\times4$ determinants.
It checks all affine realizations or strict separating functionals, all
facets, all blocker pairs, all minimum families, and a surviving split for
every nonblocking facet subset. The calculation is finite and exact; it
checks the table, not the reduction above or its use in
Proposition~\ref{prop:convexfrozen}.

\end{document}